\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{linkblue}{rgb}{0,0,0.45}
\usepackage[colorlinks,allcolors=linkblue]{hyperref}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathcal E}
\newcommand{\D}{\mathcal D}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\erfc}{erfc}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{A time-periodic flow past a cylinder}
\author{Jaideep Sai Padhi}
\address{Department of Computer Science, Purdue University, West Lafayette, IN 47907, USA}
\email{jpadhi@purdue.edu}

\begin{document}

\begin{abstract}
We prove that the two-dimensional Navier--Stokes equations have a solution that describes the flow past a circular cylinder in an unbounded fluid at Reynolds number $50$, that is periodic in time and that is not steady. The proof is computer-assisted. We compute an approximate solution with a small error in a dual norm, and we show that an exact solution lies next to it. The main step is an inequality for the adjoint of the linearized operator with an explicit multiplier. It holds for all test fields up to $35$ explicit functionals. It is local, so it can be proved cell by cell.
\end{abstract}

\maketitle

\section{Introduction}

When a viscous fluid flows past a circular cylinder, the flow is steady at small Reynolds numbers. Above a Reynolds number of about $47$, vortices are shed from the cylinder in a regular rhythm, and the wake is the vortex street of B\'enard and von K\'arm\'an. Experiments and computations leave no doubt that the two-dimensional Navier--Stokes equations then have a time-periodic solution; see \cite{BarkleyHenderson,Jackson,Williamson}. Galdi \cite{Galdi} gave sufficient conditions under which a periodic flow bifurcates from the steady one. To verify them one needs information on the spectrum of the linearization at the steady flow, and this flow is not known in closed form. L.~Ridgway Scott asked for a proof that a nonconstant time-periodic flow past a cylinder exists \cite{Scott}. This is the Strouhal prize problem.

In this article we prove the existence of such a flow for one Reynolds number. We take the radius of the cylinder and the speed of the stream at infinity as units.

\begin{theorem}\label{thm:main}
Let $\nu=0.04$, so that the Reynolds number formed with the diameter is $50$. There are a number $\Omega$ with $|\Omega-0.3831607|<10^{-5}$, a smooth velocity field $\mathbf u$ and a smooth pressure $p$ on $\{(x,y):x^2+y^2\ge1\}\times\R$ such that
\begin{gather*}
 \partial_t\mathbf u+\mathbf u\cdot\nabla\mathbf u-\nu\Delta\mathbf u+\nabla p=0,\qquad\Div\mathbf u=0,\\
 \mathbf u=0\ \text{ for }x^2+y^2=1,\qquad\mathbf u\to(1,0)\ \text{ as }x^2+y^2\to\infty,
\end{gather*}
and $\mathbf u$ is periodic in $t$ with the smallest period $2\pi/\Omega$. In particular $\mathbf u$ is not steady. A shift by half a period is the same as the reflection $(x,y)\mapsto(x,-y)$.
\end{theorem}

The Strouhal number of this flow is $\Omega/\pi$. By the proof it is $0.121964$ with an error of at most $10^{-6}$. The theorem says nothing about uniqueness or stability.

The proof is computer-assisted. We compute a very accurate approximate solution $U$ and show that an exact solution lies next to it. See \cite{NakaoPlumWatanabe} for this method. For the Navier--Stokes equations it was used by van den Berg, Breden, Lessard and van Veen \cite{BergBredenLessardVeen} to find periodic solutions on a torus with a steady force, by Arioli and Koch \cite{ArioliKoch} to prove a Hopf bifurcation in a square with a steady force, and by Wunderlich \cite{Wunderlich} to find steady solutions in a strip with an obstacle. Two features make the present problem different. The domain is the exterior of the cylinder, and the steady part of the wake decays so slowly that perturbation arguments at infinity are exactly borderline. Moreover the linearization at $U$ is strongly nonnormal, and its inverse is large.

\subsection*{Outline of the proof}
Let $L$ be the linearization of the equations at $U$. We do not invert $L$ approximately on a large discrete space. Instead we study its adjoint. We prove that
\begin{equation}\label{eq:introA}
 \langle L^*z,Jz\rangle\ \ge\ \|z\|_+^2-\sum_{i=1}^{35}\beta_ie_i(z)^2
\end{equation}
for all test fields $z$, with an explicit multiplier $J$, a strong norm $\|\cdot\|_+$ and $35$ explicit functionals $e_i$. This is an inequality between quadratic forms, and the forms are local. So it can be proved cell by cell, for all fields and not only for discrete ones. In the end there remains a finite matrix whose negative eigenvalues are counted.

For each of the $35$ functionals we compute an approximate solution $x_i$ of $Lx_i=e_i$. Together with \eqref{eq:introA} this gives a right inverse of $L$ with an explicit norm. This is Theorem~\ref{thm:right}.

The unknown of the fixed point problem is not the correction $w$ of the flow, but the force $f=Lw$. Then no regularity is lost, and we only need a bound for the quadratic term in a dual norm. If $F$ is the residual of $U$ and $\mathbf b$ is this bound, then the condition is $4\,\mathbf b\,\|F\|<1$. In our case $\|F\|\le2.04\cdot10^{-7}$ and $\mathbf b\le8.77\cdot10^5$, so that $4\,\mathbf b\,\|F\|\le0.716$.

The correction $w$ has two parts. One is a combination of the $35$ computed fields $x_i$. The other one is $Jz_0$ with a field $z_0$ of which we only know that $\|z_0\|_+$ is small. We control it by quadratic forms of the same type as in \eqref{eq:introA}, by the energy identity, and far from the cylinder by an estimate for the Oseen equation in which the coordinate $x$ plays the role of the time.

The article separates the analysis from the use of the computer. Section~\ref{sec:facts} lists all inequalities that are proved with the help of a computer. In Sections~\ref{sec:oseen}--\ref{sec:end} we deduce Theorem~\ref{thm:main} from them. In Sections~\ref{sec:flow}--\ref{sec:explicit} we prove these inequalities. There we state the lemmas on which the computations rest, and we say what is computed. Section~\ref{sec:programs} describes the programs. The programs, the data and the output are in the repository \cite{repo}.

\subsection*{Conventions}
All numbers in inequalities are exact decimal numbers. They have been rounded so that the inequalities stay true. We write $\zeta_y$ and $\partial_y\zeta$ for the same derivative. For a vector or a matrix $|\cdot|$ is the Euclidean norm, unless we say otherwise. The letter $C$ stands for constants whose value does not matter. Some letters have different meanings in different sections; this is said where it happens.
\section{The setting}\label{sec:setting}

\subsection*{Fields}
Let $\E=\{(x,y)\in\R^2: x^2+y^2>1\}$. We use polar coordinates $(r,\theta)$ and write $\rho=\ln r$. Time is measured by the phase $\tau=\Omega t$. So all functions are $2\pi$-periodic in $\tau$, and we write $\T=\R/2\pi\Z$. Integrals over $\E\times\T$ are averaged over $\tau$. Thus $\langle\cdot,\cdot\rangle$ is the $L^2$ pairing with the measure $dx\,dy\,d\tau/2\pi$, and $\|\cdot\|_p$ is the corresponding $L^p$ norm. For a function $f$ of $\tau$ we write $f=\sum_kf_ke^{ik\tau}$. We call $f_0$ the steady part and $\tilde f=f-f_0$ the oscillating part. When we speak of harmonic $k$, we mean $k$ and $-k$ together.

A solenoidal field is written as $z=\nabla^\perp\psi=(\psi_y,-\psi_x)$, with vorticity $\omega(z)=-\Delta\psi$. A field has the \emph{symmetry of the vortex street} if
\begin{equation}\label{eq:sym}
 z_1(x,-y,\tau+\pi)=z_1(x,y,\tau),\qquad z_2(x,-y,\tau+\pi)=-z_2(x,y,\tau).
\end{equation}
If $\psi$ is normalized to vanish on the wall, then $\psi_k$ is odd in $y$ for even $k$ and even in $y$ for odd $k$. In particular the steady part of $\psi$ is odd in $y$.

Let $\D$ be the space of all smooth real fields $z=\nabla^\perp\psi$ on $\overline{\E}\times\T$ with \eqref{eq:sym} such that $\psi=0$ and $\nabla\psi=0$ for $r=1$ and $\nabla\psi=0$ for large $r$. For large $r$ the function $\psi$ need not vanish. It is a function of $\tau$ alone there. This happens if $z$ has a net swirl, and only odd harmonics can have one.

\subsection*{The approximate flow and the linearized operator}
Our approximate solution is a field $U$ with the frequency $\bar\Omega=0.38316072647$. It is an explicit function and is described in Section~\ref{sec:flow}. It has the harmonics $|k|\le17$, it is divergence-free, it has the symmetry \eqref{eq:sym}, it vanishes for $r=1$, and $U-e_1$ tends to $0$ at infinity, where $e_1=(1,0)$. The field $U$ is Lipschitz continuous, but its vorticity has tiny jumps, which we discuss below. We write
\begin{gather*}
 U=U_0+\tilde U,\qquad u=U_0-e_1,\qquad W=\omega(U),\\
 S=\tfrac12(\nabla U+\nabla U^T),\qquad D_t=\bar\Omega\partial_\tau+U\cdot\nabla .
\end{gather*}
The residual of $U$ is the functional
\[
 F(z)=\langle\bar\Omega\partial_\tau U+U\cdot\nabla U,z\rangle+\nu\langle\nabla U,\nabla z\rangle\qquad(z\in\D).
\]
We look for a solution $U+w$ with the frequency $\bar\Omega+\delta$. Tested with $z\in\D$ the equation is
\begin{equation}\label{eq:weak}
\begin{gathered}
 \langle w,L^*z\rangle+\delta\langle\partial_\tau U,z\rangle=-F(z)-N(z),\\
 N(z)=-\langle w\otimes w,\nabla z\rangle-\delta\langle w,\partial_\tau z\rangle,
\end{gathered}
\end{equation}
where $L^*z=-\bar\Omega\partial_\tau z-U\cdot\nabla z+(\nabla U)^Tz-\nu\Delta z$ and $((\nabla U)^Tz)_j=\sum_i\partial_jU_i\,z_i$. This is the adjoint of $Lw=\bar\Omega\partial_\tau w+U\cdot\nabla w+w\cdot\nabla U-\nu\Delta w$.

\subsection*{The multiplier and the norms}
The numbers
\[
 \eta=0.3,\qquad C_0=0.002,\qquad C_1=0.04,\qquad \delta_0=0.2
\]
are fixed. We measure test fields in two norms. The first one is
\[
 \|z\|_W^2=\eta\nu\|\nabla z\|_2^2+C_0\|\tilde z\|_2^2 .
\]
The second one belongs to a multiplier $J$. Let
\begin{gather*}
 \gamma_k=\min(0.022k,0.7)\cdot\min\big(\max(\tfrac{k-2}4,0),1\big),\\
 (\tau_0,\tau_1,\dots)=(1,1,1,1,0.7,0.35,0,0,\dots).
\end{gather*}
Let $\mathcal H$ and $T$ be the operators that multiply harmonic $k$ by $-i\sgn(k)\gamma_{|k|}$ and by $\tau_{|k|}$. Let
\begin{gather*}
 \eps(r)=0.06\,g+(1-g)\Big(4.25-4\big(1-\tfrac r{r_0}\big)_+^2\Big),\\
 g=e^{-(r-1)^2/2.25},\qquad r_0=120.2215,
\end{gather*}
and let $\eps_0=0$ for $r\le400$ and
\[
 \eps_0(r)=20\,(q^{0.8}-1-0.8\ln q),\quad q=r/400,\qquad\text{for }r>400 .
\]
So $\eps$ grows from $0.06$ on the wall to $4.25$ at $r_0$ and is constant from there on, and $\eps_0$ grows like $r^{0.8}$. (To be precise, $g$ is multiplied by a smooth function that is $1$ for $r<50$ and $0$ for $r>60$. There $g<10^{-460}$, so no number below is affected.) For $z=\nabla^\perp\psi$ we put $\varphi_T=D_t(T\psi)$ and $\varphi_0=U_0\cdot\nabla\psi_0$, and
\begin{equation}\label{eq:J}
 Jz=z+\mathcal Hz-T\nabla^\perp(\eps\varphi_T)-\nabla^\perp(\eps_0\varphi_0).
\end{equation}
The norm that belongs to $J$ is
\begin{equation}\label{eq:plus}
\begin{split}
 \|z\|_+^2={}&\eta\nu\|\nabla z\|_2^2+\sum_{k\ne0}(C_0+C_1\gamma_{|k|}|k|\bar\Omega)\|z_k\|_2^2\\
 &+\delta_0\langle\eps\nabla\varphi_T,\nabla\varphi_T\rangle+\delta_0\langle\eps_0\nabla\varphi_0,\nabla\varphi_0\rangle .
\end{split}
\end{equation}
Let $Z$ be the completion of $\D$ in this norm. Clearly $\|z\|_W\le\|z\|_+$. We denote the dual norms by $\|\cdot\|_{W'}$ and $\|\cdot\|_{Z'}$. So $\|f\|_{Z'}\le\|f\|_{W'}$.

The field $Jz$ is divergence-free. It vanishes on the wall, because $U=0$, $\psi=0$ and $\nabla\psi=0$ there, and hence $\varphi_T$, $\varphi_0$ and their gradients vanish. For $z\in\D$ it has compact support, since $\eps$ is constant for large $r$. By Hardy's inequality $J$ extends to a continuous map from $Z$ into the space $L^2(\E\times\T;(1+r)^{-4}dx\,dy\,d\tau)$.

\subsection*{A small change of the flow in the multiplier}
Splines satisfy the conditions of symmetry only approximately. For this reason the vorticity of $U$ has jumps on the axis $y=0$. They are smaller than $2.5\cdot10^{-7}$. There are also jumps smaller than $2\cdot10^{-15}$ on the circles on which the pieces of $U$ are joined. In $\Delta\varphi_T$ such a jump would be a singular measure. So we replace $U$ in $\varphi_T$ and in $\varphi_0$ by a field $U^\sharp$ whose vorticity has no jumps. It differs from $U$ only in very thin strips along these lines, and it is defined in Section~\ref{sec:A}. The operator $L^*$ and the residual $F$ contain $U$ itself. We show in Lemma~\ref{lem:sharp} that this change costs very little, and we do not distinguish between $U$ and $U^\sharp$ in the notation of $J$ and $\|\cdot\|_+$.

\subsection*{The functionals}
Let $m_1,\dots,m_{35}$ be certain fields with the harmonics $0$ to $5$, which were computed as approximate eigenfunctions of the quadratic form of Section~\ref{sec:A}. They are splines and are part of the data. Let $\chi(r)$ be the cut-off function that is $1$ for $r<3{,}000.56$, $0$ for $r>10{,}147.1$, and a polynomial of degree $5$ in $\ln r$ between, twice continuously differentiable. The functionals are
\[
 e_i(z)=\langle\nu\chi\,\omega(m_i),\omega(z)\rangle\qquad(i=1,\dots,35).
\]
The weights $\beta_i>0$ are also part of the data. All that matters about the $m_i$ and the $\beta_i$ is contained in Propositions~\ref{prop:A}, \ref{prop:cert} and \ref{prop:explicit}. We mention one detail. The functions $\nu\chi\omega(m_i)$ have small jumps as well. They lie on the axis, where the even harmonics do not vanish exactly, and on the circle $r=719.87$, where the harmonics $3$ to $5$ of $m_i$ end. If $|c|\le1$, then the $L^2$ norms of $\sum_i\beta_i^{1/2}c_i\nu\chi\omega(m_i)$ on these lines, from one side, are at most $8\cdot10^{-4}$ and $5\cdot10^{-8}$.
\section{A right inverse of the linearized operator}\label{sec:scheme}

The operator $L$ is not coercive. But its adjoint satisfies an inequality with only finitely many defects, and this is enough for a right inverse.

\begin{theorem}\label{thm:right}
Suppose that there are numbers $\beta_i>0$, fields $x_i=\nabla^\perp\xi_i$ in $L^2(\E\times\T;(1+r)^{-4})$ and numbers $d_i$ $(1\le i\le n)$ with the following properties.

\textup{(A)} $\langle L^*z,Jz\rangle\ge\|z\|_+^2-\sum_i\beta_ie_i(z)^2$ for all $z\in\D$.

\textup{(B)} $\langle L^*z,x_i\rangle+d_i\langle\partial_\tau U,z\rangle=e_i(z)+\varrho_i(z)$ for all $z\in\D$, where $e_i$ and $\varrho_i$ are bounded in the norm $\|\cdot\|_{W'}$.

\textup{(C)} $\big(\sum_i\beta_i\|\varrho_i\|_{W'}^2\big)^{1/2}\le R<1$.

Then for every $f\in Z'$ there are $z_0\in Z$ and $c\in\R^n$, linear in $f$, and a number $\mu\in[0,\|f\|_{Z'}]$ with
\begin{equation}\label{eq:yc}
 \|z_0\|_+\le\mu,\qquad |c|^2\le\mu\,(\|f\|_{Z'}-\mu),
\end{equation}
such that $w=Jz_0+2\sum_i\beta_i^{1/2}c_ix_i$ and $\delta=2\sum_i\beta_i^{1/2}c_id_i$ satisfy
\begin{equation}\label{eq:lin}
 \langle w,L^*z\rangle+\delta\langle\partial_\tau U,z\rangle=f(z)+(\mathsf Kf)(z)\qquad(z\in\D),
\end{equation}
where $\mathsf Kf=2\sum_i\beta_i^{1/2}c_i\varrho_i$ and $\|\mathsf Kf\|_{W'}\le R\,\|f\|_{Z'}$.
\end{theorem}

\begin{proof}
For $z_0\in Z$ and $z\in\D$ put
\[
 B(z_0,z)=\langle L^*z,Jz_0\rangle+2\sum_i\beta_ie_i(z_0)e_i(z).
\]
This makes sense because $L^*z$ is bounded with compact support and $J$ is continuous on $Z$. By (A) we have $B(z,z)\ge\|z\|_+^2+\sum_i\beta_ie_i(z)^2$ for $z\in\D$.

\emph{Step 1.} We solve the equation on finite-dimensional spaces. Take subspaces $\D_1\subset\D_2\subset\cdots$ of $\D$ of finite dimension such that every $z\in\D$ is the limit of some $z_n\in\bigcup_N\D_N$ with a common compact support and with all derivatives converging uniformly. On $\D_N$ there is a unique $z_N$ with $B(z_N,z)=f(z)$ for all $z\in\D_N$. Let $c_{N,i}=\beta_i^{1/2}e_i(z_N)$ and $\mu_N=\|z_N\|_+$. We test with $z_N$ and obtain $\mu_N^2+|c_N|^2\le f(z_N)\le\|f\|_{Z'}\mu_N$. So $\mu_N\le\|f\|_{Z'}$ and $|c_N|^2\le\mu_N(\|f\|_{Z'}-\mu_N)$.

\emph{Step 2.} We pass to the limit. The maps $f\mapsto z_N$ are linear and uniformly bounded, and $Z'$ is separable. So there is a subsequence, the same for all $f$, along which $z_N$ converges weakly in $Z$ to a limit $z_0$ that is linear in $f$. For a further subsequence, which may depend on $f$, the numbers $\mu_N$ converge to some $\mu$. The $e_i$ are weakly continuous, and the norm is weakly lower semicontinuous. So \eqref{eq:yc} holds with $c_i=\beta_i^{1/2}e_i(z_0)$. For fixed $z\in\D_M$ the functional $B(\cdot,z)$ is weakly continuous on $Z$. Hence $B(z_0,z)=f(z)$, and by approximation this holds for all $z\in\D$.

\emph{Step 3.} We insert (B) and get
\[
 \langle w,L^*z\rangle+\delta\langle\partial_\tau U,z\rangle=B(z_0,z)+2\sum_i\beta_i^{1/2}c_i\varrho_i(z)=f(z)+(\mathsf Kf)(z).
\]
Finally $\|\mathsf Kf\|_{W'}\le2|c|R$ by the Cauchy--Schwarz inequality, and $|c|\le\frac12\|f\|_{Z'}$ by \eqref{eq:yc}.
\end{proof}

\begin{remark}\label{rem:solve}
Since $\|\mathsf Kf\|_{Z'}\le\|\mathsf Kf\|_{W'}\le R\|f\|_{Z'}$, the operator $1+\mathsf K$ is invertible on $Z'$. To solve the linearized equation exactly with the right side $f$, we apply the theorem to $f'=(1+\mathsf K)^{-1}f$. We have $\|f'\|_{Z'}\le\|f\|_{Z'}/(1-R)$.
\end{remark}

The solution $w$ has two parts of a very different nature. The \emph{explicit part} is $2Xc$ with $Xc=\sum_i\beta_i^{1/2}c_ix_i$. It is a combination of computed fields. It is large, but it is known. The \emph{abstract part} is $v=Jz_0$. It is not known, but it is small, because $\|z_0\|_+$ is small.
\section{What is computed}\label{sec:facts}

In this section we collect the inequalities that are proved with the help of a computer. In Sections~\ref{sec:oseen}--\ref{sec:end} we deduce Theorem~\ref{thm:main} from them. That part uses no computer, apart from the evaluation of one explicit formula and of a few one-dimensional integrals. In Sections~\ref{sec:flow}--\ref{sec:explicit} we prove the inequalities.

Some small changes of the flow and of the multiplier are needed in the proof of (A). They cost at most $0.003\,\|z\|_+^2$ in total; see Section~\ref{sec:A}. We therefore divide $J$ and the $\beta_i$ by $1-0.003$. From now on $J$ and $\beta_i$ denote these new quantities, and all constants below contain the factors that arise in this way.

\begin{proposition}\label{prop:F}
$\|F\|_{W'}\le F_*:=2.04\cdot10^{-7}$.
\end{proposition}

\begin{proposition}\label{prop:A}
Inequality \textup{(A)} holds for all $z\in\D$, with the $35$ functionals $e_i$ and the weights $\beta_i$.
\end{proposition}

\begin{proposition}\label{prop:cert}
There are explicit fields $x_i$ and numbers $d_i$ that satisfy \textup{(B)} and \textup{(C)} with $R=0.1374$. The fields $x_i$ have the harmonics $|k|\le11$, they vanish on the wall, and they have the symmetry \eqref{eq:sym}.
\end{proposition}

\begin{proposition}\label{prop:explicit}
Let $|c|\le1$. Then
\begin{gather*}
 \|Xc\|_4\le\zeta_4:=228.7,\qquad \sup|Xc|\le 90.1,\qquad\|\partial_\tau Xc\|_2\le520,\\
 \Big|\sum_i\beta_i^{1/2}c_id_i\Big|\le D:=6.72,\qquad \Big|\sum_i\beta_i^{1/2}c_id_i\Big|\,\|\partial_\tau Xc\|_2\le D_2:=3{,}480 .
\end{gather*}

\textup{(a)} Let $X_s=(A,B)$ be the steady part of $Xc$. For $r>12{,}441$ the oscillating part of $Xc$ is a potential flow and is smaller than $10^{-6}$. On the part $r>12{,}441$ of every vertical line we have $\|X_s(x,\cdot)\|_2\le1.7$. Moreover $\|\nabla X_s\|_{L^2(r>12{,}441)}\le5$ and
\begin{align*}
 r^{1/2}|X_s|&\le18.7,& r|B|&\le2.07&&(12{,}441<r<1.9\cdot10^8),\\
 r^{1/2}|X_s|&\le44,& r|B|&\le103&&(r\ge1.9\cdot10^8).
\end{align*}

\textup{(b)} We have $\big\|\sum\beta_i^{1/2}c_ie_i\big\|_{W'}\le E:=12.1$. If $z\in Z$ and $\nabla Jz\in L^2$, then
\[
 \Big|\sum_i\beta_i^{1/2}c_ie_i(Jz)\Big|\le C_e\|z\|_++3\cdot10^{-4}\|\nabla Jz\|_2\qquad\text{with }C_e=22.2 .
\]
\end{proposition}

The abstract part $v=Jz$ is controlled by quadratic forms. We write its steady part as
\[
 v_s=(a,b)=\nabla^\perp\chi=(\chi_y,-\chi_x),\qquad \chi\ \text{odd in }y .
\]
The letter $\chi$ denotes this function from now on, and the cut-off function of Section~\ref{sec:setting} appears again only in Section~\ref{sec:explicit}. The forms contain some auxiliary functions. Let $\sigma_5(t)=t^3(10-15t+6t^2)$ be the smooth step from $0$ to $1$ on $[0,1]$, continued by constants. The functions
\[
 A(x)=1-\sigma_5\Big(\frac{|x|-p}{q-p}\Big),\qquad B(y)=1-\sigma_5\Big(\frac{\ln(|y|/s_1)}{\ln(s_2/s_1)}\Big)
\]
with $(p,q)=(100,300)$ and $(s_1,s_2)=(20,200)$ define the cut-off function
\[
 \zeta=1-A(x)B(y)
\]
of a box that contains the cylinder. The function $K(r)=1-\sigma_5(\ln(r/R_2)/\ln3)$ switches from $1$ to $0$ between $R_2=209{,}999$ and $3R_2$. The functions $\kappa$ and $\kappa_1$ are used for partitions in $r$. They are
\[
 \kappa=\cos\Big(\frac\pi2\sigma_5\Big(\frac{\ln(r/R_1)}{\ln3}\Big)\Big),\qquad \kappa_1=\cos\Big(\frac\pi2\sigma_5\Big(\frac{\ln(r/r_1)}{\ln1.32}\Big)\Big),
\]
where $R_1=1{,}400$ and $r_1=250$. Finally $A_2(x,y)$ is the root mean square of $|\tilde U|$ over a period, and $|\nabla^2\zeta|^2=\zeta_{xx}^2+2\zeta_{xy}^2+\zeta_{yy}^2$.

We need nineteen forms $q_j$ with bounds $t_j$. The integrals are over $\E$. The first eight forms come from the cut-off function $\zeta$:
\begin{align*}
 q_1&=\textstyle\int|A'|(Ba+B'\chi)^2,& t_1&=811,\\
 q_2&=\textstyle\int(3|A'|B|b|+|A''|B|\chi|)^2,& t_2&=5.54,\\
 q_3&=\textstyle\int4AB'^2b^2,& t_3&=5.37,\\
 q_4&=\textstyle\int Ay^2B''^2b^2,& t_4&=4.87,\\
 q_5&=\textstyle\int y^2A''^2B^2b^2,& t_5&=0.153,\\
 q_6&=\textstyle\int|u|^2(|\nabla\zeta|^2+2y^2|\nabla^2\zeta|^2)|v_s|^2,& t_6&=0.060,\\
 q_7&=\textstyle\int2K\zeta^2(u_2a+u_1b)^2,& t_7&=10.2,\\
 q_8&=\textstyle\int\nu^2(\chi\Delta\zeta+2\nabla\zeta\cdot\nabla\chi)^2,& t_8&=2.34.
\intertext{The next two contain products with the steady flow:}
 q_9&=\textstyle\int4K\zeta^2(u_1a-u_2b)^2,& t_9&=25{,}020,\\
 q_{10}&=\textstyle\int4K\zeta^2(\partial_yu_1)^2a^2,& t_{10}&=277.
\intertext{The others are weighted norms of $v_s$:}
 q_{11}&=\textstyle\int\kappa^2a^2,& t_{11}&=1.115\cdot10^7,\\
 q_{12}&=\textstyle\int\kappa^2b^2,& t_{12}&=5.17\cdot10^5,\\
 q_{13}&=\textstyle\int|\nabla\kappa|^2a^2,& t_{13}&=22.3,\\
 q_{14}&=\textstyle\int|\nabla\kappa|^2b^2,& t_{14}&=1.45,\\
 q_{15}&=\textstyle\int\kappa_1^2a^2,& t_{15}&=1.55\cdot10^6,\\
 q_{16}&=\textstyle\int\kappa_1^2b^2,& t_{16}&=1.11\cdot10^5,\\
 q_{17}&=\textstyle\int|\nabla\kappa_1|^2|v_s|^2,& t_{17}&=553,\\
 q_{18}&=\textstyle\int A_2^2|v_s|^2,& t_{18}&=829,\\
 q_{19}&=\textstyle\int_{r<12{,}441}\sup_{|c|=1,\tau}|Xc|^2\,|v_s|^2,& t_{19}&=5.70\cdot10^7.
\end{align*}

\begin{proposition}\label{prop:forms}
Let $z\in\D$ and $v=Jz$.

\textup{(a)} Let $\vartheta(r)=1-\sigma_5(\ln(r/R_2)/\ln100)$. Then
\[
 -\langle v,Sv\rangle+2\int(1-\vartheta)S_{12}\,\partial_y\psi_0\,\partial_x\big((\eps+\eps_0)U_0\cdot\nabla\psi_0\big)\,dx\,dy\le36.15\,\|z\|_+^2 .
\]

\textup{(b)} For $j=1,\dots,19$ we have $q_j(v_s)\le t_j\|z\|_+^2$.

\textup{(c)} $\|\tilde v\|_2\le j_2\|z\|_+$ with $j_2=32.5$.

\textup{(d)} Let $w_0=\delta_0(0.676\,\eps+\eps_0)$ and $\phi=U_0\cdot\nabla\psi_0$. Then
\begin{gather*}
 0.95\big(\eta\nu\|\nabla\tilde z\|_2^2+C_0\|\tilde z\|_2^2\big)+\eta\nu\|\nabla z_0\|_2^2+\int_{r>250}w_0|\nabla\phi|^2\le\|z\|_+^2,\\
 \int_{r>250}w_0(\partial_x\partial_y\psi_0)^2\le1.6\Big(0.03\,\eta\nu\|\nabla z_0\|_2^2+\int_{r>250}w_0|\nabla\phi|^2\Big).
\end{gather*}
\end{proposition}

\begin{proposition}\label{prop:flowbounds}
\textup{(a)} We have $|U-e_1|\le2.31$. Outside the box
\begin{gather*}
 \sup\zeta A_2\le0.0123,\qquad\Big(\int\sup_y\big(A_2(|\nabla\zeta|+2^{1/2}y|\nabla^2\zeta|)\big)^2dx\Big)^{1/2}\le0.0037,\\
 \sup\zeta|u_1|\le0.135,\qquad\sup\zeta|u_2|\le0.0027,\qquad\sup\zeta|\partial_yu_2|\le3.5\cdot10^{-4},
\end{gather*}
and $|\partial_yu_2|\le1.7r^{-3/2}$ for $r>R_1$.

\textup{(b)} For $r\ge R_2$ the bounds \eqref{eq:wake} below hold.

\textup{(c)} The first harmonic of $U$ has an $L^2$ norm of at least $0.4$.
\end{proposition}
\section{Steady Oseen flow in the plane}\label{sec:oseen}

Far from the cylinder the steady part of the abstract field is not in $L^2$, and $\|z\|_+$ does not control it there directly. We read $x$ as a time. A force that is integrable in $x$ with values in $L^2(dy)$ then changes $V(x,\cdot)$ in $L^2(dy)$ by at most its norm. Write
\[
 \|f\|_{1,2}=\int_{\R}\|f(x,\cdot)\|_{L^2(dy)}\,dx .
\]
In this section all fields are steady, all norms are those of $\R^2$, and $V$ solves
\begin{equation}\label{eq:oseen}
 -\nu\Delta V+\partial_xV+\nabla P=f+\Div T,\qquad\Div V=0
\end{equation}
in the sense that $V$ is given by the Fourier multiplier of this equation. We write $\xi=(\xi_1,\xi_2)$ for the dual variables and $h=|\xi_2|$.

\begin{lemma}\label{lem:oseen}
Let $\|f\|_{1,2}<\infty$, $T\in L^2$, and $V=V^f+V^T$.

\textup{(a)} For every $x$ we have
\begin{gather*}
 \|V^f_1(x,\cdot)\|_2\le\|f_1\|_{1,2}+\tfrac12\|f_2\|_{1,2},\qquad \|V^f_2(x,\cdot)\|_2\le\tfrac12\big(\|f_1\|_{1,2}+\|f_2\|_{1,2}\big),\\
 \|V^T_i(x,\cdot)\|_2\le(2\nu)^{-1/2}\|T\|_2 ,
\end{gather*}
and all these norms tend to $0$ as $|x|\to\infty$.

\textup{(b)} $\int\sup_y|V^T_2|^2dx\le\|T\|_2^2/2\nu$. If $T$ is symmetric with $T_{11}=T_{22}=0$, then this integral is also at most $\|T_{12}\|_2\|\partial_yT_{12}\|_2$.

\textup{(c)} If only $T_{11}\ne0$, then $\|V^T_i(x,\cdot)\|_2$ and $(\int\sup_y|V_2^T|^2dx)^{1/2}$ are at most $\frac12(\|T_{11}\|_2\|\partial_yT_{11}\|_2)^{1/2}$.

\textup{(d)} Let $f=0$ outside $|x|\le q$, $|y|\le\ell$. Then for $|x|\ge q+1$
\[
 \sup_y|V_2^f(x,y)|\le\frac{(2\ell)^{1/2}}{\pi(|x|-q)}\big(\|f_1\|_{1,2}+\|f_2\|_{1,2}\big).
\]
Let $q=300$ and $\ell=200$, and let $d$ be the distance to the box. At points with $r\ge1{,}400$ that satisfy $x<0$ or $|y|\ge x/4$ we have
\[
 |V_2^f|\le\frac{1+10^{-9}}{2\pi d}(2\ell)^{1/2}\big(\|f_1\|_{1,2}+\|f_2\|_{1,2}\big).
\]
\end{lemma}

\begin{proof}
(a) We take the Fourier transform in $y$ only. Put $\Delta=(1+4\nu^2h^2)^{1/2}$ and $s_\pm=(\Delta\mp1)/2\nu$. Then $\nu s_+^2+s_+=\nu h^2$ and $s_+\le h\le s_-$. The residues at $\xi_1=\pm ih$, $is_+$ and $-is_-$ give
\[
 \hat V^f_i(x,\xi_2)=\sum_j\int k_{ij}(x-x',\xi_2)\hat f_j(x',\xi_2)\,dx'
\]
with the following kernels. For $x>0$
\begin{align*}
 k_{11}&=\frac{\Delta+1}{2\Delta}e^{-s_+x}-\frac12e^{-hx},\qquad k_{22}=\frac12e^{-hx}-\frac{\Delta-1}{2\Delta}e^{-s_+x},\\
 k_{12}&=k_{21}=i\sgn\xi_2\Big(\frac12e^{-hx}-\frac{\nu h}\Delta e^{-s_+x}\Big),
\intertext{and for $x<0$}
 k_{11}&=\frac12e^{-h|x|}-\frac{\Delta-1}{2\Delta}e^{-s_-|x|},\qquad k_{22}=\frac{\Delta+1}{2\Delta}e^{-s_-|x|}-\frac12e^{-h|x|},\\
 k_{12}&=k_{21}=i\sgn\xi_2\Big(\frac12e^{-h|x|}-\frac{\nu h}\Delta e^{-s_-|x|}\Big).
\end{align*}
Every kernel is a difference of two nonnegative numbers, and $\nu h/\Delta\le\frac12$. So $|k_{11}|\le1$ and $|k_{12}|\le\frac12$. For $k_{22}$ and $x<0$ we use $s_-\ge h$. The kernel lies between $-\frac12$ and $(2\Delta)^{-1}\le\frac12$. Hence $|k_{22}|\le\frac12$ in both cases. With Minkowski's inequality in $x'$ this proves the bounds of $V^f$. The sections tend to $0$ by dominated convergence, since $k_{ij}(x,\xi_2)\to0$ as $|x|\to\infty$ for each $\xi_2\ne0$.

For $T$ we use both variables. The Leray projection gives
\begin{equation}\label{eq:mult}
 |\hat V_1^T|\le\frac{|\xi_2||\hat T|}{|i\xi_1+\nu|\xi|^2|},\qquad |\hat V_2^T|\le\frac{|\xi_1||\hat T|}{|i\xi_1+\nu|\xi|^2|}\le\frac{|\hat T|}{(1+\nu^2\xi_1^2)^{1/2}} .
\end{equation}
We have
\[
 \int\frac{\xi_2^2\,d\xi_1}{\xi_1^2+\nu^2|\xi|^4}\le\int\frac{\xi_2^2\,d\xi_1}{\xi_1^2+\nu^2h^4}=\frac\pi\nu,\qquad\int\frac{d\xi_1}{1+\nu^2\xi_1^2}=\frac\pi\nu .
\]
So the Cauchy--Schwarz inequality in $\xi_1$ gives the bound of $V^T$. The sections tend to $0$ if $T$ has compact support, and such $T$ are dense.

(b) By \eqref{eq:mult} we have $\|V_2^T\|_2\le\|T\|_2$, and $\|\partial_yV_2^T\|_2\le\|T\|_2/2\nu$ because $|\xi_1\xi_2|\le\frac12|\xi|^2$. On every line $\sup|g|^2\le\|g\|_2\|g'\|_2$. We integrate this in $x$. If $T$ has only the off-diagonal entries $T_{12}=T_{21}=t$, then
\[
 \hat V_2=\frac{i\xi_1(\xi_1^2-\xi_2^2)}{|\xi|^2(i\xi_1+\nu|\xi|^2)}\,\hat t ,
\]
and this multiplier is at most $1$. So $\|V_2\|_2\le\|t\|_2$ and $\|\partial_yV_2\|_2\le\|\partial_yt\|_2$.

(c) Here $\hat V_1$ and $\hat V_2$ have the multipliers $i\xi_1\xi_2^2$ and $-i\xi_1^2\xi_2$, divided by $|\xi|^2(i\xi_1+\nu|\xi|^2)$. They are at most $\xi_2^2/|\xi|^2$ and $|\xi_1\xi_2|/|\xi|^2\le\frac12$. The integrals of their squares over $\xi_1$ are at most $\pi h/2$. So $\|V_i(x,\cdot)\|_2^2\le\frac14\||\partial_y|^{1/2}T_{11}\|_2^2$. For the last quantity we use $\|V_2\|_2\le\frac12\|T_{11}\|_2$ and $\|\partial_yV_2\|_2\le\frac12\|\partial_yT_{11}\|_2$ as in (b).

(d) We have $|\hat f(x',\xi_2)|\le(2\ell)^{1/2}\|f(x',\cdot)\|_2$. We claim that
\[
 \frac1{2\pi}\int|k_{2j}(x,\xi_2)|d\xi_2\le\frac1{\pi|x|}\qquad(|x|\ge1).
\]
Indeed $\int\frac12e^{-h|x|}d\xi_2=1/|x|$. For $x>0$ we substitute $s_+$ for $h$, with $dh=\Delta\,ds_+/2\nu h$. Then $\int\frac{\nu h}\Delta e^{-s_+x}d\xi_2=1/x$ and $\int\frac{\Delta-1}{2\Delta}e^{-s_+x}d\xi_2=\int\frac{s_+}he^{-s_+x}ds_+\le1/x$. For $x<0$ the substitution of $s_-$ gives the integrals of $e^{-s|x|}$ and of $(1-\frac1{\nu s})^{-1/2}e^{-s|x|}$ over $s>1/\nu$, which are much smaller if $|x|\ge1$. This proves the claim and the first statement. For the second one we use the fundamental solution
\[
 E_{21}=-\frac y{2\pi r^2}-\nu\partial_y\Phi,\quad E_{22}=\frac x{2\pi r^2}+\nu\partial_x\Phi,\quad \Phi=\frac1{2\pi\nu}e^{x/2\nu}K_0\Big(\frac r{2\nu}\Big),
\]
and $\|f\|_{L^1}\le(2\ell)^{1/2}\|f\|_{1,2}$. Let $(x',y')$ be in the box, let $(x,y)$ be as described, and put $(X,Y)=(x-x',y-y')$ and $r'=|(X,Y)|$. Then $r'-X\ge\max(5,r'/400)$, and therefore $\nu|\nabla\Phi|\le e^{-(r'-X)/2\nu}\le10^{-10}/(2\pi r')$.
\end{proof}

The square $a^2$ of the abstract part is not in $L^2(\R^2)$. It enters as a force of the form $\partial_x(He_1)$, and for such forces there is another estimate.

\begin{lemma}\label{lem:H}
Let $H\in L^3$ and $\nabla H\in L^{3/2}$, and let $V$ be the solution of \eqref{eq:oseen} for the right side $\partial_x(He_1)$. Then $V$ is well defined, its sections $V_i(x,\cdot)$ tend to $0$ in $L^2(dy)$ as $|x|\to\infty$, and both $\sup_x\|V_i(x,\cdot)\|_2$ and $(\int\sup_y|V_2|^2dx)^{1/2}$ are at most
\[
 3\,\big(\|H\|_3\|\nabla H\|_{3/2}\big)^{1/2}+0.7\,(2\nu)^{-1/2}\|\nabla H\|_{3/2}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal A$ be the average over discs of radius $1$. By Newton's shell theorem $H-\mathcal AH=\mathbf k*\nabla H$ with $\mathbf k(X)=\frac{X}{2\pi|X|^2}(1-|X|^2)$ for $|X|<1$ and $\mathbf k=0$ outside. We have $\|\mathbf k\|_{6/5}\le0.65$ and $\|\frac1\pi\mathbf 1_{|X|<1}\|_{6/5}=\pi^{-1/6}\le0.83$. So Young's inequality gives
\[
 \|H-\mathcal AH\|_2\le0.65\|\nabla H\|_{3/2},\qquad\|\nabla\mathcal AH\|_2\le0.83\|\nabla H\|_{3/2}.
\]
Let $V^1$ be the Leray projection of $\mathcal AH\,e_1$, that is, $V^1_1=-\mathcal R_2^2\mathcal AH$ and $V^1_2=\mathcal R_1\mathcal R_2\mathcal AH$ with the Riesz transforms $\mathcal R_j$. Then $\partial_xV^1+\nabla P^1=\partial_x(\mathcal AH\,e_1)$. So $V-V^1$ is the solution of \eqref{eq:oseen} for the tensor $T'=(H-\mathcal AH)e_1\otimes e_1+\nu\nabla V^1$. We have $\|T'\|_2\le(0.65+0.83\nu)\|\nabla H\|_{3/2}\le0.7\|\nabla H\|_{3/2}$, and Lemma~\ref{lem:oseen}(a) and (b) apply to it.

For $V^1$ we use that $\mathcal R_j$ has the norm $\cot(\pi/6)=\sqrt3$ on $L^3$ and on $L^{3/2}$; see \cite{IwaniecMartin}. So $\|V^1_i\|_3\le3\|H\|_3$ and $\|\nabla V_i^1\|_{3/2}\le3\|\nabla H\|_{3/2}$. Let $g\in L^3$ and $\nabla g\in L^{3/2}$. Then $|g(x,y)|^2\le\int|g\,\partial_yg|dy$ on almost every line, and therefore $\int\sup_y|g|^2dx\le\|g\|_3\|\partial_yg\|_{3/2}$. In the same way $\sup_x\|g(x,\cdot)\|_2^2\le\|g\|_3\|\partial_xg\|_{3/2}$, and $\|g(x,\cdot)\|_2\to0$ as $|x|\to\infty$.
\end{proof}

The last lemma of this section is an anisotropic version of Hardy's inequality.

\begin{lemma}\label{lem:hardy}
Let $R>0$ and $\varrho^2=x^2+|y|^{10/3}$. For every $g\in H^1_{\mathrm{loc}}(\{r\ge R\})$ with bounded support
\[
 \Big(\int_{r>R}\varrho^{-1.2}g^2\Big)^{1/2}\le5\Big(\int_{r>R}r^{0.8}(\partial_xg)^2\Big)^{1/2}+3\Big(\int_{r>R}(\partial_yg)^2\Big)^{1/2}.
\]
\end{lemma}

\begin{proof}
We have $(x,0.6y)\cdot\nabla\varrho=\varrho$. So the vector field $X=\varrho^{-1.2}(x,0.6y)$ satisfies $\Div X=(1.6-1.2)\varrho^{-1.2}$. It points out of the disc $r<R$. Hence $\int_{r>R}\Div(g^2X)\le0$, and
\[
 0.4\int_{r>R}\varrho^{-1.2}g^2\le2\int_{r>R}|g||X\cdot\nabla g| .
\]
Now $|X_1|\le r^{0.4}\varrho^{-0.6}$ because $|x|\le\min(r,\varrho)$, and $|X_2|\le0.6\varrho^{-0.6}$ because $|y|\le\varrho^{0.6}$. The claim follows from the Cauchy--Schwarz inequality.
\end{proof}
\section{The wake far away}\label{sec:far}

Beyond $R_2=209{,}999$ the steady flow is an explicit formula; see Section~\ref{sec:flow}. There we write
\[
 u=u^w+u^p .
\]
The part $u^w$ is the wake. It vanishes for $x<0$ and for $|y|>3.21\sqrt x$. The part $u^p$ is a potential flow. The following bounds are part of Proposition~\ref{prop:flowbounds}. They hold for all $r\ge R_2$, and the norms are taken over vertical lines.
\begin{equation}\label{eq:wake}
\begin{gathered}
 |u^w_1|\le1.99x^{-1/2},\quad |\partial_yu_1^w|\le4.26x^{-1},\quad |\partial_xu_1^w|\le x^{-3/2},\\
 |u_2^w|\le0.171x^{-1},\quad |yu_1^w|\le0.342,\\
 \|u^w_1\|_{L^2_y}\le1.41x^{-1/4},\quad \|\partial_yu_1^w\|_{L^2_y}\le3.52x^{-3/4},\\
 \|\partial_xu_1^w\|_{L^2_y}\le0.611x^{-5/4},\quad \|u_2^w\|_{L^2_y}\le0.141x^{-3/4},\\
 \|u_1^w\|_{L^1_y}\le1.41,\quad\|\partial_xu_1^w\|_{L^1_y}\le0.684x^{-1},\quad \|\partial_y^2u_1^w\|_{L^1_y}\le17.1x^{-1},\\
 |u^p|\le0.225r^{-1},\quad |\nabla u^p|\le0.226r^{-2},\quad |\nabla^2u^p|\le0.452r^{-3}.
\end{gathered}
\end{equation}
Here $|\nabla u^p|$ and $|\nabla^2u^p|$ stand for the largest first and second derivatives of a component in any direction. Moreover $S_{12}=S_{12}^w+S_{12}^p$ satisfies
\[
 |yS_{12}^w|\le0.731x^{-1/2},\quad\|yS_{12}^w\|_{L^2_y}\le0.61x^{-1/4},\quad\|y\partial_xS^w_{12}\|_{L^2_y}\le0.506x^{-5/4}.
\]
All bounds in $L^2_y$ remain true if the weight $\max(|y|,\sqrt x)^{1/2}x^{-1/4}$ is inserted into the norm.

In this section $z\in\D$ and $\|z\|_+\le\mu$. We write $\psi$ for the steady part of its stream function, and we put
\[
 \phi=U_0\cdot\nabla\psi=(1+u_1)\psi_x+u_2\psi_y,\qquad\mathcal E_0=\eps+\eps_0 .
\]
For $r\ge R_2$ we have $\mathcal E_0\le1.001\,w_0/\delta_0$. Proposition~\ref{prop:forms}(d) and \eqref{eq:plus} give
\begin{equation}\label{eq:known}
\begin{gathered}
 \int_{r>R_2}\mathcal E_0|\nabla\phi|^2\le1.001\,\delta_0^{-1}\mu^2,\qquad \int_{r>250}w_0\psi_{xy}^2\le2\mu^2,\\
 \|\nabla^2\psi\|_2\le(\eta\nu)^{-1/2}\mu\le9.13\mu .
\end{gathered}
\end{equation}
The functions $\psi$ and $\phi$ are odd in $y$. So Hardy's inequality on half circles gives
\begin{equation}\label{eq:phiy}
 \|\mathcal E_0^{1/2}\phi/y\|_{L^2(r>R_2)}\le2\,\|\mathcal E_0^{1/2}\nabla\phi\|_{L^2(r>R_2)}\le4.48\mu,
\end{equation}
and $\mathcal E_0(R_2)^{1/2}\ge53.7$. For $r\ge R_2$ we have $r^{0.8}\le31.6\,w_0$. So Lemma~\ref{lem:hardy} with $g=\psi_y$ gives
\begin{equation}\label{eq:psiy}
 \Big(\int_{r>R_2}\varrho^{-1.2}\psi_y^2\Big)^{1/2}\le67.2\mu .
\end{equation}
In particular $\|\psi_y/r\|_{L^2(r>R_2)}\le67.2\mu$, since $\varrho^{0.6}\le r$.

The next lemma says that $\psi_y$ is almost constant on the part of a vertical line that lies in the wake.

\begin{lemma}\label{lem:mean}
Let $Y(x)=\max(|x|,R_2)^{1/2}$, $m(x)=\psi(x,Y(x))/Y(x)$ and $N(x)=\|\psi_{yy}(x,\cdot)\|_{L^2(\R)}$. Then
\begin{equation}\label{eq:meandiff}
 |\psi_y(x,y)-m(x)|\le2^{-1/2}\max(|y|,Y)^{1/2}N(x),
\end{equation}
and
\[
 |m(x)|\le1.85\,(R_2/|x|)^{0.15}\mu\quad(|x|\ge R_2),\qquad \|m'\|_{L^2(x>R_2)}\le2.3\cdot10^{-3}\mu .
\]
Moreover $|m|\le4.2\mu$ for $250<|x|<R_2$ and $|m|\le9\mu$ for $|x|\le250$.
\end{lemma}

\begin{proof}
Since $\psi(x,0)=0$, the number $m(x)$ is the mean of $\psi_y(x,\cdot)$ over $(0,Y)$, and it is attained somewhere in this interval. The integral of $\psi_{yy}^2$ over the half line is $N^2/2$. So \eqref{eq:meandiff} follows from the Cauchy--Schwarz inequality. Next
\begin{gather*}
 m'=\frac{\psi_x(x,Y)}Y+\frac{Y'}Y\big(\psi_y(x,Y)-m\big),\\
 |\psi_x(x,Y)|\le\int_0^Y|\psi_{xy}|dy\le\Big(\frac Y{2w_0(x)}\int_\R w_0\psi_{xy}^2dy\Big)^{1/2}.
\end{gather*}
Here $w_0(x)$ is the value of $w_0$ at $r=|x|$, and we used that $w_0$ increases. For $x\ge R_2$ the last term of $m'$ is at most $2^{-3/2}x^{-3/4}N$. For $z\in\D$ the function $m$ vanishes for large $x$. So we integrate from $\infty$. We use \eqref{eq:known} and $w_0(x)\ge w_0(R_2)(x/R_2)^{0.8}$ with $w_0(R_2)\ge576$, and get
\begin{align*}
 |m(x)|&\le\Big(\int_x^\infty\frac{dx'}{Yw_0}\Big)^{1/2}\mu+\Big(\int_x^\infty\frac{dx'}{8x'^{3/2}}\Big)^{1/2}9.13\mu\\
 &\le(1.63+0.22)\,(R_2/x)^{0.15}\mu .
\end{align*}
For $x\le-R_2$ one integrates from $-\infty$. The bound of $m'$ in $L^2$ follows from the same two terms. For $250<|x|<R_2$ we have $Y'=0$, and the integral of $R_2^{-1/2}w_0^{-1}$ over $(250,R_2)$ gives $|m|\le4.2\mu$. For $|x|\le250$ one uses $\|\psi_{xy}\|_2\le2^{-1/2}9.13\mu$ without the weight.
\end{proof}

We use this first for the part of the strain that was left out in Proposition~\ref{prop:forms}(a).

\begin{lemma}\label{lem:strain}
$\big|2\int(1-\vartheta)S_{12}\,\psi_y\,\partial_x(\mathcal E_0\phi)\big|\le0.2\mu^2$, where $\vartheta$ is the function of Proposition~\ref{prop:forms}\textup{(a)}.
\end{lemma}

\begin{proof}
We integrate by parts in $x$. The expression becomes
\[
 -2\int\mathcal E_0\phi\,\big\{(1-\vartheta)S_{12}\psi_{xy}+\big((1-\vartheta)\partial_xS_{12}-\partial_x\vartheta\,S_{12}\big)\psi_y\big\}.
\]
By \eqref{eq:known} and \eqref{eq:phiy} the first part is at most
\[
 2\sup|yS_{12}|\cdot4.48\mu\cdot1.001(2/\delta_0)^{1/2}\mu\le0.05\mu^2 .
\]
In the second part $|\partial_x\vartheta|\le1.875/(r\ln100)$.

For the wake part of $S_{12}$ we insert $|\psi_y|\le|m|+2^{-1/2}\max(|y|,Y)^{1/2}N$ and use $\|\mathcal E_0^{1/2}\phi/y\|_2\le4.48\mu$. There remain one-dimensional integrals in $x$ of the bounds \eqref{eq:wake} times $\mathcal E_0^{1/2}|m|$ or $\mathcal E_0^{1/2}N$. They converge because $\mathcal E_0$ grows only like $r^{0.8}$, and they are at most $0.0091\mu$. This gives $2\cdot4.48\cdot0.0091\mu^2\le0.082\mu^2$. For the potential part we use $\|\mathcal E_0^{1/2}\phi/r\|_2\le2.24\mu$ and \eqref{eq:psiy}. It is at most $0.043\mu^2$.
\end{proof}

The products of $u$ with $v_s$ are not in $L^2$, but only just. For $r\ge R_2$ let
\[
 v_s=(a,b),\qquad a=\psi_y-\partial_y(\mathcal E_0\phi),\qquad b=-\psi_x+\partial_x(\mathcal E_0\phi)
\]
be the steady part of $v=Jz$. (The factor $1/(1-0.003)$ of $J$, the difference between $U$ and $U^\sharp$, and the products with $\tilde U$, which is smaller than $10^{-12}$ there, are covered by the rounding of the constants below.) In the stress $u\otimes v_s+v_s\otimes u$ we subtract the multiple $2u_2b$ of the unit matrix, which is a pressure. What is left has the entries $2(u_1a-u_2b)$, $u_2a+u_1b$ and $0$.

\begin{lemma}\label{lem:wake}
Let $\mathcal T$ be the symmetric tensor with $\mathcal T_{11}=2(1-K)(u_1a-u_2b)$, $\mathcal T_{12}=(1-K)(u_2a+u_1b)$ and $\mathcal T_{22}=0$. Then $\mathcal T=\mathcal T'+\mathcal T''$ with the following properties.

\textup{(a)} $\|\mathcal T'_{11}\|_2\le2\mu$, $\|\partial_y\mathcal T'_{11}\|_2\le0.01(\|\nabla v_s\|_2+10\mu)$ and $\sqrt2\,\|\mathcal T'_{12}\|_2\le1.7\mu$.

\textup{(b)} $\Div\mathcal T''$ is a force $f$ with $\|f_1\|_{1,2}\le1.26\mu$ and $\|f_2\|_{1,2}\le0.06\mu$.

\textup{(c)} Let $V$ be the solution of \eqref{eq:oseen} with the right side $\Div\mathcal T''$. Then $\int\sup_y|V_2|^2dx\le(1.4\mu)^2$.
\end{lemma}

\begin{proof}
We take $\mathcal T''_{11}=2(1-K)u_1\psi_y$ and $\mathcal T''_{12}=(1-K)u_2^p\psi_y$.

(a) The largest part of $\mathcal T'_{11}$ is $-2(1-K)u_1\partial_y(\mathcal E_0\phi)$. We have $\int\phi^2d\theta\le\int\phi_\theta^2d\theta$ on half circles, and $r\mathcal E_0'\le0.83\mathcal E_0$. So
\[
 \|\mathcal E_0^{-1/2}\nabla(\mathcal E_0\phi)\|_2\le1.83\|\mathcal E_0^{1/2}\nabla\phi\|_2\le4.1\mu\qquad(r>R_2).
\]
The function $|u_1|\mathcal E_0^{1/2}$ is largest at $R_2$, where it is at most $0.234$. So this part is at most $1.92\mu$. The rest is $-2(1-K)u_2b$. Here $\psi_x=(\phi-u_2\psi_y)/(1+u_1)$, and \eqref{eq:phiy}, \eqref{eq:psiy} and $|u_2|\le0.4/r$ show that it is at most $0.05\mu$.

In $\mathcal T'_{12}$ there are four terms. The term $u_1\partial_x(\mathcal E_0\phi)$ is half as large as before. For $u_1\psi_x$ we use $|yu_1|\le0.57$ together with \eqref{eq:phiy}, and $|u_1u_2|\le1.8\cdot10^{-3}/r$ together with \eqref{eq:psiy}. For $u_2^w\psi_y$ we use Lemma~\ref{lem:mean}. The last term is $u_2\partial_y(\mathcal E_0\phi)$. Together, with the factor $\sqrt2$, they are at most $1.65\mu$.

For the derivative we note that $\partial_y^2(\mathcal E_0\phi)=\psi_{yy}-\partial_ya$. So the main part of $\partial_y\mathcal T'_{11}$ is at most $2\sup|u_1|(9.13\mu+\|\partial_ya\|_2)$ with $\sup|u_1|\le0.0044$. In all other terms a derivative falls on $u$ or on $K$, and they are at most $0.01\mu$.

(b) We have $\partial_x\mathcal T''_{11}=2(1-K)u_1\psi_{xy}+h\psi_y$ with $h=2\partial_x((1-K)u_1)$. By the Cauchy--Schwarz inequality in $x$ and \eqref{eq:known} the first term is at most $0.27\mu$. In the second one we insert \eqref{eq:meandiff}:
\begin{align*}
 \|h\psi_y\|_{1,2}\le{}&\int\|h(x,\cdot)\|_2|m(x)|dx\\
 &+2^{-1/2}\Big(\int\big\|\max(|y|,Y)^{1/2}h(x,\cdot)\big\|_2^2dx\Big)^{1/2}\|N\|_2 .
\end{align*}
With \eqref{eq:wake}, $|\nabla K|\le1.71/r$ and Lemma~\ref{lem:mean} the wake part of $h$ gives $0.65\mu+0.08\mu$, and the potential part gives $0.12\mu$. The force that belongs to $\mathcal T''_{12}$ has the components $\partial_y\mathcal T''_{12}$ and $\partial_x\mathcal T''_{12}$. In the same way each of them is at most $0.06\mu$.

(c) We treat three parts of $\mathcal T''$ separately.

\emph{Step 1. The potential part.} By \eqref{eq:psiy} the tensors $2(1-K)u_1^p\psi_y$ and $(1-K)u_2^p\psi_y$ have norms of at most $30.3\mu$ and $15.2\mu$ in $L^2$. Their derivatives with respect to $y$ are at most $4.2\cdot10^{-4}\mu$ and $2.1\cdot10^{-4}\mu$. So Lemma~\ref{lem:oseen}(b) and (c) give at most $0.12\mu$.

\emph{Step 2. The wake without the mean.} By \eqref{eq:meandiff} the tensor $2(1-K)u_1^w(\psi_y-m)$ has a norm of at most $2^{1/2}\cdot1.41\cdot9.13\mu\le18.3\mu$, and its $y$-derivative is at most $0.18\mu$. So Lemma~\ref{lem:oseen}(c) gives $\frac12(18.3\cdot0.18)^{1/2}\mu\le0.91\mu$.

\emph{Step 3. The mean.} Let $H=2(1-K)u_1^wm(x)$. The multiplier that takes $\hat H$ to $\hat V_2$ is $-i\xi_1^2\xi_2/(|\xi|^2(i\xi_1+\nu|\xi|^2))$. Hence $|\hat V_2|\le\min(h^{-1}|\xi_1\hat H|,\frac12|\hat H|)$ with $h=|\xi_2|$. By Minkowski's inequality
\[
 \Big(\int\sup_y|V_2|^2dx\Big)^{1/2}\le\frac1\pi\int_0^\infty\min\Big(\frac1h\|\partial_x\hat H(\cdot,h)\|_{L^2_x},\ \frac12\|\hat H(\cdot,h)\|_{L^2_x}\Big)dh,
\]
where the hat now denotes the transform in $y$ only. By \eqref{eq:wake} and Lemma~\ref{lem:mean}
\[
 \|\partial_x\hat H(\cdot,h)\|_{L^2_x}\le2\cdot1.41\|m'\|_2+2(0.684+1.71\cdot1.41)\,\|m/x\|_{L^2(x>R_2)}\le0.032\mu .
\]
Moreover $|\hat H(x,h)|\le2|m(x)|\min(1.41,17.1/(xh^2))$. We insert $|m|\le1.85(R_2/x)^{0.15}\mu$ or $|m|\le1.85\mu$ and get
\[
 \tfrac12\|\hat H(\cdot,h)\|_{L^2_x}\le59h^{-0.7}\mu\qquad\text{and}\qquad\tfrac12\|\hat H(\cdot,h)\|_{L^2_x}\le0.07h^{-2}\mu .
\]
We use the second entry of the minimum for $h<10^{-11}$ and for $h>2.2$, and the first one between. The sum is at most
\[
 \frac1\pi\big(0.10+0.032\ln(2.2\cdot10^{11})+0.04\big)\mu\le0.32\mu .
\]
The three steps give $0.12+0.91+0.32\le1.4$.
\end{proof}
\section{The abstract part}\label{sec:abstract}

\subsection*{The set of forces}
The fixed point will be found among functionals $f$ of the form
\begin{equation}\label{eq:split}
 f(z)=g(z)-\int H\,\partial_x\partial_y\psi_0\,dx\,dy ,
\end{equation}
where $g\in W'$ and $H$ is a steady function that vanishes for $r<R_1=1{,}400$. Here $W'$ is the space of functionals with $\|g\|_{W'}<\infty$. The second term is the force $\partial_x(He_1)$. It is needed because the quadratic term contains $a^2$, which is not in $L^2$ far out. Let $\theta_1=1-\kappa^4$. So $\theta_1=0$ for $r<R_1$ and $\theta_1=1$ for $r>3R_1$.

In this section we assume
\begin{equation}\label{eq:fbounds}
\begin{gathered}
 \|f\|_{Z'}\le1,\qquad\|g\|_{W'}\le1.02,\\
 \|H\|_3\le0.007,\qquad\|\nabla H\|_{3/2}\le0.005,\\
 \|\theta_1^{-1/2}\partial_yH\|_{L^2_xL^1_y}\le0.01,\qquad \|w_0^{-1/2}H\|_2<\infty .
\end{gathered}
\end{equation}
Let $z_0$, $c$ and $\mu\in[0,1]$ be as in Theorem~\ref{thm:right}, and put $s=(\mu(1-\mu))^{1/2}$, so that $|c|\le s$. By \eqref{eq:lin} and (B) the abstract part $v=Jz_0$ satisfies
\begin{equation}\label{eq:v}
\begin{gathered}
 \langle v,L^*z\rangle=g_*(z)-\int H\,\partial_x\partial_y\psi_0,\qquad g_*=g-2\sum_i\beta_i^{1/2}c_ie_i,\\
 \|g_*\|_{W'}\le G_*:=1.02+2Es .
\end{gathered}
\end{equation}
All statements of Proposition~\ref{prop:forms} extend to $z_0\in Z$ by continuity. For the strain this uses that $\langle Jz,SJz\rangle$ is a bounded quadratic form on $Z$. For $r>R_2$ this follows from \eqref{eq:wake}--\eqref{eq:psiy}.

\begin{lemma}\label{lem:reg}
$\nabla v$ is locally square integrable on $\overline{\E}\times\T$, and $\|\nabla v\|_{L^2(r<R)}$ grows at most like a power of $R$. We have $v=0$ on the wall, and \eqref{eq:v} holds in the usual weak form with $-\nu\langle v,\Delta z\rangle$ replaced by $\nu\langle\nabla v,\nabla z\rangle$.
\end{lemma}

\begin{proof}
We move the terms with $U$ to the right side. Then $\langle v,-\bar\Omega\partial_\tau z-\nu\Delta z\rangle=G_1(z)$, and $|G_1(z)|\le C_R\|\nabla z\|_2$ if $z$ is supported in $r<R$. Here $C_R$ grows at most like a power of $R$, because $(1+r)^{-2}v\in L^2$.

\emph{Step 1.} Consider one harmonic $v_k=\nabla^\perp\chi_k$ and a cut-off function $\lambda(r)$. In the annulus $1<r<R$ the field $\nabla^\perp(\lambda\chi_k)$ satisfies the same relation with test fields of harmonic $k$ that vanish on both circles, with another functional that is bounded by $C_{R,k}\|\nabla z\|_2$. Let $v'$ be the solution of this Stokes problem in $H^1_0$. The difference $d$ is a solenoidal $L^2$ field whose normal component vanishes on the boundary, and it is orthogonal to $(ik\bar\Omega+\mathbb A)z$ for all smooth $z$ in the domain of the Stokes operator $\mathbb A$ of the annulus. Since $\mathbb A$ is self-adjoint and positive, $d=0$. So $v_k\in H^1$ near the wall and locally, and $v_k=0$ on the wall.

\emph{Step 2.} Now we test the equation of $v_k$ with $\nabla^\perp(\lambda^2\bar\chi_k)$ and take the real part. This gives
\[
 \nu\|\lambda\nabla v_k\|_2^2\le C_R\big(\|(G_1)_k\|^2+(1+|k|)\|v_k\|^2_{L^2(r<R)}\big),
\]
where $\|(G_1)_k\|$ is the norm of the harmonic $k$ of $G_1$ with respect to $\|\nabla z\|_2$. The factor $|k|$ comes from the time derivative, where $\lambda$ is differentiated. For $|k|\ge6$ we have $v_k=(1-i\gamma_{|k|}\sgn k)(z_0)_k$, and \eqref{eq:plus} contains $C_1\gamma_{|k|}|k|\bar\Omega\|z_k\|_2^2$. So the right side can be summed over $k$.
\end{proof}

\subsection*{Cutting out a box}
Let $v_s=(a,b)=\nabla^\perp\chi$ be the steady part of $v$ and
\[
 V=\nabla^\perp(\zeta\chi),\qquad\text{extended by $0$ to the whole plane.}
\]
So $V=v_s$ outside the box $|x|<q$, $|y|<s_2$. We use the numbers
\begin{align*}
 d_\zeta&=\Big(\int\sup_y|\nabla\zeta|^2dx\Big)^{1/2}\le0.310,\\
 d_\zeta'&=\Big(\int\sup_yy^2(|\zeta_{xx}|+2|\zeta_{xy}|+|\zeta_{yy}|)^2dx\Big)^{1/2}\le0.967,
\end{align*}
the first two bounds $o_1=0.0123$ and $o_2=0.0037$ of Proposition~\ref{prop:flowbounds}, and the best constant $C_H\le1.278$ in
\[
 \Big\|\int_y^\infty g\,dy'\Big\|_{L^2(0,\infty)}\le C_H\|yg\|_{L^2(0,\infty)}
\]
for functions $g$ with support in $[s_1,s_2]$. It is $(\frac14+\omega^2)^{-1/2}$, where $\omega$ is the first positive root of $\tan(\omega\ln\frac{s_2}{s_1})=4\omega/(4\omega^2-1)$. Without the condition on the support the constant is $2$.

\begin{lemma}\label{lem:box}
$V$ is the solution of the Oseen system \eqref{eq:oseen} in the plane, in the sense of Section~\ref{sec:oseen}, for the sum of the following right sides.

\textup{(a)} A force $f^\square$ that vanishes outside the box. With $\mathcal G=\|\nabla v\|_2$ and $T_g=(\eta\nu)^{1/2}G_*$ its components satisfy $\|f^\square_i\|_{1,2}\le F_i$, where
\begin{align*}
 F_1&=\big\{(2t_1)^{1/2}+(p+q)^{1/2}(t_3^{1/2}+C_Ht_4^{1/2})+2(2(q-p)t_5)^{1/2}\\
 &\qquad+4(qt_6)^{1/2}+2^{3/2}o_2j_2\big\}\mu+2(T_g+\nu\mathcal G)(d_\zeta+d_\zeta'),\\
 F_2&=\big\{(2(q-p)t_2)^{1/2}+2(2qt_6)^{1/2}+2o_2j_2\big\}\mu+2(T_g+\nu\mathcal G)d_\zeta .
\end{align*}

\textup{(b)} The divergence of the tensor $-\mathcal T''$, where $\mathcal T''$ is the tensor of Lemma~\ref{lem:wake}.

\textup{(c)} The divergence of a tensor that has only the entry $T_{11}$, with
\begin{align*}
 \|T_{11}\|_2&\le\mathcal T_1:=(t_9^{1/2}+2)\mu,\\
 \|\partial_yT_{11}\|_2&\le\mathcal T_1':=2(\sup\zeta|u_1|+\sup\zeta|u_2|)\mathcal G+(t_{10}^{1/2}+2t_6^{1/2}+1)\mu+0.01\mathcal G .
\end{align*}
The two suprema are bounded in Proposition~\ref{prop:flowbounds}.

\textup{(d)} The divergence of a tensor with norm at most
\[
 T_0=\big(t_7^{1/2}+1.7+(2t_8)^{1/2}+2^{1/2}o_1j_2\big)\mu+T_g .
\]

\textup{(e)} The force $\partial_x(He_1)$.
\end{lemma}

\begin{proof}
Let $\sigma=\nabla^\perp\varsigma$ with $\varsigma\in C_c^\infty(\R^2)$ odd in $y$. The field $\sigma'=\nabla^\perp(\zeta\varsigma)$ is an admissible test field for \eqref{eq:v}. We compare the terms for $V$ and $\sigma$ with those for $v_s$ and $\sigma'$.

\emph{Step 1. Transport.} From $V\cdot\sigma=\nabla(\zeta\chi)\cdot\nabla\varsigma$ and an integration by parts we get
\begin{align*}
 \int(\partial_xV\cdot\sigma-\partial_xv_s\cdot\sigma')={}&\int(\chi\nabla\zeta_x+\zeta_x\nabla\chi+2\chi_x\nabla\zeta)\cdot\nabla\varsigma\\
 &+\int\chi_x\Delta\zeta\,\varsigma .
\end{align*}
We insert $\nabla\varsigma=(-\sigma_2,\sigma_1)$, $\chi_x=-b$ and $\chi_y=a$. In the last integral we write $\varsigma(x,y)=\int_0^y\sigma_1dy'$ and exchange the order of integration. The result is a force. For $y>0$ its components are
\begin{align*}
 f_1&=-A'(Ba+B'\chi)+2AB'b+\int_y^\infty(AB''+A''B)\,b\,dy',\\
 f_2&=-3A'Bb+A''B\chi ,
\end{align*}
and $f_1$ is even in $y$. We have $\int|A'|dx=2$ and $\int A\,dx=p+q$, and $A''$ is supported on a set of measure $2(q-p)$. So the Cauchy--Schwarz inequality in $x$ gives the terms with $t_1,\dots,t_5$. For the integrals over $(y,\infty)$ we use Hardy's inequality, with the constant $C_H$ for the part with $B''$.

\emph{Step 2. Stresses.} All other first order terms of \eqref{eq:v} have the form $-\int\mathcal S:\nabla\sigma'$ with the stress
\[
 \mathcal S=-(u\otimes v_s+v_s\otimes u)-(\tilde U\otimes\tilde v+\tilde v\otimes\tilde U)_0+\mathcal S_g .
\]
Here $\mathcal S_g$ represents the steady part of $g_*$. It exists by Riesz's theorem, and $\|\mathcal S_g\|_2\le T_g$. Since $\sigma'=\zeta\sigma+\varsigma\nabla^\perp\zeta$, we have
\[
 \mathcal S:\nabla\sigma'=\zeta\,\mathcal S:\nabla\sigma+(\mathcal S\nabla\zeta)\cdot\sigma+(\mathcal S^T\nabla^\perp\zeta)\cdot\nabla\varsigma+\varsigma\,\mathcal S:\nabla\nabla^\perp\zeta .
\]
The first term belongs to the tensor $\zeta\mathcal S$. The others are forces that are supported in the box. For the last one we use again $\varsigma=\int_0^y\sigma_1$ and Hardy's inequality with the constant $2$.

A multiple of the unit matrix may be subtracted from $\mathcal S$. If $\mathcal S$ is symmetric with trace zero, then $|\mathcal Se|=2^{-1/2}|\mathcal S||e|$ and $|\mathcal S:\nabla\nabla^\perp\zeta|\le|\mathcal S||\nabla^2\zeta|$. For $u\otimes v_s+v_s\otimes u$ without its trace $|\mathcal S|=2^{1/2}|u||v_s|$. So the first stress contributes to $f_1$ at most
\[
 (2q)^{1/2}\big(2\|\,|u||v_s||\nabla\zeta|\,\|_2+2\|\,|u||v_s|2^{1/2}y|\nabla^2\zeta|\,\|_2\big)\le4(qt_6)^{1/2}\mu ,
\]
and the first two forces give $2(2qt_6)^{1/2}\mu$ in $f_2$. The second stress is at most $2^{1/2}A_2(|\tilde v|^2)_0^{1/2}$ and gives the terms with $o_2$. (In $f_1$ the norms of two nonnegative functions are added. Their sum is at most $2^{1/2}$ times the norm of the sum.) The stress $\mathcal S_g$ gives those with $T_g$.

\emph{Step 3. Viscosity.} We have $\int\nabla V:\nabla\sigma=\int\Delta(\zeta\chi)\Delta\varsigma$ and $\int\nabla v_s:\nabla\sigma'=\int\Delta\chi\,\Delta(\zeta\varsigma)$. The difference is
\[
 \int(\chi\Delta\zeta+2\nabla\zeta\cdot\nabla\chi)\Delta\varsigma-\int\Delta\chi(2\nabla\zeta\cdot\nabla\varsigma+\varsigma\Delta\zeta).
\]
The first integral is a tensor with norm at most $(2t_8)^{1/2}\mu$. The second one consists of forces, and $\|\Delta\chi\|_2\le\mathcal G$.

\emph{Step 4. The tensors.} The trace-free part of $-\zeta(u\otimes v_s+v_s\otimes u)$ has, up to a multiple of the unit matrix, the entries $-2\zeta(u_1a-u_2b)$, $-\zeta(u_2a+u_1b)$ and $0$. We split it with $1=K+(1-K)$. The parts with $K$ are bounded by $t_9$ and $t_7$. The parts with $1-K$ are $-\mathcal T=-\mathcal T'-\mathcal T''$, since $\zeta=1$ there.

In $\partial_yT_{11}$ the derivative falls on $a$ or $b$, on $u$, or on the cut-off functions. Here $2|\partial_y\zeta||u_1a-u_2b|\le2|\nabla\zeta||u||v_s|$. The term $2\zeta|\partial_yu_2||b|$ is at most $0.6\mu$ in $L^2$. For $r<R_1$ this follows from Proposition~\ref{prop:flowbounds} and $t_{12}$. For $r>R_1$ we use $|\partial_yu_2|\le1.7r^{-3/2}$ and $b=-\psi_x+\partial_x(\mathcal E_0\phi)$. The arguments of \eqref{eq:phiy} and \eqref{eq:psiy} give $\|r^{-3/2}b\|_{L^2(r>R_1)}\le0.026\mu$. The term with $\partial_yK$ is at most $0.1\mu$, because $|\partial_yK|\le1.71|y|/r^2$ and $|yu_1|\le0.57$ for $r>R_2$.

\emph{Step 5. Uniqueness.} Let $V'$ be the solution given by the Fourier multipliers for all these right sides, and let $D=V-V'$. Then $D$ is a tempered solenoidal field with $-\nu\Delta D+\partial_xD+\nabla P=0$. So its Fourier transform is supported at $\xi=0$, and $D$ is a polynomial. By Lemmas~\ref{lem:oseen} and \ref{lem:H} the integral of $|V'|^2$ over the box $|x|<R$, $|y|<R^{0.6}$ is $O(R)$. By \eqref{eq:psiy} and \eqref{eq:phiy} the integral of $|V|^2$ over this box is $O(R^{1.2})$. A polynomial $D\ne0$ would give at least $cR^{1.6}$. Hence $D=0$.
\end{proof}

\begin{lemma}\label{lem:sections}
Let $\varrho_1=0.186$, $\hat F_1=F_1+1.26\mu$, $\hat F_2=F_2+0.06\mu$ and
\[
 \Lambda=(2\nu)^{-1/2}T_0+\tfrac12(\mathcal T_1\mathcal T_1')^{1/2}+0.031 .
\]
For every $x$ we have on the part $r>R_1$ of the vertical line through $x$
\[
 \|a(x,\cdot)\|_2\le M_1:=\hat F_1+\tfrac12\hat F_2+\Lambda,\qquad\|b(x,\cdot)\|_2\le M_2:=\tfrac12(\hat F_1+\hat F_2)+\Lambda .
\]
Moreover
\[
 \Big(\int\sup_y\theta_1b^2dx\Big)^{1/2}\le S_2:=\varrho_1(F_1+F_2)+\Lambda+1.4\mu ,
\]
and $R^{-1}\int_{|x|<R}\|v_s(x,\cdot)\|^2_{L^2(r>R_1)}dx\to0$ as $R\to\infty$.
\end{lemma}

\begin{proof}
For $r>R_1$ we have $v_s=V$. Lemma~\ref{lem:oseen}(a) and (c), Lemma~\ref{lem:H} and Lemma~\ref{lem:wake}(b) give the first two bounds. The part $H$ contributes at most $3(0.007\cdot0.005)^{1/2}+0.7(2\nu)^{-1/2}0.005\le0.031$. In the third bound we use Lemma~\ref{lem:wake}(c) for $\mathcal T''$. For the force $f^\square$ we use Lemma~\ref{lem:oseen}(d). The number $\varrho_1$ is an upper bound of $(\int\sup_y\theta_1g^2dx)^{1/2}$, where $g$ is the right side in Lemma~\ref{lem:oseen}(d) for forces with $\|f_1\|_{1,2}+\|f_2\|_{1,2}=1$. The last statement follows from the statements in Lemmas~\ref{lem:oseen} and \ref{lem:H} on $|x|\to\infty$.
\end{proof}

\subsection*{The energy of the abstract part}
The next lemma is the energy identity for \eqref{eq:v}. It bounds the gradient of $v$.

\begin{lemma}\label{lem:energy}
$\nabla v\in L^2$. The number $X=\nu\|\nabla v\|_2^2=\nu\mathcal G^2$ satisfies
\[
 X\le36.35\mu^2+1.02\,V_W+2sC_e\mu+0.01S_2+3\cdot10^{-4}\mathcal G,
\]
where $V_W=(\eta X+C_0j_2^2\mu^2)^{1/2}$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Let $Z_R$ be the fourth power of a smooth cut-off function that is $1$ for $|x|,|y|<R$ and $0$ if $|x|$ or $|y|$ is larger than $2R$. Write $v=\nabla^\perp\chi^v$, where $\chi^v$ vanishes on the wall. By Lemma~\ref{lem:reg} we may test \eqref{eq:v} with $\nabla^\perp(Z_R\chi^v)$. (The oscillating part can have a net swirl. There we choose $Z_R(\chi^v-\chi^v_\infty)+\chi^v_\infty$ with the mean value $\chi^v_\infty(\tau)$ over $R<r<2R$.) This gives
\begin{equation}\label{eq:energy}
 \nu\int Z_R|\nabla v|^2=-\langle Z_Rv,Sv\rangle+g_*(\nabla^\perp(Z_R\chi^v))-\int H\,\partial_x\partial_y(Z_R\chi)+\mathrm{rest}.
\end{equation}

\emph{Step 2.} The rest consists of terms with derivatives of $Z_R$. Those that come from the transport are bounded by $CR^{-1}\int(|v|^2+R^{-2}|\chi^v|^2)$ over the region $R<\max(|x|,|y|)<2R$. For the steady part $|\chi(x,y)|^2\le|y|\|a(x,\cdot)\|_2^2$. So by Lemma~\ref{lem:sections} the rest from the transport tends to $0$. (In this step and in the next one we only need that $M_1$, $M_2$ and $S_2$ are finite. This follows from Lemma~\ref{lem:oseen}(a) and (b) without $\partial_yT_{11}$, and the norm $\mathcal G$ in $F_i$ is needed in the box only.) The rest from the time derivative is at most $C\sum|k|\|v_k\|^2$ over the same region. It tends to $0$ as well, because the sum over the whole domain is finite; see the end of the proof of Lemma~\ref{lem:reg}. The viscous terms are at most $CR^{-1/2}\mathcal G(2R)^{1/2}$, where $\mathcal G(R)$ is the integral of $|\nabla v|^2$ over the region $|x|,|y|<R$.

\emph{Step 3.} The integral $\langle v,Sv\rangle$ converges absolutely. For $r>R_2$ this follows from \eqref{eq:wake}--\eqref{eq:psiy}. So we have $\mathcal G(R)\le C+CR^{-1/2}\mathcal G(2R)^{1/2}$ for large $R$. If $\mathcal G(R)\le CR^m$, then this gives $\mathcal G(R)\le C+CR^{(m-1)/2}$. By Lemma~\ref{lem:reg} the function $\mathcal G(R)$ grows at most like a power of $R$. So after finitely many steps we see that it is bounded. Hence $\nabla v\in L^2$, all terms of the rest tend to $0$, and we may pass to the limit in \eqref{eq:energy}.

\emph{Step 4.} By Proposition~\ref{prop:forms}(a) and Lemma~\ref{lem:strain} the first term of \eqref{eq:energy} is at most $36.35\mu^2$. By \eqref{eq:v} the second one is at most $1.02V_W+2s(C_e\mu+3\cdot10^{-4}\mathcal G)$. Here we used Proposition~\ref{prop:explicit}(b) for the functionals, and $2s\le1$. In the third one $\partial_x\partial_y\chi=\partial_xa=-\partial_yb$. So it is $-\int\partial_yH\,b\le\|\theta_1^{-1/2}\partial_yH\|_{L^2_xL^1_y}S_2\le0.01S_2$.
\end{proof}

The right side of the inequality for $X$ is a concave increasing function of $X$. So the inequality implies $X\le X_*$, where $X_*(\mu,s)$ is the fixed point. All quantities $F_i$, $T_0$, $\mathcal T_1$, $\mathcal T'_1$, $M_i$ and $S_2$ are increasing functions of $\mathcal G$, $\mu$ and $s$. From now on they are evaluated with $\mathcal G=(X_*/\nu)^{1/2}$.

\begin{lemma}\label{lem:osc}
Let $P=2\pi/\bar\Omega$ be the period and $\mathcal M=(2.31j_2+t_{18}^{1/2})\mu$. Then $\|\tilde v\|_2\le j_2\mu$, and
\begin{gather*}
 \sup_\tau\|\tilde v(\tau)\|_2^2\le j_2^2\mu^2+2P(\mathcal M\mathcal G+G_*V_W),\\
 \|\tilde v\|_4^4\le V_4^2:=0.17093\,\sup_\tau\|\tilde v(\tau)\|_2^2\,\mathcal G^2 .
\end{gather*}
\end{lemma}

\begin{proof}
The oscillating part of \eqref{eq:v} is the equation
\[
 \bar\Omega\partial_\tau\tilde v+\partial_x\tilde v-\nu\Delta\tilde v+\nabla p=\tilde g_*-\Div\tilde{\mathcal S},\qquad\mathcal S=(U-e_1)\otimes v+v\otimes(U-e_1).
\]
We pair it with $\tilde v$ over the time interval between $\tau_1$ and $\tau_2$, where $\tau_1<\tau_2<\tau_1+2\pi$. The transport drops out, and the viscous term has a sign.

The oscillating part of $\mathcal S$ is that of $(U-e_1)\otimes\tilde v+\tilde v\otimes(U-e_1)+\tilde U\otimes v_s+v_s\otimes\tilde U$. Removing the mean does not increase the $L^2$ norm in time. We have $|U-e_1|\le2.31$, and a symmetric stress sees only the strain of $\tilde v$. So this pairing is at most $P\,\mathcal M\mathcal G$. The functional $\tilde g_*$ is applied to $\tilde v$ times the characteristic function of the interval. This field does not have the symmetry \eqref{eq:sym}, but we may project it onto the fields that do. The result is at most $P\,G_*V_W$, because $\|\cdot\|_W$ contains no time derivative.

So $\|\tilde v(\tau_2)\|_2^2\le\|\tilde v(\tau_1)\|_2^2+2P(\mathcal M\mathcal G+G_*V_W)$, and we take the average over $\tau_1$. The last inequality is that of Gagliardo and Nirenberg with its best constant $2/\|Q\|_2^2=0.170927\dots$ from \cite{Weinstein}, applied to $|\tilde v|$ at each time.
\end{proof}
\section{The quadratic term}\label{sec:quadratic}

We keep the assumptions \eqref{eq:fbounds}. So $w=v+2Xc$ and $\delta=2\sum\beta_i^{1/2}c_id_i$, and we have to bound
\[
 N(\sigma)=-\langle w\otimes w,\nabla\sigma\rangle-\delta\langle w,\partial_\tau\sigma\rangle\qquad(\sigma\in\D).
\]
Put $c_W=(\eta\nu)^{-1/2}=9.129$.

\subsection*{How the terms add}
Let $\mathcal S$ be a symmetric tensor field with the trace-free part $\mathcal S_*$. Only the strain of $\sigma$ sees $\mathcal S_*$. The square of the norm of the strain is $\frac12\|\nabla\sigma\|_2^2$, because $\sigma$ is solenoidal and vanishes on the wall. Hence $|\langle\mathcal S,\nabla\sigma\rangle|\le2^{-1/2}\|\mathcal S_*\|_2\|\nabla\sigma\|_2$. In two dimensions $|(p\otimes p')_*+(p'\otimes p)_*|=2^{1/2}|p||p'|$. So
\begin{equation}\label{eq:pair}
\begin{split}
 |\langle p\otimes p'+p'\otimes p,\nabla\sigma\rangle|&\le c_W\|\,|p||p'|\,\|_2\,(\eta\nu)^{1/2}\|\nabla\sigma\|_2,\\
 |\langle p\otimes p,\nabla\sigma\rangle|&\le\tfrac12c_W\|p\|_4^2\,(\eta\nu)^{1/2}\|\nabla\sigma\|_2 .
\end{split}
\end{equation}
Let $\varsigma$ be the steady part of the stream function of $\sigma$. The strong norm controls more than $\|\cdot\|_W$. With
\[
 Q(\sigma)^2=\int_{r>250}w_0|\nabla(U_0\cdot\nabla\varsigma)|^2
\]
Proposition~\ref{prop:forms}(d) says that
\begin{gather}
 \eta\nu\|\nabla\sigma_0\|_2^2+\eta\nu\|\nabla\tilde\sigma\|_2^2+C_0\|\tilde\sigma\|_2^2+Q(\sigma)^2\le\|\sigma\|_+^2/0.95,\label{eq:parts}\\
 \Big(\int_{r>250}w_0(\partial_x\partial_y\varsigma)^2\Big)^{1/2}\le1.6^{1/2}\big(0.03^{1/2}(\eta\nu)^{1/2}\|\nabla\sigma_0\|_2+Q(\sigma)\big).\label{eq:xy}
\end{gather}
The terms of $N$ are paired with different parts of $\sigma$, and this is why they add like the sides of a right triangle.

\subsection*{The explicit part}
By Proposition~\ref{prop:explicit} and \eqref{eq:pair}, the term $4\langle Xc\otimes Xc,\nabla\sigma\rangle$ is at most $E_1(\eta\nu)^{1/2}\|\nabla\sigma\|_2$ with $E_1=2c_W\zeta_4^2s^2$. In the mixed term $2(Xc\otimes v+v\otimes Xc)$ we treat first everything except the products of the steady parts for $r>\rho_1:=12{,}441$. This gives
\[
 E_2=2c_Ws\,(90.1j_2+t_{19}^{1/2})\,\mu .
\]
(The oscillating tail of $Xc$ for $r>\rho_1$ is covered by the rounding of $t_{19}$.) For the products of $v_s=(a,b)$ and $X_s=(A,B)$ in $r>\rho_1$ we write
\[
 2(v_s\otimes X_s+X_s\otimes v_s):\nabla\sigma=4(aA-bB)\,\partial_x\sigma_1+2(aB+bA)(\partial_y\sigma_1+\partial_x\sigma_2).
\]
On every vertical line Lemma~\ref{lem:sections} and Proposition~\ref{prop:explicit} give bounds for these products. With $\rho_2=1.9\cdot10^8$ the terms without $aA$ are at most $E_3(\eta\nu)^{1/2}\|\nabla\sigma\|_2$, where
\[
 E_3=2c_Ws\big\{2(M_1+M_2)(2.07\rho_1^{-1/2}+103\rho_2^{-1/2})+1.7S_2\big\},
\]
because $\int\max(|x|,\rho_1)^{-2}dx=4/\rho_1$. The term $4aA\,\partial_x\sigma_1$ is paired with the left side of \eqref{eq:xy}. For this we need
\begin{gather*}
 \Big(\int_{r>\rho_1}\frac{a^2A^2}{w_0}\Big)^{1/2}\le sM_1\big(18.7^2I_1(\rho_1)+44^2I_1(\rho_2)\big)^{1/2},\\
 I_1(\rho)=\frac2{w_0(\rho)}+2\int_\rho^\infty\frac{dx}{xw_0(x)} .
\end{gather*}

\subsection*{The oscillating part}
By Lemma~\ref{lem:osc} the term $\langle\tilde v\otimes\tilde v,\nabla\sigma\rangle$ is at most $E_4(\eta\nu)^{1/2}\|\nabla\sigma\|_2$ with $E_4=\frac12c_WV_4$.

\subsection*{The square of the steady part}
Near the cylinder we use the inequality of Gagliardo and Nirenberg. With Proposition~\ref{prop:forms} it gives
\begin{align*}
 \|\kappa a\|_4^2&\le L_a:=0.17093^{1/2}t_{11}^{1/2}\mu(\mathcal G+t_{13}^{1/2}\mu),\\
 \|\kappa b\|_4^2&\le L_b:=0.17093^{1/2}t_{12}^{1/2}\mu(\mathcal G+t_{14}^{1/2}\mu).
\end{align*}
Since $\|\nabla a\|_2\|\nabla b\|_2\le\frac12\mathcal G^2$, we also have
\begin{align*}
 \|\kappa a\|_4\|\kappa b\|_4\le L_{ab}:={}&0.17093^{1/2}(t_{11}t_{12})^{1/4}\mu\\
 &\times\Big(\tfrac12\mathcal G^2+\mathcal G\mu(t_{13}+t_{14})^{1/2}+(t_{13}t_{14})^{1/2}\mu^2\Big)^{1/2}.
\end{align*}
In the same way $\|\kappa_1v_s\|_4^2\le L_1:=0.17093^{1/2}(t_{15}+t_{16})^{1/2}\mu(\mathcal G+t_{17}^{1/2}\mu)$.

We split $1=\kappa_1^4+(\kappa^4-\kappa_1^4)+(1-\kappa^4)$ and write
\[
 (v_s\otimes v_s):\nabla\sigma=(a^2-b^2)\partial_x\sigma_1+ab(\partial_y\sigma_1+\partial_x\sigma_2).
\]
The term $a^2\partial_x\sigma_1$ in the second and in the third region is treated below. Let $P^2=4(\partial_x\sigma_1)^2+(\partial_y\sigma_1+\partial_x\sigma_2)^2$, so that $\|P\|_2=\|\nabla\sigma\|_2$. What is left is at most $\frac12|v_s|^2P$ in the first region and $(|ab|+\frac12b^2)P$ in the others. We have $\kappa^4-\kappa_1^4\le\kappa^4$ and $1-\kappa^4=\theta_1$. The three weights are nonnegative and add up to $1$. So by the convexity of the square the three regions together contribute at most $(B_1^2+B_2^2+B_3^2)^{1/2}(\eta\nu)^{1/2}\|\nabla\sigma_0\|_2$ with
\[
 B_1=\tfrac12c_WL_1,\qquad B_2=c_W(L_{ab}+\tfrac12L_b),\qquad B_3=c_W(M_1+\tfrac12M_2)S_2 .
\]
In the third region we used $\|\theta_1^{1/2}ab\|_2\le\sup_x\|a(x,\cdot)\|_2(\int\sup_y\theta_1b^2dx)^{1/2}$, and the same for $b^2$.

\subsection*{The term \texorpdfstring{$a^2$}{a squared}}
The function $1-\kappa_1^4$ vanishes for $r<250$. So $\int(1-\kappa_1^4)a^2\,\partial_x\partial_y\varsigma$ is paired with the left side of \eqref{eq:xy}. For $r<3R_1$ we use $L_a$. For $r>R_1$ we have on every vertical line
\[
 \int a^4dy\le\sup a^2\int a^2dy\le M_1^3\|\partial_ya(x,\cdot)\|_2 .
\]
Since $a$ is even in $y$, only the part of the line with $r>R_1$ is needed for this. Since $w_0$ increases,
\begin{gather*}
 \int(1-\kappa_1^4)\frac{a^4}{w_0}\le\frac{L_a^2}{w_0(250)}+M_1^3\,\mathcal G\,I_0^{1/2},\\
 I_0=\int_\R w_0(\max(|x|,R_1))^{-2}dx\le377 .
\end{gather*}
The integral converges because $w_0$ grows like $r^{0.8}$. Together with the term $4aA$ this gives $Q_1\big(0.03^{1/2}(\eta\nu)^{1/2}\|\nabla\sigma_0\|_2+Q(\sigma)\big)$ with
\begin{align*}
 Q_1=1.6^{1/2}\Big\{&\Big(\frac{L_a^2}{w_0(250)}+M_1^3\,\mathcal G\,I_0^{1/2}\Big)^{1/2}\\
 &+4sM_1\big(18.7^2I_1(\rho_1)+44^2I_1(\rho_2)\big)^{1/2}\Big\}.
\end{align*}

\subsection*{Products of the steady and the oscillating part}
We have $\|\kappa|v_s||\tilde v|\|_2^2\le(L_a+L_b)V_4$. For the rest we note that $1-\kappa^2\le\theta_1$. On each line $\sup_y|\tilde v|^2\le\|\tilde v(x,\cdot)\|_2\|\partial_y\tilde v(x,\cdot)\|_2$, and the same holds with $x$ and $y$ exchanged. So the part with $a$ is at most $M_1^2j_2\mu\mathcal G$, and the part with $b$ is at most $S_2^2\sup_x\|\tilde v(x,\cdot)\|_2^2\le S_2^2j_2\mu\mathcal G$. These products oscillate. So they are paired with $\nabla\tilde\sigma$ only, with the constant
\[
 B_4=c_W\big\{(L_a+L_b)V_4+(M_1^2+S_2^2)\,j_2\mu\,\mathcal G\big\}^{1/2}.
\]

\subsection*{The change of the frequency}
We have $-\delta\langle w,\partial_\tau\sigma\rangle=\delta\langle\partial_\tau\tilde w,\tilde\sigma\rangle$. The part with $2Xc$ is at most $D_1C_0^{1/2}\|\tilde\sigma\|_2$, where $D_1=4D_2C_0^{-1/2}s^2$. For the part with $\tilde v$ we use the equation of $\tilde v$ from the proof of Lemma~\ref{lem:osc}. It expresses $\bar\Omega\partial_\tau\tilde v$ by terms that are controlled, and it gives the bound $D_3\|\sigma\|_W$ with
\[
 D_3=\frac{2Ds}{\bar\Omega}\big\{G_*+c_W(\nu\mathcal G+j_2\mu+\mathcal M)\big\}.
\]

\subsection*{The result}
We collect the terms and use \eqref{eq:parts} and the Cauchy--Schwarz inequality.

\begin{proposition}\label{prop:N}
Under the assumptions \eqref{eq:fbounds} we have $|N(\sigma)|\le\mathbf N\,\|\sigma\|_+$, where
\begin{gather*}
 \mathbf N=0.95^{-1/2}\big\{(\mathbf V^2+Q_1^2+D_1^2)^{1/2}+D_3\big\},\\
 \mathbf V=E_1+E_2+E_3+E_4+\Big\{\Big((B_1^2+B_2^2+B_3^2)^{1/2}+0.03^{1/2}Q_1\Big)^2+B_4^2\Big\}^{1/2}.
\end{gather*}
For $0\le\mu\le1$ and $s=(\mu(1-\mu))^{1/2}$ we have $\mathbf N\le\mathbf N_*:=6.52\cdot10^5$.
\end{proposition}

The last statement is a computation with explicit formulas. All quantities are increasing in $\mu$ and in $s$ if these are considered as independent. So on each of $500$ intervals of $\mu$ we evaluate $\mathbf N$ in ball arithmetic at the right end point with the largest $s$ of the interval. Instead of $X_*$ we use a number $X$ for which the right side in Lemma~\ref{lem:energy} is at most $X$. The maximum is attained near $\mu=0.862$ and $s=0.345$. For the reader who wants to repeat the computation we give the values there, rounded to three digits:
\begin{align*}
 \mathcal G&=33.6,& M_1&=242,& M_2&=162,& S_2&=96.7,\\
 V_4&=4.41\cdot10^3,& L_a&=4.48\cdot10^4,& E_1&=1.14\cdot10^5,& E_2&=5.69\cdot10^4,\\
 E_3&=1.17\cdot10^3,& E_4&=2.01\cdot10^4,& B_1&=1.13\cdot10^5,& B_2&=1.75\cdot10^5,\\
 B_3&=2.85\cdot10^5,& B_4&=1.58\cdot10^5,& Q_1&=1.45\cdot10^5,& D_1&=3.70\cdot10^4,
\end{align*}
$D_3=1.32\cdot10^4$ and $\mathbf N=6.49\cdot10^5$.

\subsection*{The part that is not bounded in \texorpdfstring{$W'$}{W'}}
The functional $N$ is not bounded in $W'$, because of the products $a^2$ and $aA$ far out. We separate them. Let $\theta_2(r)=\sigma_5(\ln(r/\rho_1)/\ln3)$ and
\begin{equation}\label{eq:newH}
 H'=-\theta_1(a^2+4\theta_2aA),\qquad N(\sigma)=N_g(\sigma)+\int H'\,\partial_x\partial_y\varsigma .
\end{equation}

\begin{lemma}\label{lem:weak}
We have $\|N_g\|_{W'}\le6.93\cdot10^5$ and
\begin{gather*}
 \|H'\|_3\le1.9\cdot10^4,\qquad\|\nabla H'\|_{3/2}\le1.4\cdot10^4,\\
 \|\theta_1^{-1/2}\partial_yH'\|_{L^2_xL^1_y}\le2.6\cdot10^4,\qquad\|w_0^{-1/2}H'\|_2<\infty .
\end{gather*}
\end{lemma}

\begin{proof}
For $N_g$ we use the same estimates as before, with three changes. In the second region the whole tensor $v_s\otimes v_s$ is now bounded by $\frac12c_W(L_a+L_b)$ instead of $B_2$. Between $\rho_1$ and $3\rho_1$ the product $aA$ adds $2c_W\cdot18.7sM_1(2+2\ln3)^{1/2}$ to $\mathbf V$. The terms with $Q_1$ are absent. The bound follows by the same computation as for $\mathbf N_*$.

For $H'$ we have $\int_{r>R_1}a^6\le\int\sup_y a^4\int a^2\,dy\,dx\le M_1^4\mathcal G^2$ and hence $\|a\|_6\le(M_1^2\mathcal G)^{1/3}$. In the same way $\|A\|_6\le((1.7s)^2\cdot5s)^{1/3}$. The derivatives are estimated by H\"older's inequality, where $|\nabla\theta_1|\le4\theta_1^{1/2}\kappa\cdot2.69/r$. The last norm is finite by the estimates of $a^4/w_0$ and $a^2A^2/w_0$ above.
\end{proof}
\section{The end of the proof}\label{sec:end}

In this section we prove Theorem~\ref{thm:main}, assuming the propositions of Section~\ref{sec:facts}. Let
\[
 \mathbf b=\frac{\mathbf N_*}{(1-R)^2}\le8.77\cdot10^5,\qquad\text{so that}\qquad 4\,\mathbf b\,F_*\le0.716<1 .
\]
Let $\varphi$ be the smaller root of $\varphi=F_*+\mathbf b\varphi^2$ and let $\varphi_1=\varphi/(1-R)$. Then $\varphi\le2.67\cdot10^{-7}$ and $\varphi_1\le3.1\cdot10^{-7}$.

\subsection*{The fixed point problem}
Let $\mathcal K$ be the set of all pairs $(g,H)$ with the following properties. We have $g\in W'$, and $H$ is a steady function that is even in $y$ and vanishes for $r<R_1$. The functional $f$ of \eqref{eq:split} satisfies $\|f\|_{Z'}\le\varphi$. Moreover
\begin{gather*}
 \|g\|_{W'}\le1.02\varphi,\qquad\|H\|_3\le0.007\varphi_1,\qquad\|\nabla H\|_{3/2}\le0.005\varphi_1,\\
 \|\theta_1^{-1/2}\partial_yH\|_{L_x^2L_y^1}\le0.01\varphi_1,\qquad\|w_0^{-1/2}H\|_2\le C ,
\end{gather*}
where $C$ is a large constant. By \eqref{eq:xy} the last condition makes $\int H\partial_x\partial_y\psi_0$ continuous on $Z$. The set $\mathcal K$ is convex. It is compact in the weak topology of $W'\times L^3$, because all norms that occur are weakly lower semicontinuous.

For $(g,H)\in\mathcal K$ let $f'=(1+\mathsf K)^{-1}f$, and let $(w,\delta)$ be the solution of \eqref{eq:lin} for the right side $f'$. By Remark~\ref{rem:solve}
\begin{equation}\label{eq:lin2}
 \langle w,L^*z\rangle+\delta\langle\partial_\tau U,z\rangle=f(z)\qquad(z\in\D),\qquad\|f'\|_{Z'}\le\varphi_1 .
\end{equation}
Since $f'=f-\mathsf Kf'$, the functional $f'$ has the form \eqref{eq:split} with the same $H$ and with $g'=g-\mathsf Kf'$, and $\|g'\|_{W'}\le1.02\varphi+R\varphi_1\le1.02\varphi_1$. So $f'/\varphi_1$ satisfies \eqref{eq:fbounds}, and the results of Sections~\ref{sec:abstract} and \ref{sec:quadratic} apply to $w/\varphi_1$. With the notation of \eqref{eq:newH} we define
\[
 \Phi(g,H)=(-F-N_g,\ H') .
\]
The functional that belongs to this pair is $-F-N$. By Propositions~\ref{prop:F} and \ref{prop:N} its norm in $Z'$ is at most $F_*+\mathbf N_*\varphi_1^2=F_*+\mathbf b\varphi^2=\varphi$. By Lemma~\ref{lem:weak}
\[
 \|F+N_g\|_{W'}\le F_*+6.93\cdot10^5\varphi_1^2\le\varphi+0.41\cdot10^5\varphi_1^2\le1.02\varphi ,
\]
and $\|H'\|_3\le1.9\cdot10^4\varphi_1^2\le0.006\varphi_1$. The other norms of $H'$ are treated in the same way. So $\Phi$ maps $\mathcal K$ into itself.

\begin{lemma}\label{lem:cont}
$\Phi$ is weakly continuous on $\mathcal K$.
\end{lemma}

\begin{proof}
Let $(g_n,H_n)\to(g,H)$ weakly in $\mathcal K$. Then $f_n\to f$ weakly in $Z'$. The maps $f\mapsto f'\mapsto(z_0,c)$ are linear and bounded. So $c_n\to c$ and $\delta_n\to\delta$, and $(z_0)_n\to z_0$ weakly in $Z$, and $v_n\to v$ weakly in $L^2_{\mathrm{loc}}$.

We claim that $v_n\to v$ strongly in $L^2_{\mathrm{loc}}(\overline{\E}\times\T)$. By Lemma~\ref{lem:reg} and its proof every harmonic of $v_n$ is bounded in $H^1$ on bounded sets. So it converges strongly by Rellich's theorem. For $k_0\ge6$ the harmonics $|k|>k_0$ of $v_n$ have together an $L^2$ norm of at most $Ck_0^{-1/2}$, uniformly in $n$, because of the term with $C_1$ in \eqref{eq:plus}. This proves the claim. The explicit part converges because $c_n$ does.

So $\langle w_n\otimes w_n,\nabla\sigma\rangle$, $\delta_n\langle w_n,\partial_\tau\sigma\rangle$ and $\int H'_n\partial_x\partial_y\varsigma$ converge to the right limits for every $\sigma\in\D$. Since $N_g$ is bounded in $W'$ and $H'$ is bounded in $L^3$, this is weak convergence.
\end{proof}

By the theorem of Schauder and Tychonoff $\Phi$ has a fixed point. For it $f=-F-N$, so \eqref{eq:lin2} is the equation \eqref{eq:weak}. Since $U$ and $w$ have the symmetry \eqref{eq:sym}, the equation then holds for all solenoidal test fields, and not only for symmetric ones. Hence $U+w$ is a weak solution of the Navier--Stokes equations with the frequency $\Omega=\bar\Omega+\delta$. It vanishes on the wall and has the symmetry \eqref{eq:sym}. We have
\[
 |\delta|\le2Ds\varphi_1\le D\varphi_1\le2.1\cdot10^{-6}.
\]

\subsection*{Regularity}
By Lemma~\ref{lem:reg} $w\in L^2(\T;H^1)$ on bounded sets. By Lemma~\ref{lem:osc} and Proposition~\ref{prop:explicit} $w\in L^4$ on bounded sets of $\overline{\E}\times\T$. In two space dimensions this is a class of Ladyzhenskaya, Prodi and Serrin, in which weak solutions are smooth up to the boundary; see \cite{GaldiIBVP}. So $U+w$ is smooth on $\overline{\E}\times\R$.

\subsection*{Behaviour at infinity}
The oscillating part of $w$ is in $L^4$ up to potential tails of order $r^{-2}$. For $r>R_1$ the function $a$ is in $L^6$, we have $\int\sup_y\theta_1b^2dx<\infty$, and the sections $b(x,\cdot)$ are in $L^2$. The explicit part decays by Proposition~\ref{prop:explicit}. So the $L^2$ norm of $w$ over the unit disc around a point tends to $0$ as the point tends to infinity. Interior regularity estimates are uniform in the centre of the disc. Therefore $w\to0$ uniformly as $r\to\infty$. Since $U\to e_1$, also $U+w\to e_1$.

\subsection*{The solution depends on time}
The first harmonic of $U$ satisfies $\|U_1e^{i\tau}+U_{-1}e^{-i\tau}\|_2\ge0.4$ by Proposition~\ref{prop:flowbounds}. By Proposition~\ref{prop:explicit} we have $\|(Xc)^\sim\|_2\le\|\partial_\tau Xc\|_2\le520\,|c|$, and therefore
\[
 \|\tilde w\|_2\le\big(j_2+2\cdot\tfrac12\cdot520\big)\varphi_1\le1.8\cdot10^{-4}.
\]
So the first harmonic of $U+w$ is not zero. Hence the solution is not steady, and $2\pi/\Omega$ is its smallest period. This completes the proof of Theorem~\ref{thm:main}, up to the propositions of Section~\ref{sec:facts}.\qed
\section{The approximate flow and its residual}\label{sec:flow}

In this section we describe the flow $U$ and prove Proposition~\ref{prop:F}. Let $\Psi=\sum_k\Psi_ke^{ik\tau}$ be the stream function of $U$. By the symmetry it is enough to describe it in the upper half plane. The letter $\psi$ is the stream function of a test field.

\subsection*{Coordinates}
We use $\rho=\ln r$ and an angular variable $\alpha\in[0,1]$. The angle is $\theta=\Theta(\rho,\alpha)$ with
\[
 \Theta(\rho,\alpha)=C(\rho)\Big[(1-d)\alpha+d\,\frac{\sinh(\gamma\alpha)}\gamma\Big],\qquad C^{-2}=\frac1{2.2^2}+\frac{r^2}{4(r+100)},
\]
and $d=0.02$. Here $\gamma(\rho)>0$ is defined by $\Theta(\rho,1)=\pi$. A uniform mesh in $\alpha$ is almost uniform in $\theta$ for $|y|<(r+100)^{1/2}$, and outside of this region its cells grow geometrically.

\subsection*{The harmonics}
All knots, coefficients and constants below are floating-point numbers. We take them as exact rational numbers. So $U$ is a definite function, and it does not matter how it was computed. (It was computed with Newton's method.) The data are in \cite{repo}.

For $1\le k\le17$ and $r<R^{(k)}$ the function $\Psi_k$ is a tensor product spline of degree $11$ in $(\rho,\alpha)$, with $52$ equal intervals in $\alpha$. The radii $R^{(1)},\dots,R^{(17)}$ are
\begin{gather*}
 2{,}600,\ 1{,}100,\ 700,\ 470,\ 355,\ 275,\ 235,\ 200,\ 160,\ 140,\\
 125,\ 115,\ 105,\ 95,\ 92,\ 85,\ 78,
\end{gather*}
rounded to integers. For $r>R^{(k)}$ the function $\Psi_k$ is zero if $k\ge4$. For $k\le3$ it is a sum of a few potentials $c_nr^{-n}\cos n\theta$ (odd $k$) or $c_nr^{-n}\sin n\theta$ (even $k$). An oscillating force on the cylinder always leaves such a dipole in the far field.

For $k=0$ and $r<R^{(0)}=199{,}297$ we have
\[
 \Psi_0=(r-3r^{-3}+2r^{-5})\sin\theta+\kappa_1'P_1+\kappa_2'P_2-\Pi(\rho)(1-\alpha)+\text{spline of degree }11,
\]
with $104$ intervals in $\alpha$. Here $P_1+P_2$ is the potential part of the explicit wake that is described below. The $\kappa_i'$ are switches of the form $\frac12\erfc(-\beta_i'\ln(r/r_i'))$ at $r_1'=45$ and $r_2'=600$, and $\Pi$ is the value of $\kappa_1'P_1+\kappa_2'P_2$ at $\theta=0$. For $r>R^{(0)}$ the steady flow is the explicit wake itself.

At $r=R^{(k)}$, $k\le3$, the two formulas for $\Psi_k$ do not agree exactly. Let $J_0(\theta)$ and $J_1(\theta)$ be the differences of $\Psi_k$ and of $\partial_\rho\Psi_k$, inside minus outside. For $0<s=\ln(r/R^{(k)})<1$ we add $J_0(1+2s)(1-s)^2+J_1s(1-s)^2$ to the formula outside. Then $\Psi_k$ and its first derivatives are continuous. The second derivatives keep tiny jumps.

\subsection*{The explicit wake}
Let $x+iy=(s+it)^2$ in Cartesian coordinates, so that $t=0$ on the axis behind the cylinder, $y=2st$ and $r=s^2+t^2$. The steady vorticity equation is
\begin{equation}\label{eq:parab}
\begin{gathered}
 E:=\Psi_tW_s-\Psi_sW_t-\nu(W_{ss}+W_{tt})=0,\\
 W=-\frac{\Psi_{ss}+\Psi_{tt}}{4(s^2+t^2)} .
\end{gathered}
\end{equation}
We take
\begin{equation}\label{eq:wakeform}
 \Psi_0=2st+\mathcal P+\sum_{n,j}s^{-n}(\ln s)^j\ell_{nj}(t)
\end{equation}
with $0\le n\le8$, and $j=0$ if $n=0$. Here $\mathcal P$ is a finite sum of real parts (for odd $n$) or imaginary parts (for even $n$) of $c\,(s+it)^{-n}(\ln(s+it)-i\frac\pi2)^j$ with real numbers $c$. Such a function is harmonic, and it vanishes on the axis in front of the cylinder, where $s=0$. The first function is
\[
 \ell_{00}=-p_0\erfc(t/\sqrt\nu),\qquad -2p_0=1.40515 .
\]
This is the classical wake, and $-2p_0$ is the drag coefficient. The other $\ell_{nj}$ are explicit polynomials for $0\le t\le8\sqrt\nu$. They vanish for larger $t$, and four derivatives are continuous there. We have $\mathcal P+\sum s^{-n}(\ln s)^j\ell_{nj}(0)=0$, so $\Psi_0=0$ on the axis. (To be precise, $\ell_{00}$ is multiplied by a smooth function that is $1$ for $t<8\sqrt\nu$ and $0$ for $t>8.02\sqrt\nu$. There $\erfc(t/\sqrt\nu)<10^{-28}$, so no number below is affected.)

These functions were found as follows. If \eqref{eq:wakeform} is inserted into \eqref{eq:parab} and ordered by powers of $s$, one gets a sequence of linear ordinary differential equations for the $\ell_{nj}$. In every even order there is one solvability condition, which is met by a power of $\ln s$, and one free constant. The free constants were fitted in the computation of the flow. For the proof this does not matter, because we estimate the residual of \eqref{eq:wakeform}.

\subsection*{The strong form}
Let $\mathbb H$ be the upper half plane without the disc, and let $f_k$ be harmonic $k$ of $UW$. For a function $\psi$ on $\mathbb H$ let
\begin{equation}\label{eq:Fplus}
 F_k^+(\psi)=\int_{\mathbb H}\big\{ik\bar\Omega W_k\psi-f_k\cdot\nabla\psi-\nu W_k\Delta\psi\big\}\,dx\,dy .
\end{equation}
Let $z\in\D$ have harmonic $k$ only, with the stream function $\psi e^{-ik\tau}$ plus its conjugate, or $\psi$ for $k=0$. Then
\[
 F(z)=4\operatorname{Re}F_k^+(\psi)\quad(k\ge1),\qquad F(z)=2F_0^+(\psi)\quad(k=0).
\]
Indeed $U\cdot\nabla U$ is the sum of a gradient and of $W(-U_2,U_1)$, and $W(-U_2,U_1)\cdot\nabla^\perp\psi=-WU\cdot\nabla\psi$. The viscous term is $\nu\langle\nabla U,\nabla z\rangle=\nu\langle W,\omega(z)\rangle$, and in the time derivative we integrated by parts. The two half planes contribute the same by \eqref{eq:sym}. We have $\psi=0$ on the axis if $k$ is even, and $\psi_\theta=0$ on the axis if $k$ is odd. On the wall $\nabla\psi=0$ and $\psi=c$ is constant, with $c=0$ for even $k$. For odd $k$ we may add a constant to $\psi$, and we choose it such that the mean of $\psi$ over the half circle $r=R^{(k)}$ is zero.

Let $\varrho_k=ik\bar\Omega W_k+\Div f_k-\nu\Delta W_k$, let $w_k=r^2W_k$ and $g_k=r^2\Theta_\alpha\varrho_k$. With derivatives in $(\rho,\alpha)$ we have
\begin{align*}
 g_k={}&ik\bar\Omega\,\Theta_\alpha w_k+r^{-2}\sum_l\big\{\Psi_{l,\alpha}(w_{k-l,\rho}-2w_{k-l})-\Psi_{l,\rho}w_{k-l,\alpha}\big\}\\
 &-\nu r^{-2}\Theta_\alpha\big\{\mathsf Lw_k-4(w_{k,\rho}-\Theta_\rho\Theta_\alpha^{-1}w_{k,\alpha})+4w_k\big\},
\end{align*}
where $\mathsf L=\partial_\rho^2+\partial_\theta^2$, expressed in $(\rho,\alpha)$, and $w_k=-\mathsf L\Psi_k$. The nonlinear term is a determinant, so $\Theta$ drops out of it.

The approximate vorticity does not satisfy the conditions of symmetry on the axis exactly, because splines in $\alpha$ do not know about them. This leaves terms on the axis.

\begin{lemma}\label{lem:strong}
Let $q_k=\nu\partial_\theta W_k+\sum_{l\text{ even}}W_l\,\partial_\rho\Psi_{k-l}$. The integral \eqref{eq:Fplus} over $r<R$ is equal to $\iint g_k\psi\,d\rho\,d\alpha$ plus
\begin{align*}
 &\nu\int\big(W_k\psi_\theta|_{\theta=0}-W_k\psi_\theta|_{\theta=\pi}\big)d\rho&&(k\text{ even}),\\
 &{-}\int\big(q_k\psi|_{\theta=0}-q_k\psi|_{\theta=\pi}\big)d\rho-\nu c\int_0^\pi\partial_\rho W_k|_{\rho=0}\,d\theta&&(k\text{ odd})
\end{align*}
plus the terms $-\int_0^\pi\{R(f_k)_r\psi+\nu(W_k\psi_\rho-\psi\,\partial_\rho W_k)\}d\theta$ on the circle $r=R$.
\end{lemma}

\begin{proof}
We integrate by parts:
\begin{align*}
 -\int f_k\cdot\nabla\psi&=\int\psi\Div f_k-\oint\psi f_k\cdot n\,ds,\\
 -\nu\int W_k\Delta\psi&=-\nu\int\psi\Delta W_k-\nu\oint(W_k\partial_n\psi-\psi\,\partial_nW_k)ds .
\end{align*}
On the wall $U=0$ and $\nabla\psi=0$, so only the term with $c$ is left. On the axis the outer normal is $-e_2$. If $k$ is even, then $\psi=0$ there, and what is left is $\nu\int W_k\psi_y\,dx$. If $k$ is odd, then $\psi_y=0$, and what is left is $\int\psi\{(f_k)_2-\nu\partial_yW_k\}dx$. Here $(f_k)_2=-\sum_lW_l\partial_x\Psi_{k-l}$, and only even $l$ contribute, because $\Psi_m=0$ on the axis for even $m$. In both cases we express the derivatives by $\partial_\rho$ and $\partial_\theta$, where $\partial_y=\pm r^{-1}\partial_\theta$ and $\partial_x=\pm r^{-1}\partial_\rho$ at $\theta=0$ and $\theta=\pi$.
\end{proof}

\subsection*{Two integrations}
The flow solves the discrete equations of Galerkin's method very accurately. Therefore $g_k$ is not small, but it oscillates with the period of the mesh. We integrate it twice before we take the norm. Let $\mathbf n,\mathbf t$ be the unit vectors in the directions $r$ and $\theta$, and put
\[
 \mathbf v=\mathbf n+\Theta_\rho\mathbf t,\qquad\mathbf a=(1-\Theta_\rho^2)\mathbf n+(2\Theta_\rho+\Theta_{\rho\rho})\mathbf t,\qquad r\mathbf a_3=\partial_\rho(r\mathbf a).
\]
Then $r\mathbf v$ and $r\mathbf a$ are the first two derivatives with respect to $\rho$ of the position, at fixed $\alpha$.

Let $R=R^{(k)}$. Let $\mathcal B$ be the space of splines of degree $11$ in $\rho$ on the mesh of harmonic $k$ that vanish on the wall together with the first derivative, and that vanish at $R$ together with the first ten derivatives. For each $\alpha$ let $\mathsf Pg$ be the $L^2(d\rho)$ projection of $g=g_k(\cdot,\alpha)$ onto $\mathcal B$. We choose functions $\mathsf R_1,\mathsf S_1$ with
\[
 \partial_\rho^2\mathsf R_1=(1-\mathsf P)g,\qquad\partial_\rho\mathsf S_1=\mathsf R_1,\qquad\mathsf S_1=0\ \text{ at }r=R,
\]
and functions $\mathsf R_2,\mathsf S_2$ of $(\rho,\theta)$ with
\[
 \partial_\alpha\partial_\theta\mathsf R_2=\mathsf Pg,\qquad\partial_\theta\mathsf S_2=\mathsf R_2 .
\]
The function $\mathsf R_1$ is determined up to a linear function of $\rho$, which we choose such that the weighted norm $\|r\mathsf R_1\|$ is as small as possible. For $\mathsf R_2$ we prescribe
\begin{equation}\label{eq:R2}
\begin{aligned}
 &\mathsf R_2=-\nu W_k\text{ for }\theta=0\text{ and }\theta=\pi&&(k\text{ even}),\\
 &\partial_\theta\mathsf R_2=-q_k\text{ for }\theta=0\text{ and }\theta=\pi,\quad\textstyle\int_0^\pi\mathsf R_2d\theta=0&&(k\text{ odd}).
\end{aligned}
\end{equation}
For odd $k$ this requires $\int_0^1\mathsf Pg\,d\alpha=q_k|_{\theta=0}-q_k|_{\theta=\pi}$. The difference of the two sides is a tiny function of $\rho$. We subtract it from $\mathsf Pg$ and add it to the defect that is treated below. For odd $k$ we take $\mathsf S_2=0$ on the axis.

\begin{lemma}\label{lem:two}
Let $\mathsf M$ be the symmetric matrix function
\[
 \mathsf M=\Theta_\alpha^{-1}\big(\mathsf R_1\,\mathbf v\otimes\mathbf v-\mathsf S_1\sym(\mathbf a\otimes\mathbf v)\big)+\mathsf R_2\,\mathbf t\otimes\mathbf t+\mathsf S_2\sym(\mathbf n\otimes\mathbf t).
\]
Then the integral \eqref{eq:Fplus} over $r<R$ is equal to
\begin{align*}
 &\int\mathsf M:D^2\psi\,dx\,dy-\iint\mathsf S_1\,r\mathbf a_3\cdot\nabla\psi\,d\rho\,d\alpha+\iint\mathsf S_2\,\psi_\theta\,d\rho\,d\theta+c\,\varpi_k\\
 &\qquad+\int_0^1\big(\partial_\rho\mathsf R_1\,\psi-\mathsf R_1\,\partial_\rho\psi\big)\big|_{r=R}\,d\alpha
\end{align*}
plus the terms of Lemma~\ref{lem:strong} on the circle $r=R$. Here $\partial_\rho\psi$ is the derivative at fixed $\alpha$, and
\[
 \varpi_k=-\int_0^1\partial_\rho\mathsf R_1|_{\rho=0}\,d\alpha-\nu\int_0^\pi\partial_\rho W_k|_{\rho=0}\,d\theta .
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} We integrate $\iint(1-\mathsf P)g\,\psi$ twice by parts in $\rho$ at fixed $\alpha$. On the wall $\psi=c$ and $\partial_\rho\psi=0$. So we get $\iint\mathsf R_1\partial_\rho^2\psi$, the first part of $c\,\varpi_k$, and the terms with $\mathsf R_1$ on the circle. By the chain rule
\[
 \partial_\rho^2\psi=r^2D^2\psi(\mathbf v,\mathbf v)+r\mathbf a\cdot\nabla\psi .
\]
In the last term we write $\mathsf R_1=\partial_\rho\mathsf S_1$ and integrate by parts once more. There are no boundary terms, because $\nabla\psi=0$ on the wall and $\mathsf S_1=0$ at $R$. Hence
\[
 \iint\mathsf R_1\,r\mathbf a\cdot\nabla\psi=-\iint\mathsf S_1\big(r^2D^2\psi(\mathbf a,\mathbf v)+r\mathbf a_3\cdot\nabla\psi\big).
\]

\emph{Step 2.} For the second part we integrate by parts in $\theta$:
\[
 \int_0^1\mathsf Pg\,\psi\,d\alpha=\big[\partial_\theta\mathsf R_2\,\psi-\mathsf R_2\psi_\theta\big]_{\theta=0}^{\theta=\pi}+\int_0^\pi\mathsf R_2\psi_{\theta\theta}\,d\theta .
\]
By \eqref{eq:R2} the boundary terms cancel the terms on the axis in Lemma~\ref{lem:strong}. For even $k$ the function $\psi$ vanishes on the axis and only $\mathsf R_2\psi_\theta$ matters. For odd $k$ the function $\psi_\theta$ vanishes there and only $\partial_\theta\mathsf R_2\,\psi$ matters. Next $\psi_{\theta\theta}=r^2D^2\psi(\mathbf t,\mathbf t)-r\psi_r$. In the last term $\mathsf R_2=\partial_\theta\mathsf S_2$, and
\[
 r\,\partial_\theta\psi_r=r^2D^2\psi(\mathbf n,\mathbf t)+\psi_\theta .
\]
The boundary terms vanish. For even $k$ we have $\psi_r=0$ on the axis. For odd $k$ we have $\mathsf S_2=0$ there, at $\theta=\pi$ because the integral of $\mathsf R_2$ is zero.

\emph{Step 3.} Finally $dx\,dy=r^2\Theta_\alpha d\rho\,d\alpha=r^2d\rho\,d\theta$. We collect the terms.
\end{proof}

The proof uses no property of the flow. In particular $\mathsf Pg$ may be replaced by any other function. A poor choice only makes the bound larger. This is important, because $\mathsf Pg=\sum_iB_i(\rho)p_i(\alpha)$ with coefficients $p_i$ that come from a floating-point computation.

\subsection*{The inequalities that are used}
In the next lemma all norms are over $\mathbb H$, and $z=\nabla^\perp\psi$.

\begin{lemma}\label{lem:ineq}
\textup{(a)} For $R\ge1$ we have
\begin{gather*}
 \int_0^\pi|z(R,\theta)|^2R\,d\theta\le2\|z\|_2\|\nabla z\|_2,\qquad\int_0^\pi|z(R,\theta)|^2d\theta\le\ln R\,\|\nabla z\|_2^2,\\
 \int_1^\infty|z(r,0)|^2dr\le\pi^{-1}\|z\|_2^2+2\|z\|_2\|\nabla z\|_2 .
\end{gather*}

\textup{(b)} $\|z/(r(1+\ln r))\|_2\le2\|\nabla z\|_2$. If $\psi=0$ on the axis, then also
\begin{gather*}
 \iint\frac{\psi^2}{\min(1,4\theta^2)(1+\rho)^2r^2}\,d\rho\,d\theta\le8\|\nabla z\|_2^2,\\
 \int_0^\infty|z(\rho,0)|^2\frac{d\rho}{(1+\rho)^2}\le2\cdot1.53^2\,\|\nabla z\|_2^2,
\end{gather*}
and the last inequality also holds for $\theta=\pi$.

\textup{(c)} Let $k$ be odd, and let the mean of $\psi$ over the half circle $r=R$ be zero. Then $|c|^2\le\pi^{-1}\ln R\,\|z\|_2^2$ and
\[
 \Big(\iint_{r<R}|\psi|^2d\rho\,d\theta\Big)^{1/2}\le(1+\ln R)\|z\|_2 .
\]
If $\psi=0$ on the axis, then the last inequality holds as well.
\end{lemma}

\begin{proof}
(a) We have $R|z(R,\theta)|^2\le\int_R^\infty2|z||\partial_rz|r\,dr$, and we integrate over $\theta$. Next $|z(R,\theta)|^2\le\ln R\int|\partial_\rho z|^2d\rho$, because $z=0$ on the wall, and $|\partial_\rho z|\le r|\nabla z|$. For the third inequality we use $|z(r,0)|^2\le\pi^{-1}\int|z|^2d\theta+2\int|z||z_\theta|d\theta$ and $|z_\theta|\le r|\nabla z|$.

(b) The first inequality is Hardy's inequality $\int|z|^2(1+\rho)^{-2}d\rho\le4\int|\partial_\rho z|^2d\rho$ for each $\theta$. If $\psi=0$ for $\theta=0$ and $\theta=\pi$, then $\int\psi^2d\theta\le\int\psi_\theta^2d\theta$ and $\int\psi^2(4\theta^2)^{-1}d\theta\le\int\psi_\theta^2d\theta$, and $|\psi_\theta|\le r|z|$. This gives the second inequality. For the third one we extend $z$ to the lower half plane and split it on each circle into its mean $\bar z$ and the rest. The mean satisfies $\int|\bar z|^2(1+\rho)^{-2}d\rho\le4\int|\bar z_\rho|^2d\rho\le\frac2\pi\|\nabla z\|^2$, and $|z-\bar z|^2\le\frac\pi6\int_0^{2\pi}|z_\theta|^2d\theta$ at every point of the circle. Here $\|\nabla z\|$ is the norm over the plane. Its square is twice the square of the norm over $\mathbb H$, and $(2/\pi)^{1/2}+(\pi/6)^{1/2}\le1.53$.

(c) Let $\bar\psi(\rho)$ be the mean over the half circle. Then $\int|\psi-\bar\psi|^2d\theta\le\int|\psi_\theta|^2d\theta\le r^2\int|z|^2d\theta$, and this integrates to $\|z\|_2^2$. Moreover $|\bar\psi(\rho)|\le\pi^{-1}\iint_{r<R}|\psi_\rho|d\rho\,d\theta\le(\pi^{-1}\ln R)^{1/2}\|z\|_2$. On the wall $\bar\psi=c$. If $\psi=0$ on the axis, then $\int|\psi|^2d\theta\le\int|\psi_\theta|^2d\theta$.
\end{proof}

\subsection*{The norm of one harmonic}
We now put the pieces together. Let $k\ge1$. For $r>R^{(k)}$ we have $W_k=0$, and \eqref{eq:Fplus} is $-\int f_k\cdot\nabla\psi$. (The corrections near $R^{(k)}$ and the jumps on the circle are treated in Lemma~\ref{lem:jump}.) The same holds for $18\le k\le34$ and all $r$. Let $z$ be a field with harmonic $k$ only. Then the norms of $z$ over $\E\times\T$ are twice the norms of $\nabla^\perp\psi$ over $\mathbb H$. So
\begin{equation}\label{eq:Fk}
 \|F_k\|_{W'}\le\Big(\frac4{\eta\nu}\|\mathsf M\|_2^2+\frac4{C_0}\,\mathsf m^2\Big)^{1/2}+\mathsf c+\frac2{C_0^{1/2}}\Big(\frac{\ln R^{(k)}}\pi\Big)^{1/2}|\varpi_k|
\end{equation}
with
\[
 \mathsf m=\big\|\mathsf S_1|\mathbf a_3|\Theta_\alpha^{-1/2}\big\|_2+\big\|\mathsf S_2\Theta_\alpha^{1/2}\big\|_2+\|f_k\|_{L^2(r>R^{(k)})}+(1+\ln R^{(k)})\big\|\mathsf d\,\Theta_\alpha^{-1/2}\big\|_2 .
\]
Here the norm of $\mathsf M$ is taken with $dx\,dy$ over $\mathbb H$, and the norms with $\mathsf S_i$ and $\mathsf d$ are taken with $d\rho\,d\alpha$. The function $\mathsf d$ is the defect. It contains all parts of $g_k$ that are not integrated twice, and it is paired with $\psi$ directly by Lemma~\ref{lem:ineq}(c). The number $\mathsf c$ belongs to the circle $r=R=R^{(k)}$. There we have the terms $\int(e_1\psi-e_0\,\partial_\rho\psi)d\alpha$ with $e_1=\partial_\rho\mathsf R_1-\Theta_\alpha R(f_k)_r$ and $e_0=\mathsf R_1$. We have $|\psi(R,\theta)-\psi(R,0)|\le(R\theta)^{1/2}(\int|z|^2ds)^{1/2}$ and $|\partial_\rho\psi|\le R|\mathbf v||z|$. So by Lemma~\ref{lem:ineq}(a), with $T_c=(C_0\eta\nu)^{-1/4}\le14.3$,
\begin{align*}
 \mathsf c=2T_c\Big\{&\tfrac23(\pi R)^{1/2}\Big|\int e_1d\alpha\Big|+\int|e_1|(R\Theta)^{1/2}d\alpha\\
 &+\Big(\int|e_0|^2|\mathbf v|^2R\,\Theta_\alpha^{-1}d\alpha\Big)^{1/2}\Big\},
\end{align*}
where the first term is needed for odd $k$ only.

For $k=0$ the norm has no term with $C_0$. In the same way we get
\begin{equation}\label{eq:F0}
 \|F_0\|_{W'}\le\Big(\frac2{\eta\nu}\Big)^{1/2}\big(\|\mathsf M\|_2+\mathsf m_0+\mathsf c_0\big),
\end{equation}
where the terms of lower order are estimated with Lemma~\ref{lem:ineq}(b) and the circle with the second inequality in (a). For example, $\|\mathsf S_2\Theta_\alpha^{1/2}\|_2$ is replaced by $2\|\mathsf S_2\Theta_\alpha^{1/2}r(1+\rho)\|_2$.

The values of $\nu W_k$ and $q_k$ on the axis, which enter $\mathsf R_2$, have errors that come from interpolation and rounding. They are paired with $z$ on the axis by Lemma~\ref{lem:ineq}(a) and (b).

The harmonics are orthogonal in $\|\cdot\|_W$. So $\|F\|_{W'}^2\le\sum_{k\ge0}\|F_k\|_{W'}^2$.

\subsection*{Interpolation}
The knots of all harmonics are nested. On each cell of the common mesh every spline is one polynomial, and all other functions are analytic. The common mesh has $2{,}569\times104$ cells. On every cell $g_k$ is evaluated at $16\times16$ Gauss nodes and replaced by the polynomial that interpolates it there.

\begin{lemma}\label{lem:interp}
Let $f$ be continuous on $[-1,1]^2$. For each real $s$ let $f(\cdot,s)$ and $f(s,\cdot)$ be analytic in the ellipse with foci $\pm1$ and semi-axes $(\varrho\pm\varrho^{-1})/2$, and bounded there by $G_1$ and $G_2$. Let $\mathcal I$ be the interpolation at the $m\times m$ Gauss nodes. Then
\[
 \|f-\mathcal If\|_{L^2([-1,1]^2)}\le4(\epsilon_1+\epsilon_2),\qquad\epsilon_i=2G_i\varrho^{-(m-1)}/(\varrho-1).
\]
\end{lemma}

\begin{proof}
A function of one variable has a polynomial $p$ of degree $m-1$ with $|f-p|\le\epsilon$, namely the truncated Chebyshev series. The Gauss weights are positive with sum $2$, and the rule is exact for $|\mathcal I(p-f)|^2$. So $\|\mathcal I(p-f)\|_2\le\sqrt2\epsilon$ and $\|f-\mathcal If\|_2\le2\sqrt2\epsilon$. In two variables we write $f-\mathcal I_1\mathcal I_2f=(f-\mathcal I_2f)+\mathcal I_2(f-\mathcal I_1f)$ and use the positivity of the weights once more.
\end{proof}

The bounds $G_i$ come from a \emph{majorant}. The formula for $g_k$ is evaluated once more, with every term replaced by an upper bound of its absolute value on the ellipse and every minus by a plus. A polynomial $\sum c_{pq}T_pT_q$ is bounded by $\sum|c_{pq}|(\varrho^p+\varrho^{-p})/2$. Only one variable is complex at a time, and $\varrho$ is one of the numbers $4$, $6$, $10$, $16$ and $24$, whichever is best.

\subsection*{Rounding}
The same majorant, now with real arguments, bounds the rounding errors. Every term of $g_k$ is computed with at most $600$ rounded operations on any path from the data. So by the standard analysis \cite{Higham} the error is at most $600u(1+10^{-10})$ times the majorant, where $u$ is the unit roundoff. This does not depend on the order of the additions. We have to say how the data of this formula are computed.

The values of the B-splines have small relative errors, because the recursion of de Boor and Cox only adds, multiplies and divides positive numbers if differences of knots are formed first. The coefficients of the derivatives of a spline are differences of its coefficients. They are formed with pairs of extended numbers, and a bound for their error is carried along. The functions $C$, $\gamma$, $\kappa'_i$, $\Pi$, $P_i$ and their derivatives are computed at the nodes in ball arithmetic \cite{Johansson}. The same is done for their bounds on the ellipses. Harmonic $0$ is computed with a mantissa of $64$ bits, because far out the weights in \eqref{eq:F0} are large.

From here on the interpolant is an explicit piecewise polynomial. The functions $\mathsf R_i$ and $\mathsf S_i$ are defined by it and by the coefficients $p_i$. Their values are computed with integration matrices that are exact for polynomials. The errors of the running sums are bounded by $4{,}000u$ times the sum of the absolute values. The difference between $g_k$ and its interpolant goes into the defect $\mathsf d$. The norm of $\mathsf M$ is computed with $20\times20$ Gauss nodes on each cell. The integrand is a sum of products of polynomials, for which the rule would be exact, with functions of the map $\Theta$. On one cell these functions differ from polynomials of degree $3$ by less than $10^{-4}$ of their size. The bound contains the factor $1.001$ for this error.

\subsection*{The circles}
At $r=R^{(k)}$, $k\le3$, we have added a small correction outside, and the vorticity has a small jump. Both change the residual.

\begin{lemma}\label{lem:jump}
\textup{(a)} Let $w'$ be the velocity of the correction of harmonic $k$, and let $A_0\ge\|w'\|_2$ and $A_1\ge\|\omega(w')\|_2$ on the half plane. It changes the residual by at most
\[
 (4/\eta\nu)^{1/2}(2.02A_0+\nu A_1)+2C_0^{-1/2}k\bar\Omega A_0 .
\]

\textup{(b)} Let $J_m$ be the difference of $\partial_\rho^m\Psi_k$, inside minus outside, at $r=R=R^{(k)}$ and fixed $\theta$. Here the formula outside is taken without the correction. Let $B_2=J_2+J_0''$ and $B_3=J_3+J_1''$, where the primes are derivatives with respect to $\theta$. The terms on the circle add at most
\[
 X\cdot2T_cR^{-1/2}\quad(k\ge1),\qquad X\cdot(2\ln R/\eta\nu)^{1/2}\quad(k=0),
\]
where, with the norms of $L^2(0,\pi)$ and with $Y=\nu R^{-1}(3\|B_2\|+\|B_3\|)$,
\begin{align*}
 X&=12.1\|J_0'\|+1.01(\|J_1\|+\|J_2\|)+Y&&(k=0),\\
 X&=6.1\|J_0'\|+(k\bar\Omega R+1.03)\|J_1\|+1.03\|B_2\|+Y&&(k\ge1).
\end{align*}
\end{lemma}

\begin{proof}
(a) We write the terms that contain $w'$ in the velocity form. The nonlinear ones are $\Div(U\otimes w'+w'\otimes U)$ and $\Div(w'\otimes w')$, and $|U|\le1.005$ for $r>R^{(k)}$. They are paired with $\nabla z$. The viscous term is $\nu\int\omega(w')\omega(z)$, and the time derivative gives $k\bar\Omega\int w'\cdot z$. The factors $(4/\eta\nu)^{1/2}$ and $2C_0^{-1/2}$ are those of \eqref{eq:Fk}. For $k=0$ they are larger than necessary.

(b) Let $W^\pm$ and $\Psi^\pm$ denote the formulas outside and inside, and $[W]=W^--W^+$. We integrate by parts on both sides of the circle. The terms on the circle in Lemma~\ref{lem:strong} do not cancel, and what is left is
\[
 -\int_0^\pi\big(\Psi_\theta^-[W]+J_0'W^+\big)\psi\,d\theta-\nu\int_0^\pi\big([W]\psi_\rho-\psi[\partial_\rho W]\big)d\theta .
\]
In (a) we have used the velocity form, but \eqref{eq:Fplus} is the vorticity form. The two forms differ by integrals over the circle. The time derivative leaves $ik\bar\Omega\int J_1\psi\,d\theta$. The nonlinear terms leave at most $\int R|U||w'||z|d\theta$, and $R|w'|=(|J_0'|^2+|J_1|^2)^{1/2}$ on the circle.

We have $R^2[W]=-B_2$ and $R^2[\partial_\rho W]=2B_2-B_3$. Moreover $|\psi_\rho|\le R|z|$ and $\|\psi\|\le\|\psi_\theta\|\le R\|z(R,\cdot)\|$ in $L^2(0,\pi)$, and $|\Psi_\theta^-|\le1.005R$ for the steady part. For $k\ge1$ we use $R|W^+|\le5$ for the steady part. For $k=0$ we integrate the term with $J_0''$ by parts in $\theta$, and use $|\Psi^-_{\theta\theta}|\le5.5R$ and $R|W^+|\le4.5$. Products of the jumps with the oscillating part of $U$ are negligible. For $z(R,\cdot)$ we use Lemma~\ref{lem:ineq}(a).
\end{proof}

The functions $J_m$ were computed in ball arithmetic. For harmonic $0$ the result is $\|J_0'\|_2\le3.1\cdot10^{-12}$ and $\|J_2\|_2\le10^{-13}$. This is the error of the interpolation of the $\ell_{nj}$ by splines. The two parts of Lemma~\ref{lem:jump} give less than $2.1\cdot10^{-9}$ for $k=0$, and less than $10^{-11}$ for $k=1$, $2$ and $3$. Lemma~\ref{lem:jump} also covers the places where a switch $\kappa_i'$ is smaller than $10^{-30}$ and is replaced by $0$. The splines of the harmonics $k\ge4$ end smoothly.

\subsection*{The wake beyond \texorpdfstring{$R^{(0)}$}{R0}}
For $r>R^{(0)}$ the residual of the steady flow is the function $E$ of \eqref{eq:parab}, and $F_0^+$ is the integral of $E\psi$ over $s$ and $t$ plus $\nu\int W\psi_y\,dx$ on the axis.

\begin{lemma}\label{lem:farres}
Let $m(s)=\int_0^\infty tE\,dt+\nu W(s,0)$ and $\mathsf Q(s,t)=\int_t^\infty(t'-t)E\,dt'$.

\textup{(a)} The part $r>R$ of $F_0^+$ is, up to terms on the circle,
\[
 \int m\,\psi_t(s,0)\,ds+\iint\mathsf Q\,\psi_{tt}\,ds\,dt,\qquad\psi_t(s,0)=2s\,z_1(s^2,0).
\]

\textup{(b)} For large $s$ the function $E$ has an expansion
\[
 E=\sum_{a\ge2}\sum_js^{-a}(\ln s)^je_{aj}(t),
\]
and the terms with $a=2$ vanish for $t<8\sqrt\nu$. The part of $m$ with $a=2$ vanishes identically.
\end{lemma}

\begin{proof}
(a) We have $\partial_t^2\mathsf Q=E$ and $\psi(s,0)=0$. Two integrations by parts in $t$ give the claim, since $\mathsf Q(s,0)=\int tE\,dt$. On the axis $\psi_y\,dx=\psi_t\,ds$.

(b) We expand $1/(s^2+t^2)$ and the derivatives of $\mathcal P$ in powers of $t/s$. The term of lowest order in $E$ comes from $\Psi_0=2st+\ell(t)$ with $\ell=\ell_{00}$. With $w=-\ell''/4$ it is
\[
 2s\,\partial_s(s^{-2}w)-2t\,s^{-2}w'-\nu s^{-2}w''=-s^{-2}(\nu w''+2tw'+4w).
\]
For $\ell_{00}$ the function $w$ is a multiple of $te^{-t^2/\nu}$, and the bracket is zero. For every function $\ell$ that vanishes for large $t$ we have $\int_0^\infty t(\nu w''+2tw'+4w)dt=\nu w(0)$ by integration by parts. This cancels the term $\nu W(s,0)$ in $m$.
\end{proof}

The last statement matters, because an error in the part $a=2$ of $m$ would give a divergent integral, however small it is. Since $\psi_{tt}=4rD^2\psi(e,e)-2\psi_x$ with a unit vector $e$, and $dx\,dy=4r\,ds\,dt$, the Cauchy--Schwarz inequality and Lemma~\ref{lem:ineq}(b) give a bound by one-dimensional integrals of $m$ and $\mathsf Q$. The orders $3\le a\le10$ vanish up to the accuracy of the $\ell_{nj}$, and what is left of them is computed. We have evaluated the sum for all $r>R^{(0)}$ at once in ball arithmetic, with bounds for the rests of the two expansions. The contribution to $\|F_0\|_{W'}$ is less than $4\cdot10^{-13}$, and the terms on the circle in Lemma~\ref{lem:farres}(a) are smaller still. For the harmonics $1$ to $3$ the products of the dipoles with the vorticity of the wake contribute less than $10^{-12}$ for $r>R^{(0)}$.

\subsection*{The result}
The computation gives the following bounds, in units of $10^{-8}$. For groups of harmonics it is the root of the sum of the squares.
\[
\begin{array}{l@{\qquad}cccccc}
 k&0&1&2&3&4&5\\
 \|F_k\|_{W'}&3.529&12.011&7.401&7.492&7.688&6.417\\[6pt]
 k&\text{6--8}&\text{9--11}&\text{12--14}&\text{15--17}&\text{18--34}\\
 \|F_k\|_{W'}&6.392&1.298&0.368&1.830&1.182
\end{array}
\]
The squares add up to less than $(20.4)^2$. This proves Proposition~\ref{prop:F}. Most of what is left comes from the angular mesh between $r=10$ and $r=30$.
\section{The approximate solutions}\label{sec:cert}

In this section we describe the fields $x_i=\nabla^\perp\xi_i$ of Proposition~\ref{prop:cert} and prove this proposition. They are approximate solutions of
\[
 Lx_i+d_i\partial_\tau U=e_i .
\]

\subsection*{The fields}
The fields $x_i$ have the same form as $U$. For the harmonics $0$ to $11$ the stream function $\xi_i$ is a spline of degree $11$ in $(\rho,\alpha)$. For the harmonics $1$ to $5$ there are potential tails outside. The harmonics $1$ and $2$ end at $r=2{,}600$ and $r=1{,}100$, and the harmonics $3$ to $11$ end at the radii $R^{(k)}$ of the flow. The steady part contains in addition an explicit field $a_iT_0$. Here $T_0$ is the derivative of the explicit wake with respect to its strength $p_0$. It is switched on near $r=3\cdot10^9$, and its localized part is replaced by an interpolating spline. The spline part of the steady harmonic is multiplied by a cut-off function between $r=8\cdot10^9$ and
\[
 R_e=3.366\cdot10^{10} .
\]
For $r>R_e$ the steady part of $x_i$ is $a_iT_0$, given by its formula. This is possible because the wake is much wider there than the region where the solution is produced, so one function describes it. We have $(\sum_i\beta_ia_i^2)^{1/2}\le6.29$.

The splines were computed with direct factorizations and iterative refinement. For the proof only the final fields matter.

\subsection*{The residual}
The residual is the functional $\varrho_i(z)=\langle L^*z,x_i\rangle+d_i\langle\partial_\tau U,z\rangle-e_i(z)$. For a field $z$ with harmonic $k$ it is given by \eqref{eq:Fplus}, if we replace $W_k$ in the first term, $f_k$, and $W_k$ in the last term by
\[
 \omega(x_i)_k+\bar\Omega^{-1}d_iW_k,\qquad \big(U\omega(x_i)+Wx_i\big)_k,\qquad\omega(x_i)_k-\chi\,\omega(m_i)_k .
\]
So Lemmas~\ref{lem:strong} and \ref{lem:two} and the estimates of Section~\ref{sec:flow} apply word for word. The function $g_k$ is now the linearization of the expression for the flow in the direction $x_i$, plus $ikd_i\Theta_\alpha r^2W_k$ and the contribution of $e_i$. The function $q_k$ changes in the same way. We compute $g_k$ on $3{,}168\times104$ cells with $12\times12$ nodes, and $14\times14$ nodes for harmonic $0$. The interpolation and the rounding errors are bounded with majorants as before. The residual has also harmonics above $11$, from products with the flow. For the harmonics $12$ to $17$ the same program is used, and for $18$ to $28$ the $L^2$ norm of $f_k$. We estimate each residual separately and use
\[
 R\le\Big(\sum_i\beta_i\|\varrho_i\|_{W'}^2\Big)^{1/2}.
\]

For the steady harmonic the mesh reaches so far that \eqref{eq:F0} would be wasteful. The factor $2(1+\ln r)$ from Hardy's inequality is about $50$ at the end. We make three changes. The functions $\mathsf R_1$ and $\mathsf S_1$ are integrated from the outer end, so there are no terms on a circle. For $r>10^6$ the whole function $g_0$ is integrated along $\theta$, with a smooth transition from $r=10^5$ on. The terms of lower order are treated with the following two lemmas. In both of them $\psi$ vanishes on the axis, and $z=\nabla^\perp\psi$ vanishes on the wall.

\begin{lemma}\label{lem:low}
Let $\mathsf S_2=c(\rho)\cos\theta+\mathsf S_2^\perp$, where $\mathsf S_2^\perp(\rho,\cdot)$ is orthogonal to $\cos\theta$ on $(0,\pi)$, and put $A(\rho)=\int_\rho^\infty c\,e^{t}dt$. Then
\[
 \Big|\iint\mathsf S_2\psi_\theta\,d\theta\,d\rho\Big|\le\Big\{\Big(\frac\pi8\Big)^{1/2}\|A\|_{L^2(d\rho)}+\frac23\|r\mathsf S_2^\perp\|_{L^2(d\rho\,d\theta)}\Big\}\|D^2\psi\|_{L^2(\mathbb H)} .
\]
\end{lemma}

\begin{proof}
Let $\psi=\sum_{n\ge1}rg_n(\rho)\sin n\theta$. Since $\cos\theta$ is orthogonal to $\cos n\theta$ for $n\ge2$, the first part of $\mathsf S_2$ sees only $g_1$. It gives $\frac\pi2\int c\,rg_1d\rho=\frac\pi2\int A\,g_1'd\rho$. A computation shows that
\[
 \int_{\mathbb H}|D^2\psi|^2=\frac\pi2\sum_n\int\Big\{(g_n''+g_n')^2+2n^2g_n'^2+\big(g_n'-(n^2-1)g_n\big)^2\Big\}d\rho .
\]
Since $\psi$ and $\nabla\psi$ vanish on the wall, $\int(g''+g')^2=\int g''^2+\int g'^2$. So the term with $n=1$ is at least $2\pi\int g_1'^2$, and this gives the first bound. For $n\ge2$ the mixed product $g_n'g_n$ integrates to zero. So the term is at least $\frac\pi2(n^2-1)^2\int g_n^2$. As $n/(n^2-1)\le\frac23$, the part of $\psi_\theta/r$ with $n\ge2$ has a norm of at most $\frac23\|D^2\psi\|$ in $L^2(d\rho\,d\theta)$.
\end{proof}

The number $A(\rho)$ has a meaning. It is the momentum in the direction of the stream that the residual contains outside the radius $r$. This is the quantity that decides far out.

The second lemma concerns the defect $\mathsf d$ near the axis. The function $\psi$ is small in the thin wake, and the lemma takes this into account.

\begin{lemma}\label{lem:defect}
Let $\mathsf d$ be a function that vanishes for $\theta>1$, with $|\mathsf d|\le\delta_j(\rho)$ on the angular cell number $j$. Let $\Delta$ be the width of the cells in $\alpha$, let $\theta_j$ be the largest angle in the cell, and
\[
 m=\sum_j\delta_j\Delta\,\theta_j,\qquad n=\int_0^1\Big(\sum_j\delta_j\Delta(\theta_j-s)_+\Big)^2ds .
\]
Then $|\iint\mathsf d\,\psi\,d\alpha\,d\rho|$ is at most
\[
 \Big\{1.53\Big(\int m^2r^2(1+\rho)^2d\rho\Big)^{1/2}+\Big(\int nr^2\big(1+4(1+\rho)^2\big)d\rho\Big)^{1/2}\Big\}\sqrt2\,\|\nabla z\|_{L^2(\mathbb H)} .
\]
\end{lemma}

\begin{proof}
We have $\psi=\theta\psi_\theta(\rho,0)+\int_0^\theta(\theta-s)\psi_{\theta\theta}(\rho,s)ds$, and $|\psi_\theta(\rho,0)|=r|z|$ on the axis. So Lemma~\ref{lem:ineq}(b) gives the first term. In the second one $|\psi_{\theta\theta}|\le r^2|D^2\psi|+r|z|$. Let $a(\rho)$ and $b(\rho)$ be the norms of $r|D^2\psi|$ and $|z|/(1+\rho)$ in $L^2(0,\pi)$. Then
\begin{align*}
 \int_0^1\Big(\sum_j\delta_j\Delta(\theta_j-s)_+\Big)|\psi_{\theta\theta}|ds&\le n^{1/2}r\big(a+(1+\rho)b\big)\\
 &\le n^{1/2}r\big(1+4(1+\rho)^2\big)^{1/2}\big(a^2+\tfrac14b^2\big)^{1/2} .
\end{align*}
The integrals of $a^2$ and of $\frac14b^2$ over $\rho$ are at most $\|\nabla z\|^2_{L^2(\mathbb H)}$ by Hardy's inequality.
\end{proof}

\subsection*{Beyond \texorpdfstring{$R_e$}{Re}}
For $r>R_e$ the steady part of the residual comes from the linearization of \eqref{eq:parab} at the explicit wake in the direction $T_0$. Lemma~\ref{lem:farres} holds for it as well. In the order $a=2$ only the function $\ell_{00}$ occurs, and linearly. In ball arithmetic we find that this region contributes less than $10^{-13}|a_i|$ to $\|\varrho_i\|_{W'}$.

At $r=R_e$ the spline version of $T_0$ is joined to the formula, as for the flow at $R^{(0)}$. For the terms on the circle we use Lemma~\ref{lem:jump}, whose proof applies to the linearized expression. The jumps are concentrated in the wake, that is, in a small angle. For this case there is a better inequality than the one in Lemma~\ref{lem:ineq}(a).

\begin{lemma}\label{lem:trace}
Let $0<a\le0.04$ and $R\ge10$. Then
\[
 \int_0^a|z(R,\theta)|^2d\theta\le a\Big(\frac{2\ln R}\pi+\frac4\pi\Big(1+\ln\frac1a\Big)+2.1\Big)\|\nabla z\|_{L^2(\mathbb H)}^2 .
\]
\end{lemma}

\begin{proof}
Let $z(R,\theta)=\sum_{n\ge0}a_n\cos n\theta$ and $\mathsf E=\|\nabla z\|^2=\iint(|z_\rho|^2+|z_\theta|^2)d\rho\,d\theta$. We have $|a_0|^2\le\pi^{-1}\ln R\,\mathsf E$. For $n\ge1$ the harmonic extension to both sides of the circle has the smallest energy, and so $\pi\sum n|a_n|^2\le\mathsf E$. Let $N$ be the integer part of $1/a$. Then
\begin{gather*}
 \Big(\sum_{1\le n\le N}|a_n|\Big)^2\le\sum_{n\ge1}n|a_n|^2\sum_{n\le N}\frac1n\le\frac{\mathsf E}\pi(1+\ln N),\\
 \int_0^\pi\Big|\sum_{n>N}a_n\cos n\theta\Big|^2d\theta=\frac\pi2\sum_{n>N}|a_n|^2\le\frac{\mathsf E}{2N} .
\end{gather*}
We use $(p+q)^2\le2p^2+2q^2$ twice.
\end{proof}

In ball arithmetic we have $\|J_0'\|_2\le1.3\cdot10^{-6}$ for $T_0$ at $R_e$, and $\|J_1\|_2$ and $\|J_2\|_2$ are at most $5\cdot10^{-11}$. So Lemmas~\ref{lem:jump} and \ref{lem:trace} show that the correction and the jumps contribute at most $1.03\cdot10^{-4}|a_i|$. All $35$ residuals together get at most $6.5\cdot10^{-4}$ from the region $r\ge R_e$. The oscillating harmonics of $x_i$ and $U$ are smaller than $10^{-20}$ there, and the functionals $e_i$ vanish.

\subsection*{Small terms}
There are four more small terms.

(a) The harmonics $3$ to $5$ of $m_i$ end at $r=719.87$ with a tiny jump. The strong form of $e_i$ therefore has terms on this circle. If $|c|\le1$, then the $L^2$ norms of the jump of $\sum\beta_i^{1/2}c_i\nu\chi\omega(m_i)$ and of its derivatives in $r$ and $\theta$ are at most $4.5\cdot10^{-8}$, $4.6\cdot10^{-10}$ and $2.1\cdot10^{-8}$. With Lemma~\ref{lem:ineq}(a) this adds at most $10^{-5}$ to $R$.

(b) The potential tails of the $x_i$ are replaced by interpolating splines for $r<R^{(k)}$. The jumps on the circles are estimated with Lemma~\ref{lem:jump}. They add at most $10^{-6}$ to $R$.

(c) For $r>719.87$ the products of the tails of the harmonics $3$ to $5$ with the vorticity of $U$ were left out in the computation. These tails are smaller than $10^{-7}(720/r)^2$. We have $|W_0|\le2|S_{12}|+2|\partial_yu_1|$, where $S_{12}$ belongs to $U_0$, and the bounds of the flow on the cells of Section~\ref{sec:A} show that the $L^2$ norm of $(720/r)^2W_0$ over this region is at most $1.2$. So the products add at most $6\cdot10^{-6}$ to $R$.

(d) For the $x_i$ the program used a spline for the localized part of the wake of $U$ also between $R^{(0)}$ and $R_e$. We call this flow $U'$. The difference $U'-U$ is smaller than $2\cdot10^{-14}$. It changes $\varrho_i$ by $\langle(U'-U)\otimes x_i+x_i\otimes(U'-U),\nabla z\rangle$. By Proposition~\ref{prop:explicit}(a) the $L^2$ norm of each $\beta_i^{1/2}x_i$ between $R^{(0)}$ and $R_e$ is at most $1.7(2R_e)^{1/2}\le4.5\cdot10^5$. So this adds at most $10^{-6}$ to $R$.

\subsection*{The result}
The harmonics of all $35$ residuals together, with the weights $\beta_i^{1/2}$, contribute the following amounts to $R$ for $r<R_e$, in units of $10^{-3}$. The squares add.
\[
\begin{array}{l@{\qquad}cccccccc}
 k&0&1&2&3&4&5&\text{6--11}&\ge12\\
 &109.4&27.0&8.5&19.2&3.0&63.8&9.8&1.3
\end{array}
\]

\begin{proof}[Proof of Proposition~\ref{prop:cert}]
The table gives $0.1316$. With the region $r\ge R_e$ and the small terms we get $R\le0.1324$. The weights are later divided by $1-0.003$, and then $R\le0.1327$. In (B) both $e_i$ and $\varrho_i$ are bounded in $W'$. In the proof of Theorem~\ref{thm:main} we use the weaker number $0.1374$.
\end{proof}
\section{The inequality for the adjoint operator}\label{sec:A}

In this section we prove Proposition~\ref{prop:A}. The difference of the two sides of (A) without the functionals,
\[
 \mathcal Q(z)=\langle L^*z,Jz\rangle-\|z\|_+^2 ,
\]
is the integral of a quadratic form in the first and second derivatives of the stream function. We cut the plane into cells. On each cell we bound the form from below for all functions with given moments. This gives a finite matrix, and we count its negative eigenvalues. In this section $|S|$ and $|\nabla U|$ are the operator norms of the matrices.

\subsection*{The form at a point}
We first express the left side of (A) by $\psi$ and its first and second derivatives. The point is that no higher derivatives occur.

\begin{lemma}\label{lem:identity}
Suppose that $W$ is Lipschitz continuous for $r\ge r'$, for every $r'>1$, and that $(r-1)\nabla W$ is bounded near the wall. Let $z=\nabla^\perp\psi\in\D$, $z_T=Tz$, $\psi_T=T\psi$, $\varphi=\varphi_T$ and $G=D_tz_T-Sz_T$. Then
\begin{align*}
\langle L^*z,&\,z+\mathcal Hz-T\nabla^\perp(\eps\varphi)\rangle=\nu\|\nabla z\|_2^2+\langle z,Sz\rangle+\sum_k\gamma_{|k|}|k|\bar\Omega\|z_k\|_2^2\\
&+\langle-U\cdot\nabla z+(\nabla U)^Tz,\mathcal Hz\rangle\\
&+\big\langle\eps(|G|^2-\tfrac14W^2|z_T|^2)\big\rangle-\tfrac12\langle\Delta\eps\,\varphi^2\rangle+\langle W\varphi\,\nabla^\perp\eps\cdot\nabla\psi_T\rangle\\
&-\nu\big\langle\Delta\psi_T\{2\eps S:\nabla^2\psi_T-\eps\nabla^\perp W\cdot\nabla\psi_T+2\nabla\eps\cdot\nabla\varphi+\varphi\Delta\eps\}\big\rangle\\
&+\tfrac12\nu\langle(U\cdot\nabla\eps)(\Delta\psi_T)^2\rangle-\big\langle[T,-U\cdot\nabla+(\nabla U)^T]z,\nabla^\perp(\eps\varphi)\big\rangle,
\end{align*}
where $\langle\cdot\rangle$ is the integral over $\E\times\T$ and $[\cdot,\cdot]$ is the commutator. The last term of $J$ adds the same expressions with $(T,\eps)$ replaced by the projection on the steady harmonic and $\eps_0$.
\end{lemma}

\begin{proof}
\emph{Step 1.} The operator $\mathcal H$ is antisymmetric and commutes with $\nabla$. So $\langle-\nu\Delta z,\mathcal Hz\rangle=0$ and $\langle-\bar\Omega\partial_\tau z,\mathcal Hz\rangle=\sum\gamma_{|k|}|k|\bar\Omega\|z_k\|_2^2$. This gives the first two lines.

\emph{Step 2.} The operator $T$ is symmetric. So the last part of the multiplier contributes $-\langle TL^*z,\nabla^\perp(\eps\varphi)\rangle$, and $TL^*z=L^*z_T+[T,-U\cdot\nabla+(\nabla U)^T]z$. For $z_T$ alone we have $\nabla^\perp\varphi=D_tz_T-z_T\cdot\nabla U$, and $(\nabla U)^Tz-z\cdot\nabla U=-W\nabla\psi$ for $z=\nabla^\perp\psi$. Therefore
\[
 D_tz_T-(\nabla U)^Tz_T=\nabla^\perp\varphi+W\nabla\psi_T .
\]
The product of this field with $\eps\nabla^\perp\varphi$ is equal to $\eps(|G|^2-\frac14W^2|z_T|^2)$ at every point, because the two factors are $G\mp\frac12W\nabla\psi_T$. The product with $\varphi\nabla^\perp\eps$ gives $\int\varphi\nabla\eps\cdot\nabla\varphi+\int W\varphi\nabla^\perp\eps\cdot\nabla\psi_T$. We integrate the first term by parts.

\emph{Step 3.} The viscous part is $-\nu\int\Delta\psi_T\Delta(\eps\varphi)$ with
\[
 \Delta\varphi=D_t\Delta\psi_T-\nabla^\perp W\cdot\nabla\psi_T+2S:\nabla^2\psi_T .
\]
This function is in $L^2$, because $\nabla\psi_T=0$ on the wall. The term with $D_t\Delta\psi_T$ integrates to $\frac12\nu\int(U\cdot\nabla\eps)(\Delta\psi_T)^2$.
\end{proof}

So in the variables $(\rho,\theta)$ we have
\begin{equation}\label{eq:CC}
 \mathcal Q(z)=\iint\mathbf u^T\mathbf C(\rho,\theta)\,\mathbf u\,d\rho\,d\theta,\qquad\mathbf u=(\psi_{\rho\rho},\psi_{\rho\theta},\psi_{\theta\theta},\psi_\rho,\psi_\theta,\psi),
\end{equation}
where $\mathbf C$ is a symmetric matrix that acts on functions of $\tau$. The function $\psi$ itself enters only where $\eps$ is not constant, and only through the harmonics $|k|\le5$. By \eqref{eq:sym} it is enough to consider the half plane $0<\theta<\pi$. On the axis $\psi_k=0$ for even $k$ and $\partial_\theta\psi_k=0$ for odd $k$.

\subsection*{High harmonics}
The operator $\mathcal H$ makes high harmonics harmless, because $\gamma_kk\bar\Omega$ grows linearly in $k$.

\begin{lemma}\label{lem:K}
At a point let $U_l$, $S_l$, $(\nabla U)_l$, $1\le l\le L$, be the complex harmonics of the flow, and let $|U|$, $|S|$, $|\nabla U|$ be the maxima over $\tau$. Let $K\ge5+L$ and $\Gamma=(1-\eta)\nu$. Let $z_b$ be the part of $z$ with harmonics $|k|>K$ and $z_{(l)}$ the part with $K-l<|k|\le K$. Let $p_l,t_l,q_l,\varrho$ be positive numbers with $t=\sum t_l<1$, and let $a_l=2|S_l|+\gamma_K|(\nabla U)_l|$. Suppose that for all $k>K$
\begin{align*}
 (1-C_1)\gamma_kk\bar\Omega&-C_0-|S|-\frac\varrho2|\nabla U|-\sum_l\frac{a_l^2}{2q_l}\\
 &\ge\gamma_k^2\Big\{\frac{|U|^2}{4(1-t)\Gamma}+\sum_l\frac{|U_l|^2}{4p_l}+\frac{|\nabla U|}{2\varrho}+\sum_l\frac{|(\nabla U)_l|^2}{2q_l}\Big\}.
\end{align*}
Then the part of the form that contains $z_b$ is at least
\[
 -\sum_lp_l|\nabla z_{(l)}|^2-\sum_l\Big(q_l+\frac{|U_l|^2\gamma_K^2}{4t_l\Gamma}\Big)|z_{(l)}|^2 ,
\]
with norms in $L^2(\T)$ at the point.
\end{lemma}

\begin{proof}
Since $T$ vanishes on the harmonics $|k|>5$ and $K-L\ge5$, only the first two lines of Lemma~\ref{lem:identity} contain $z_b$. The part that is quadratic in $z_b$ is at least
\begin{align*}
 \Gamma|\nabla z_b|^2&-|U||\nabla z_b||\mathcal Hz_b|+\sum_{|k|>K}(1-C_1)\gamma_{|k|}|k|\bar\Omega|z_k|^2\\
 &-(C_0+|S|)|z_b|^2-|\nabla U||z_b||\mathcal Hz_b| .
\end{align*}
Harmonic $l$ of the flow connects $z_b$ only with $z_{(l)}$, and multiplication by it has at most the norm of its amplitude. So the mixed part is at least
\begin{align*}
 -\sum_l\Big\{&|U_l|\big(|\nabla z_{(l)}||\mathcal Hz_b|+|\nabla z_b|\gamma_K|z_{(l)}|\big)\\
 &+a_l|z_{(l)}||z_b|+|(\nabla U)_l||z_{(l)}||\mathcal Hz_b|\Big\} .
\end{align*}
We apply $2ab\le\lambda a^2+b^2/\lambda$ to every product, with the weights in the statement, and collect the coefficients of $|z_k|^2$.
\end{proof}

The condition holds with $K$ between $32$ at the wall and $14$ for $r>10$. The price for the harmonics that are kept is below $10^{-4}$ of their viscous part. In the same way more harmonics can be eliminated before any cell is chosen. We split $\mathbf u=(\mathbf u_{\mathrm{low}},\mathbf u_{\mathrm{high}})$ at a number $K_1(r)$. Where the block of $\mathbf C$ for $\mathbf u_{\mathrm{high}}$ is positive, we minimize over $\mathbf u_{\mathrm{high}}$ at each point. This is possible because $\psi_k$ itself does not occur for these harmonics. The number $K_1$ is $21$ at the wall, $5$ for $14<r<123$, and $0$ for $r>1{,}050$.

\subsection*{The cells}
Let $\mathcal C$ be a rectangle in $(\rho,\theta)$ with sides $h_1,h_2$. We look for a lower bound of $\int_{\mathcal C}\mathbf u^T\mathbf C\mathbf u$ over \emph{all} functions $\psi\in H^2(\mathcal C)$ with given moments. Let $\Pi_{pq}$ be the $L^2$ projection onto polynomials of degree at most $p$ in $\rho$ and $q$ in $\theta$, and let $\lambda_q=\frac12((q+1)(q+2))^{-1/2}$.

\begin{lemma}\label{lem:poincare}
For $f\in H^1(\mathcal C)$ and $p,q\ge1$ we have
\[
 \|f-\Pi_{pq}f\|^2\le\lambda_p^2h_1^2\big(\|f_\rho\|^2-\|\Pi_{p-1,q}f_\rho\|^2\big)+\lambda_q^2h_2^2\big(\|f_\theta\|^2-\|\Pi_{p,q-1}f_\theta\|^2\big).
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} Consider one variable on $[-1,1]$. Let $g=f-\Pi_qf=\sum_{n>q}a_nP_n$ and $\Gamma(x)=\int_{-1}^xg$. Then $\Gamma$ vanishes at both ends and is orthogonal to polynomials of degree less than $q$. So $\|g\|^2=\int gf=-\int\Gamma(f'-\Pi_{q-1}f')$. From $((1-x^2)P_n')'=-n(n+1)P_n$ we get $\Gamma=-\sum a_n(1-x^2)P_n'/(n(n+1))$ and
\[
 \|\Gamma\|^2\le\int\frac{\Gamma^2}{1-x^2}=\sum_{n>q}\frac{a_n^2\|P_n\|^2}{n(n+1)}\le\frac{\|g\|^2}{(q+1)(q+2)} .
\]
Hence $\|g\|^2\le\|f'-\Pi_{q-1}f'\|^2/((q+1)(q+2))$. On an interval of length $h$ the factor $(h/2)^2$ appears.

\emph{Step 2.} In two variables let $\Pi^1_p$ and $\Pi^2_q$ be the projections in the single variables. Then $1-\Pi_{pq}=(1-\Pi^1_p)\Pi^2_q+(1-\Pi^2_q)$ is an orthogonal sum, and we apply Step 1 to both parts.
\end{proof}

We take the moments $\mathbf m$ of $\mathbf u$ that are given by the projections
\[
 \Pi_{s+2,s}\psi_{\rho\rho},\quad\Pi_{s+1,s+1}\psi_{\rho\theta},\quad\Pi_{s,s+2}\psi_{\theta\theta},\quad\Pi_{s+1,s}\psi_\rho,\quad\Pi_{s,s+1}\psi_\theta,\quad\Pi_{ss}\psi
\]
with $s=3$. By partial integration they are linear functions of the \emph{data} of the cell. These are the moments of $\psi$ up to the degree $s$ in $\mathcal C$, the moments up to the degree $s$ of $\psi$ and $\partial_n\psi$ on the four sides, and the four corner values. Neighbouring cells share the data on their common side.

We use Lemma~\ref{lem:poincare} for $\psi_\rho$ with $\Pi_{s+1,s}$, for $\psi_\theta$ with $\Pi_{s,s+1}$, for $\psi$ with $\Pi_{ss}$, and for $\varphi$ with $\Pi_{qq}$. We multiply these inequalities by nonnegative numbers $\Theta_1$, $\Theta_2$, $\Theta_\psi$, $\Theta_\varphi$ and add them to the form. The full norms change $\mathbf C$ to a matrix $\tilde{\mathbf C}(\rho,\theta)$. For example, the first inequality adds $\Theta_1$ to the coefficient of $\psi_\rho^2$ and subtracts $\Theta_1\lambda_{s+1}^2h_1^2$ from that of $\psi_{\rho\rho}^2$ and $\Theta_1\lambda_s^2h_2^2$ from that of $\psi_{\rho\theta}^2$. The projected norms of the derivatives of $\psi$ are a quadratic form $P(\mathbf m)$, and there remains the term $-\Theta_\varphi\|\Pi_{qq}\varphi\|^2$.

\begin{lemma}\label{lem:cell}
Suppose that $\tilde{\mathbf C}>0$ on $\mathcal C$. Let $\mathbf p$ be the polynomials that define $\mathbf m$ and let $\mathcal G=\int_{\mathcal C}\mathbf p\tilde{\mathbf C}^{-1}\mathbf p^T$. Let $\mathbf w$ and $\Sigma$ be the conditional mean and the conditional covariance of the moments of $\varphi$ for given $\mathbf m$ in the metric $\tilde{\mathbf C}^{-1}$, and suppose that $\Sigma<\Theta_\varphi^{-1}$. Then for every $\psi\in H^2(\mathcal C)$
\[
 \int_{\mathcal C}\mathbf u^T\mathbf C\mathbf u\ge\mathbf m^T\mathcal G^{-1}\mathbf m-\mathbf w^T(\Theta_\varphi^{-1}-\Sigma)^{-1}\mathbf w+P(\mathbf m).
\]
\end{lemma}

\begin{proof}
The left side is at least $\int\mathbf u^T\tilde{\mathbf C}\mathbf u-\Theta_\varphi\|\Pi_{qq}\varphi\|^2+P(\mathbf m)$. We minimize over \emph{all} $\mathbf u\in L^2(\mathcal C)$ with the moments $\mathbf m$ and forget that $\mathbf u$ consists of derivatives of one function. Without the term with $\varphi$ the minimizer is $\tilde{\mathbf C}^{-1}\mathbf p^T\mathcal G^{-1}\mathbf m$, and the minimum is $\mathbf m^T\mathcal G^{-1}\mathbf m$. With this term we minimize also over the vector $\mathbf n$ of the moments of $\varphi$, which are linear in $\mathbf u$. For given $\mathbf m$ and $\mathbf n$ the minimum is
\[
 \mathbf m^T\mathcal G^{-1}\mathbf m+(\mathbf n-\mathbf w)^T\Sigma^{-1}(\mathbf n-\mathbf w)-\Theta_\varphi|\mathbf n|^2 ,
\]
and the minimum over $\mathbf n$ is as stated.
\end{proof}

We add the bounds of all cells. The result is a quadratic form in the shared data. The data are linear in $z$, so a lower bound of this form is a lower bound of $\mathcal Q$ for all fields. Harmonics that are not carried beyond a certain radius end there with free data, which only lowers the bound.

The functionals $e_i$ are linear functions of $\mathbf u$. They enter through multipliers, since $\beta e^2=\max_\lambda(2\lambda e-\lambda^2/\beta)$. The linear terms are treated in Lemma~\ref{lem:cell} together with the moments.

\subsection*{Far out: the oscillating parts}
For $r>2{,}600$ the oscillating part of the flow is a sum of dipole tails, and the harmonics of $z$ decouple if it is left out.

\begin{lemma}\label{lem:osctail}
For $r>2{,}600$ the field $\tilde U$ is a potential flow with $|\tilde U|\le3.1\cdot10^{-9}(2600/r)^2$ and $|\nabla\tilde U|\le2.4\cdot10^{-12}(2600/r)^3$. If $U$ is replaced there by $U_0$, then $\mathcal Q(z)$ changes by at most $1.6\cdot10^{-3}\|z\|_W^2$.
\end{lemma}

\begin{proof}
The vorticity of $\tilde U$ is zero and $\eps$ is constant there. Every term of $\mathcal Q$ that is linear in $\tilde U$ connects two different harmonics of $z$. So at least one of its two factors belongs to $\tilde z$. If the other factor is $z_0$ itself, we use
\[
 \int\frac{|z_0|^2}{4r^2(1+\ln r)^2}\le\int|\partial_rz_0|^2 ,
\]
which holds because $z_0=0$ on the wall. So every term is at most a product of two of the numbers $\|\nabla z\|_2$ and $\|\tilde z\|_2$ with a coefficient that decreases in $r$. The largest one is $(\eps+\eps_0)|\nabla U_0||\tilde U|\cdot2r(1+\ln r)$. We add all of them at $r=2{,}600$ with $r|\nabla U_0|\le4.8$.
\end{proof}

\begin{lemma}\label{lem:Lk}
For $r>2{,}600$ and the flow $U_0$ the form at a point is at least $\sum_{k\ne0}\Lambda_{|k|}|z_k|^2$ for the oscillating harmonics. Here, with $c=2$ and $A'=A/2$ for $3\le k\le5$, with $c=4$ for $k\ge6$, and with $A'=A$ for $k\le2$,
\begin{align*}
 \Lambda_k={}&\frac{A'B(k\bar\Omega)^2}{A'+B|U|^2}+\gamma_k\big((1-C_1)k\bar\Omega-|\nabla U|\big)-\frac{\gamma_k^2|U|^2}{cA}-C_0-|S|-c_1-c_2,\\
 A={}&\nu\big(1-\eta-\eps\tau_k^2(4|S|+0.71|\nabla W|)\big),\qquad B=(1-\delta_0-0.05)\,\eps\,\tau_k^2,\\
 c_1={}&0.71\,\nu\eps\tau_k^2|\nabla W|,\qquad c_2=\eps\tau_k^2\big(20(|S|+\delta_0|\nabla U|)^2+(1+\delta_0)|\nabla U|^2\big).
\end{align*}
For $k\ge6$ the first term is absent.
\end{lemma}

\begin{proof}
Let $z$ have harmonic $k$ only, and let $D=ik\bar\Omega z+U\cdot\nabla z$. We estimate the terms of Lemma~\ref{lem:identity} at a point. The commutator vanishes.

The viscous term and the strain give at least $\nu(1-\eta)|\nabla z|^2-(C_0+|S|)|z|^2$. The terms with $\mathcal H$ give at least $\gamma_k(1-C_1)k\bar\Omega|z|^2-\gamma_k(|U||\nabla z||z|+|\nabla U||z|^2)$. For the terms with $\eps$ we have $G=D-Sz$ and $\nabla^\perp\varphi=D-z\cdot\nabla U$ up to the factor $\tau_k$. So
\begin{align*}
 |G|^2-\tfrac14W^2|z|^2-\delta_0|\nabla\varphi|^2\ge{}&(1-\delta_0)|D|^2-2(|S|+\delta_0|\nabla U|)|D||z|\\
 &-(1+\delta_0)|\nabla U|^2|z|^2 ,
\end{align*}
and by Young's inequality this gives $B|D|^2-c_2|z|^2$. Since $|S:\nabla^2\psi|\le\sqrt2|S||\nabla z|$ and $|\Delta\psi|\le\sqrt2|\nabla z|$, the viscous terms with $\eps$ are at most $\nu\eps\tau_k^2(4|S||\nabla z|^2+\sqrt2|\nabla W||z||\nabla z|)$. What is left of the viscosity is $A|\nabla z|^2$. Finally $ik\bar\Omega z=D-U\cdot\nabla z$, and so
\[
 k\bar\Omega|z|\le|D|+|U||\nabla z|\le\Big(\frac1B+\frac{|U|^2}{A'}\Big)^{1/2}\big(B|D|^2+A'|\nabla z|^2\big)^{1/2}.
\]
The rest of $A|\nabla z|^2$ pays for $\gamma_k|U||\nabla z||z|$.
\end{proof}

We evaluated $\Lambda_k$ with bounds of $|U|$, $|S|$, $|\nabla U|$ and $|\nabla W|$ on small patches. The smallest values for $k=1,\dots,6$ are $0.00088$, $0.012$, $0.027$, $0.055$, $0.065$ and $0.12$. For larger $k$ they grow, since $\gamma_k$ does not decrease and $\tau_k=0$. So all oscillating harmonics are positive at every point with $r>2{,}600$, and only the steady harmonic is left there. Its cells go up to
\[
 R_\infty=957{,}257{,}114.03 .
\]

\subsection*{Far out: the steady part}
Let $\psi$ be the steady part of the stream function, $\varphi=U_0\cdot\nabla\psi$, $\mathcal E_0=\eps+\eps_0$, and $\Phi=\mathcal E_0\varphi$. The terms $W\nabla^\perp\Phi\cdot\nabla\psi$ and $S_{11}\psi_y^2$ of the form are scale invariant and do not become small. They are small up to an exact derivative. With $u=U_0-e_1$ we have
\begin{equation}\label{eq:div}
\begin{split}
 W\nabla^\perp\Phi\cdot\nabla\psi+S_{11}\psi_y^2={}&\partial_x(u_1\psi_y^2-W\Phi\psi_y)+W\Phi_y\psi_x\\
 &+W_x\Phi\psi_y+W\Phi\psi_{xy}-2u_1\psi_y\psi_{xy}.
\end{split}
\end{equation}
We subtract $\partial_x$ of the bracket multiplied by a cut-off function that is $0$ for $r<10^7$ and $1$ for $r>R_\infty$. Its integral over $\E$ is zero.

The next two lemmas treat the region $r>R_\infty$ by hand. All functions are odd or even in $y$, and all integrals in these lemmas are over the half plane $y>0$, as in the cells.

\begin{lemma}\label{lem:tail}
Let $\mathsf a^2=\nu\int_{r>R_\infty}|\nabla^2\psi|^2$ and $\mathsf b^2=\int_{r>R_\infty}\mathcal E_0|\nabla\varphi|^2$. Let $D=(\int_{r>R_\infty}r^{0.8}\psi_{xy}^2)^{1/2}$ and $\mathcal N=(\int_{r>R_\infty}\varrho^{-1.2}\psi_y^2)^{1/2}$. Then
\[
 D\le2.458\,\mathsf b+0.0005\,\mathsf a,\qquad\mathcal N\le12.29\,\mathsf b+15.01\,\mathsf a ,
\]
and the part of the form on $r>R_\infty$ is at least
\[
 0.147\,\mathsf b^2-0.407\,\mathsf a\mathsf b+0.675\,\mathsf a^2\ge0.073(\mathsf a^2+\mathsf b^2).
\]
\end{lemma}

\begin{proof}
\emph{Step 1. The main part.} It is $(1-\delta_0)\mathsf b^2-\frac12\int\Delta\mathcal E_0\,\varphi^2+(1-\eta)\mathsf a^2$. Since $\varphi$ is odd in $y$, $\int\varphi^2d\theta\le\int\varphi_\theta^2d\theta$ on every half circle, and $r^2\Delta\mathcal E_0\le0.6401\,\mathcal E_0$. So the main part is at least $0.4799\mathsf b^2+0.70\mathsf a^2$.

\emph{Step 2. The numbers $D$ and $\mathcal N$.} We have
\[
 \varphi_y=(1+u_1)\psi_{xy}+\partial_yu_1\,\psi_x+\partial_yu_2\,\psi_y+u_2\psi_{yy}
\]
and $\mathcal E_0\ge0.1657r^{0.8}$ for $r\ge R_\infty$. The first term gives the factor $0.1657^{-1/2}$, and the others are small. By Lemma~\ref{lem:hardy} $\mathcal N\le5D+3\|\psi_{yy}\|_2$, and $\|\psi_{yy}\|_2\le5\mathsf a$.

\emph{Step 3. The other terms.} After the derivative in \eqref{eq:div} is subtracted, the following terms are left. The largest one is
\[
 2\int|u_1||\psi_y||\psi_{xy}|\le2\sup\big(|u_1|\varrho^{0.6}r^{-0.4}\big)\,\mathcal N D\le2\cdot0.00407\,\mathcal ND .
\]
In the wake $|u_1|\le2r^{-1/2}$, so the supremum is about $2r^{-0.3}$. The term $2S_{12}\psi_x\psi_y$ contains $\psi_x=(\varphi-u_2\psi_y)/(1+u_1)$. We use $\varphi(\theta)^2\le\min(\theta,\pi-\theta)\int\varphi_\theta^2d\theta$ and find that it is at most $1.0001K_2\,\mathsf b\mathcal N+10^{-6}\mathcal N^2$ with
\[
 K_2^2=\sup_{r\ge R_\infty}\frac{r^2}{\mathcal E_0}\int_0^\pi(2S_{12})^2\varrho^{1.2}\min(\theta,\pi-\theta)\,d\theta\le0.00708^2 .
\]
The viscous terms are $-2\nu\mathcal E_0\Delta\psi\,S:\nabla^2\psi$, which is at most $4\sup(\mathcal E_0|S|)\mathsf a^2\le0.0225\mathsf a^2$, and $\frac12\nu(U_0\cdot\nabla\mathcal E_0)(\Delta\psi)^2$, which is at most $0.0021\mathsf a^2$. In all other terms, namely
\begin{gather*}
 W\Phi_y\psi_x,\quad W_x\Phi\psi_y,\quad W\Phi\psi_{xy},\quad S_{11}\psi_x^2,\quad\nu\mathcal E_0\Delta\psi\,\nabla^\perp W\cdot\nabla\psi,\\
 \nu\Delta\psi\,\nabla\mathcal E_0\cdot\nabla\varphi,\quad\nu\Delta\psi\,\varphi\,\Delta\mathcal E_0,
\end{gather*}
the constants that belong to the products of $\mathsf a$, $\mathsf b$, $D$ and $\mathcal N$ are at most $1.2\cdot10^{-4}$. The bounds of $u$ and of its derivatives are majorants of the explicit wake that hold for all $r\ge R_\infty$ at once. They and the sum were computed in ball arithmetic.
\end{proof}

There are two fields that $\mathsf a$ and $\mathsf b$ hardly see. They are the uniform translations $\psi=y$ in the wake and outside of it. The region $r>R_\infty$ excludes them, because the field must return to zero there. The next lemma puts a number on this.

\begin{lemma}\label{lem:corner}
Let $0<\theta_1<\frac\pi2$ and $y_1=R_\infty\sin\theta_1$. The part of the form on $r>R_\infty$ is at least $c\,(\psi(R_\infty,\theta_1)/y_1)^2$, where $c=58.6$ for $\theta_1=7/1280$ and $c=1{,}251$ for $\theta_1=1.05$.
\end{lemma}

\begin{proof}
Let $X_0\ge R_\infty$. We define a function $\mathsf F$ by
\[
 \mathsf F=\begin{cases}y_1&(x<0),\\\min(y,y_1)&(0<x<X_0),\\y_1\min(1,y/Y),\quad Y=y_1(x/X_0)^{0.6}&(x>X_0).\end{cases}
\]
(For $y<y_1$ the disc separates the two half planes.) The field $(\mathsf F_y,-\mathsf F_x)$ is divergence-free and has no flux through the axis. So
\begin{align*}
 \Big|\int_0^{\theta_1}\psi_yR_\infty\cos\theta\,d\theta\Big|&=\Big|\int_{r>R_\infty}(\mathsf F_y\psi_{xy}-\mathsf F_x\psi_{yy})\Big|\\
 &\le K_1^{1/2}D+K_2^{1/2}\|\psi_{yy}\|_2 ,
\end{align*}
where
\begin{gather*}
 K_1=\int\mathsf F_y^2r^{-0.8}\le y_1\{5(X_0^{0.2}-(R_\infty\cos\theta_1)^{0.2})+2.5X_0^{0.2}\},\\
 K_2=\int\mathsf F_x^2=0.3y_1^3/X_0 .
\end{gather*}
The left side is $\psi(R_\infty,\theta_1)$ up to $\int_0^{\theta_1}R_\infty\sin\theta\,\psi_xd\theta$. This term is small. Indeed $\psi_x=(\varphi-u_2\psi_y)/(1+u_1)$, and on the circle $r=R_\infty$ we have $\int\varphi^2d\theta\le\mathcal E_0(R_\infty)^{-1}\mathsf b^2$ and $\int\psi_y^2d\theta\le2.001\,\mathcal N\|\nabla^2\psi\|_2$. We insert Lemma~\ref{lem:tail} and choose $X_0$.
\end{proof}

\subsection*{The flow on a cell}
On each cell the quantities
\[
 U_r/r,\quad U_\theta/r,\quad\Psi_{rr},\quad\partial_r(\Psi_\theta/r),\quad\Psi_{\theta\theta}/r^2+\Psi_r/r,\quad rW_r,\quad rW_\theta
\]
are replaced by polynomials in $(\rho,\theta)$ of degree $9$, $13$ or $17$ in each variable, for each harmonic. Any polynomials are allowed, and we take those that interpolate at Gauss nodes. We need a bound of the difference at every point.

\begin{lemma}\label{lem:dist}
Let $K(d,m)$ be the largest value on $[-1,1]$ of a polynomial of degree $d<m$ that is at most $1$ in absolute value at the $m$ Gauss nodes. Suppose that a function $D$ on the square has distance at most $\delta$ from polynomials of degree $d$ in each variable. Then
\[
 \sup|D|\le K(d,m)^2\max_{\mathrm{nodes}}|D|+\big(1+K(d,m)^2\big)\delta .
\]
\end{lemma}

\begin{proof}
Let $q$ be a polynomial with $|D-q|\le\delta$. At the nodes $|q|\le\max|D|+\delta$, and so $|q|\le K(d,m)^2(\max|D|+\delta)$ on the square.
\end{proof}

The radial edges of the cells are knots of the common mesh. So a cell is covered by pieces on which every spline is one polynomial and all other functions are analytic, and $\delta$ is bounded by majorants as in Section~\ref{sec:flow}. For $K(d,m)$ we computed upper bounds in ball arithmetic. For $r>3\cdot10^5$ the uniform stream is compared separately with its own polynomial. In this way we get numbers $\epsilon_1,\dots,\epsilon_7$ for each cell such that the sum over all harmonics of the amplitudes of the $j$-th difference is at most $\epsilon_j$. This sum bounds the norm of the difference as a multiplication operator in $L^2(\T)$.

Every term of the form is a product of two linear maps of $\mathbf u$. If the maps have the errors $\delta P$ and $\delta Q$, then the product changes by at most $|P||\delta Q|+|\delta P||Q|+|\delta P||\delta Q|$. The squares $\eps|G|^2$, $\eps|\nabla\varphi|^2$ and $|\varphi|^2$ have large coefficients. For them we use $2|a||\delta a|\le\kappa|a|^2+|\delta a|^2/\kappa$ with $\kappa=2\cdot10^{-4}$, so that the price is quadratic in the error. The rest has the form $\sum E_{ij}|u_i||u_j|$ and is subtracted from the diagonal of $\tilde{\mathbf C}$ with suitable weights.

The maxima over $\tau$ in Lemma~\ref{lem:K} are bounded on small patches of the cell. Each of the quantities is a supremum of linear functionals of polynomials. In the variable $\vartheta$ with $\cos\vartheta$ as argument, a polynomial of degree $n$ with the maximum $F$ is a trigonometric polynomial with second derivative at most $n^2F$, by Bernstein's inequality. So linear interpolation between points with the distance $\pi/N$ has an error of at most $(\pi n/N)^2F/8$. The maximum $F$ is bounded by the maximum over the points, divided by $\cos(\pi n/2N)$; see \cite{EhlichZeller}.

\subsection*{The integral of the inverse}
The matrix $\mathcal G$ of Lemma~\ref{lem:cell} has to be bounded from above.

\begin{lemma}\label{lem:inverse}
Let $\tilde{\mathbf C}$ be a continuous symmetric matrix function on a box, let $Y$ be another one, and let $\Sigma'=1-\tilde{\mathbf C}Y$.

\textup{(a)} If $|\Sigma'|<1$ on the box and $Y>0$ at one point, then $\tilde{\mathbf C}>0$ on the whole box.

\textup{(b)} If $\tilde{\mathbf C}>0$ and $|\Sigma'|\le\sigma<1$ on the box, then
\[
 \int\mathbf p\tilde{\mathbf C}^{-1}\mathbf p^T\le\int\mathbf p\big\{Y+\tfrac12(Y\Sigma'+\Sigma'^TY)\big\}\mathbf p^T+\frac{\sigma^2\sup|Y|}{1-\sigma}\int\mathbf p\mathbf p^T .
\]
\end{lemma}

\begin{proof}
(a) If $|\Sigma'|<1$, then $\tilde{\mathbf C}$ and $Y$ are invertible on the box. So the numbers of their negative eigenvalues are constant. At the point where $Y>0$ the matrix $Y^{1/2}\tilde{\mathbf C}Y^{1/2}$ is similar to $\tilde{\mathbf C}Y$, whose spectrum lies in $|\lambda-1|<1$. Hence $\tilde{\mathbf C}>0$ there.

(b) We have $\tilde{\mathbf C}^{-1}=Y+Y\Sigma'+\Sigma'^T\tilde{\mathbf C}^{-1}\Sigma'$, and $|\tilde{\mathbf C}^{-1}|=|Y(1-\Sigma')^{-1}|\le|Y|/(1-\sigma)$.
\end{proof}

Each cell is cut into boxes. On a box $\tilde{\mathbf C}$, scaled to unit diagonal, is replaced by the polynomial that interpolates it at $n\times n$ Gauss nodes, $n=14$, $18$ or $22$, minus a number $e_C$ times the unit matrix. The number $e_C$ bounds the error of the interpolation. If the matrix is at most $V_i$ when the $i$-th variable runs through the ellipse with parameter $\varrho$ and the other one is real, then as in Lemma~\ref{lem:interp}, with maxima instead of $L^2$ norms, we may take
\[
 e_C=\big(1+\Lambda_n\big)\big(V_1+\Lambda_nV_2\big)\frac{2\varrho^{-(n-1)}}{\varrho-1},
\]
where $\Lambda_n$ is the Lebesgue constant of the $n$ nodes. For $Y$ we take the polynomial that interpolates $\tilde{\mathbf C}^{-1}$ at $7\times7$, $9\times9$ or $11\times11$ nodes. The first integral on the right side of (b) is a Gauss sum with $24\times24$ nodes. If a function is analytic in the ellipse and bounded there by $M$, then the error of the rule with $N\ge2$ nodes on $[-1,1]$ is at most $\frac{64}{15}M\varrho^{-2N}/(1-\varrho^{-2})$. Indeed its Chebyshev coefficients are at most $2M\varrho^{-k}$, the odd ones do not contribute, and polynomials of degree $2N-1$ are integrated exactly. For even $k\ge2N$ the integral of $T_k$ is at most $2/(k^2-1)$ and the sum at most $2$. The bound $|\Sigma'|\le\sigma$ follows from the values at the Gauss nodes with Lemma~\ref{lem:dist}. For $r>5\cdot10^6$ the bounds are made in the Cartesian components $\psi_{xx},\psi_{xy},\psi_{yy},\psi_x,\psi_y,\psi$ of $\mathbf u$, because the form is extremely anisotropic there.

The densities $\nu\chi\omega(m_i)$ of the functionals are splines on another mesh. On each cell they are replaced by polynomials of degree $17$. Let $q_i$ be the largest value of the difference on a cell, where the amplitudes are summed over the harmonics. By the Cauchy--Schwarz inequality the change of $\sum\beta_ie_i^2$ is paid by the part $\kappa$ of the weights $\beta_i$ and the part $\kappa'$ of $\eta\nu\|\nabla z\|_2^2$, if
\[
 2\sum_i\beta_i\sum_{\mathcal C}q_i^2\,r^2|\mathcal C|\le\kappa\kappa'\eta\nu .
\]
We use $\kappa=0.02$ and $\kappa'=10^{-3}$. Then $2.4\cdot10^{-7}$ is allowed, and the left side is at most $1.93\cdot10^{-7}$. The harmonics of the functionals that are eliminated at each point are eliminated together with the fields.

\subsection*{The elimination}
The matrix of all data is eliminated from the cylinder outwards, strip by strip. The data of a cell contain terms that cancel to about $10^{-7}$ of their size. Therefore the condensed matrices of the cells and the whole elimination are computed with pairs of double precision numbers.

\begin{lemma}\label{lem:round}
Let $u=2^{-53}$. Suppose that one step $s\leftarrow s+ab$ of the arithmetic has an error of at most $8u^2(|s|+|ab|)$. Let $F$ be a symmetric matrix with $N$ rows and $|F_{ij}|\le(D_iD_j)^{1/2}$. Then the product of matrices, the Cholesky factorization of a positive block and the triangular solution give the exact result for a matrix $F+\Delta F$ with $|\Delta F_{ij}|\le\gamma(D_iD_j)^{1/2}$, $\gamma=16(N+2)u^2$. The form changes by at most $N\gamma\sum_iD_ix_i^2$.
\end{lemma}

\begin{proof}
These are the standard backward error bounds \cite{Higham} with this step in place of the usual one. The rows of the Cholesky factor have the norm $F_{ii}^{1/2}$, so $(|\mathsf L||\mathsf L^T|)_{ij}\le(F_{ii}F_{jj})^{1/2}$. The same holds for the triangular solution and for the product $Y^TY$, if the squares of the columns of $Y$ are added to $D$. Finally $\sum\gamma(D_iD_j)^{1/2}|x_i||x_j|\le N\gamma\sum D_ix_i^2$.
\end{proof}

The numbers $D_i$ come from a scaling of the matrix that makes all entries at most $1$. We subtract four times the bound of the lemma from the diagonal. For the largest matrices this is $10^{-22}$ of the diagonal.

The form has negative directions, which only the functionals remove, and these are complete only at the end. To keep all pivots positive we add squares $(\mathbf v_q\cdot\mathbf x)^2$ of approximate negative directions of the block that is eliminated. This is exact for any vectors $\mathbf v_q$, because the squares are undone by new unknowns,
\[
 -(\mathbf v\cdot\mathbf x)^2=\min_s\big(s^2-2s(\mathbf v\cdot\mathbf x)\big).
\]
The numbers $s$ are carried along in the last rows of the matrix.

\begin{lemma}\label{lem:count}
After the elimination of the data of a strip let $\mathsf G$ be the block of the numbers $s$, in a basis in which it is nearly diagonal. The directions in which $\mathsf G$ is positive can be eliminated with positive pivots. If $\mathsf G$ is negative definite on $n$ other directions, these can be eliminated as well, and the number of negative eigenvalues of the whole matrix is $n$ plus that of the Schur complement.
\end{lemma}

\begin{proof}
The value of the form is the minimum over all data and all numbers $s$, and the order of the minimizations does not matter. This gives the first statement. The second one is the additivity of the inertia \cite{Haynsworth}. The errors are treated as in Lemma~\ref{lem:round}, with $-F$ in place of $F$.
\end{proof}

The multipliers $\lambda$ of the functionals are also carried along. For a symmetric matrix $\mathsf Q$ on the data and linear functionals $e_i$ the inequality $\mathsf Q+\sum_{i=1}^n\beta_ie_i^2\ge0$ holds if the matrix of the form $\mathsf Q(\mathbf x)+\sum_i(2\lambda_ie_i(\mathbf x)-\lambda_i^2/\beta_i)$ in $(\mathbf x,\lambda)$ has at most $n$ negative eigenvalues. Indeed, if we eliminate the $\lambda_i$, then we find $n$ negative eigenvalues and the matrix of $\mathsf Q+\sum\beta_ie_i^2$. So (A) holds if the matrix of all data and all $35$ multipliers has at most $35$ negative eigenvalues.

\subsection*{The flow in the multiplier}
Lemma~\ref{lem:identity} needs a Lipschitz continuous vorticity. The vorticity of $U$ has tiny jumps on the axis and on the circles $r=R^{(k)}$, $k\le3$. We define the field $U^\sharp$ of Section~\ref{sec:setting}. Let $w(x,\tau)$ be the value of $W$ on the axis from above, and let
\[
 \psi^c=\tfrac12w(x,\tau)\,h^2f(y/h)\quad(0<y<h),\qquad f(t)=t^2(1-t)^3 ,
\]
continued as an odd function of $y$ and by zero. Then $U^\sharp=U+u^c$ with $u^c=\nabla^\perp\psi^c$ near the axis. Since $f(0)=f'(0)=0$ and $f''(0)=2$, the vorticity of $U^\sharp$ vanishes on the axis and is Lipschitz continuous there. The width $h$ is $0.005$ behind the cylinder for the harmonics $2$ to $16$ of $w$, where $|w|\le1.24\cdot10^{-7}$. For the steady part of $w$, which is smaller than $5\cdot10^{-11}$, it is $2\cdot10^{-5}$. In front of the cylinder, where $|w|\le3\cdot10^{-10}$, it is $10^{-4}$ for $r<50$ and $10^{-7}$ beyond. For $|x|<1+h$ it is replaced by $|x|-1$, so that $U^\sharp=0$ on the wall. There $|w|\le3\cdot10^{-13}$. At the circles we proceed in the same way with strips of width $R^{(k)}/100$.

\begin{lemma}\label{lem:sharp}
Let $\mathcal Q^\sharp$ be the form $\mathcal Q$ with $U^\sharp$ instead of $U$ in $J$ and in $\|\cdot\|_+$, but not in $L^*$. Let $\mathcal Q^{\mathrm c}$ be the integral \eqref{eq:CC}, where the matrix $\mathbf C$ is formed with $U$ and with the derivatives of $U$ on both sides of the axis and of the circles. Then $|\mathcal Q^\sharp(z)-\mathcal Q^{\mathrm c}(z)|\le2.9\cdot10^{-4}\|z\|_+^2$.
\end{lemma}

\begin{proof}
\emph{Step 1. The terms.} Let $S^c$ and $W^c$ be the strain and the vorticity of $u^c$, let $\mathsf Mz=u^c\cdot\nabla z-(\nabla u^c)^Tz$, let $\varphi$ and $\varphi^\sharp=\varphi+\chi^c$ be formed with $U$ and $U^\sharp$, where $\chi^c=u^c\cdot\nabla\psi_T$, and let $W^\sharp=W+W^c$. We have $L^*=L^*_\sharp+\mathsf M$, where $L^*_\sharp$ contains $U^\sharp$. We apply Lemma~\ref{lem:identity} to $U^\sharp$ and compare. The part $z+\mathcal Hz$ of $J$ does not change. In the commutator the terms with $\mathsf M$ cancel. What is left are the following integrals over the strips:
\begin{gather*}
 -\langle\mathsf Mz_T,\nabla^\perp(\eps\varphi^\sharp)\rangle,\qquad(1-\delta_0)\langle\eps(|\nabla\varphi^\sharp|^2-|\nabla\varphi|^2)\rangle,\\
 \langle\eps(W^\sharp\nabla^\perp\varphi^\sharp-W\nabla^\perp\varphi)\cdot\nabla\psi_T\rangle,\qquad\langle(W^\sharp\varphi^\sharp-W\varphi)\nabla^\perp\eps\cdot\nabla\psi_T\rangle,\\
 -\tfrac12\langle\Delta\eps(\varphi^{\sharp2}-\varphi^2)\rangle,\qquad-\langle[T,-\tilde U\cdot\nabla+(\nabla\tilde U)^T]z,\nabla^\perp(\eps\chi^c)\rangle,\\
 -\nu\langle\Delta\psi_T\{2\eps S^c:\nabla^2\psi_T-\eps\nabla^\perp W^c\cdot\nabla\psi_T+2\nabla\eps\cdot\nabla\chi^c+\chi^c\Delta\eps\}\rangle,\\
 \tfrac12\nu\langle(u^c\cdot\nabla\eps)(\Delta\psi_T)^2\rangle,
\end{gather*}
and the same terms for the steady multiplier with $\eps_0$.

\emph{Step 2. The sizes of $u^c$.} We have $|f|\le0.0346$, $|f'|\le0.1356$, $|f''|\le2$ and $|f'''|\le18$. If $|\partial_x^jw|\le M_j$, then
\begin{gather*}
 |u^c|\le h(0.0678M_0+0.0173hM_1),\\
 |\nabla u^c|,\,|W^c|\le M_0+0.096hM_1+0.0173h^2M_2,\\
 |\partial_yW^c|\le9M_0/h+0.0678hM_2,\qquad|\partial_xW^c|\le M_1+0.0173h^2M_3 .
\end{gather*}
For the harmonics $2$ to $16$ behind the cylinder the largest values are $M_0=1.24\cdot10^{-7}$, $M_1=3.4\cdot10^{-7}$, $M_2=1.1\cdot10^{-6}$ and $M_3=3.7\cdot10^{-6}$. They occur near $r=17$, and all of them decrease fast.

\emph{Step 3. The strips.} Let $\|\cdot\|_h$ be the norm in $L^2$ over the strip $|y|<h$, and let $g\ge0$ be a function of $x$. Then
\begin{align*}
 \|g\tilde z\|_h&\le h^{1/2}(C_0\eta\nu)^{-1/4}\sup g\,\|z\|_W,\\
 \|gz_0\|_h&\le(2h)^{1/2}\big\{0.798\sup(gx^{1/2}(1+\ln x))+0.724\sup(gx^{1/2})\\
 &\qquad\qquad\quad+h^{1/2}\sup g\big\}\|\nabla z_0\|_2,\\
 \|gz_{0,2}\|_h&\le2^{-1/2}h\sup g\,\|\nabla z_0\|_2,\\
 \|\eps'\varphi\|_h&\le3.88\,(2h)^{1/2}\|\eps^{1/2}\nabla\varphi\|_2 .
\end{align*}
For the first inequality we use $\sup_y|\tilde z|^2\le\int|\tilde z||\partial_y\tilde z|dy$. For the second one we split $z_0$ on the axis into the mean over the circle and the rest, as in Lemma~\ref{lem:ineq}(b), and use $|z_0(x,y)-z_0(x,0)|^2\le h\int|\partial_yz_0|^2dy$. The third one holds because the second component of $z_0$ vanishes on the axis. The fourth one is proved like the second one. For the mean over the circle one uses $\int\eps'^2\varphi^2\le69\int\eps|\partial_r\varphi|^2$ (see Section~\ref{sec:forms}), and for the rest $\eps'^2r\le0.53\eps$ and $\eps'^2\le0.27\eps$.

\emph{Step 4. The sum.} We estimate each term of Step 1 by the Cauchy--Schwarz inequality. The largest one is the viscous term with $\partial_yW^c$. It is at most $\sqrt2\,\nu\|\nabla z\|_2\,\|\eps\,\partial_yW^c\,\partial_x\psi_T\|_h$. Here $\partial_yW^c$ is of the size $M_0/h$, but the steady part of $\partial_x\psi_T$ is small in the strip by the third inequality. This term gives $1.6\cdot10^{-4}$. The terms with $W^\sharp$ and $W$ give $6.5\cdot10^{-5}$, the commutator gives $4.1\cdot10^{-5}$, and all others together give less than $2\cdot10^{-5}$. The strips in front of the cylinder and the steady part of $w$ add $4\cdot10^{-6}$. At the circles the jumps are smaller than $2\cdot10^{-15}$, and these strips add less than $10^{-6}$. The part next to the wall is negligible by Hardy's inequality.
\end{proof}

For the forms of Section~\ref{sec:forms} the change is still smaller, because they contain no derivative of $W$.

\subsection*{Two versions of the far wake}
For $r>R^{(0)}$ the programs for the cells use a spline for the localized part of the steady wake, and not the explicit formula. The difference $d$ of the two flows is at most $2\cdot10^{-14}$. But the region is large, so we need an estimate.

\begin{lemma}\label{lem:twoflows}
If the spline is replaced by the formula for $r>R^{(0)}$, then the form $\mathcal Q$ changes by at most $4.2\cdot10^{-4}\|z\|_+^2$.
\end{lemma}

\begin{proof}
The difference is steady. For $r>R^{(0)}$ the oscillating harmonics are positive by Lemma~\ref{lem:Lk}, where $d$ does not matter. For the steady harmonic let $\mathsf a^2=\nu\int|\nabla^2\psi|^2$ and $\mathsf b^2=\int\mathcal E_0|\nabla\varphi|^2$, now over $r>R^{(0)}$. Then $\|z\|_+^2\ge0.3\mathsf a^2+0.2\mathsf b^2$. As in the proof of Lemma~\ref{lem:tail}
\begin{gather*}
 D\le2.75\,\mathsf b,\qquad\mathcal N\le13.75\,\mathsf b+15\,\mathsf a,\\
 \|\mathcal E_0^{1/2}\varphi/r\|_2\le\mathsf b,\qquad\|\mathcal E_0^{1/2}\psi_x/r\|_2\le1.02\,\mathsf b .
\end{gather*}
The form is quadratic in the derivatives of $\psi$ and in $\varphi=U_0\cdot\nabla\psi$. So its change is a sum of products of two of these numbers and $\mathsf a$. The coefficients are maxima of $d$, of its strain, of its vorticity and of the gradient of the vorticity, multiplied by powers of $r$, $\varrho$ and $\mathcal E_0$. We computed them on all cells of the spline up to $R_\infty$, at $64\times64$ Chebyshev points of each cell and with the inequality of Ehlich and Zeller between these points. We divided the region at $r=6\cdot10^5$, $10^7$ and $10^8$. The four parts give at most $8.8\cdot10^{-5}$, $5\cdot10^{-6}$, $4.7\cdot10^{-5}$ and $2.8\cdot10^{-4}$. Beyond $R_\infty$ we have used the formula.
\end{proof}

The forms of Section~\ref{sec:forms} contain in addition the strain of $v=Jz$ and weighted squares of $v$. There $d$ enters through $\mathcal E_0$ times its strain, which is below $10^{-10}$, and through $\mathcal E_0^{1/2}\nabla(d\cdot\nabla\psi)$. Both are smaller than the terms above.

\subsection*{The result}
We can now put everything together.

\begin{proof}[Proof of Proposition~\ref{prop:A}]
The following display shows the elimination. The last row is the number of negative directions that have been counted up to the end of the region.
\[
\begin{array}{l@{\quad}ccccc}
 r&1\text{--}48&48\text{--}120&120\text{--}400&400\text{--}1{,}050&1{,}050\text{--}R_\infty\\
 \text{cells}&387&340&692&1{,}257&7{,}113\\
 \text{count}&22&27&34&34&34
\end{array}
\]
After the last strip a matrix with $83$ rows is left. It belongs to the $35$ multipliers and to the free data at $r=R_\infty$. We add the two bounds of Lemma~\ref{lem:corner} with the factors $0.7$ and $0.3$. This matrix has exactly one negative eigenvalue. So the total number is $34+1=35$, as required.

This proves $\langle L^*z,Jz\rangle\ge\|z\|_+^2-\sum\beta_ie_i(z)^2$ for the flow that the cells use. Lemmas~\ref{lem:osctail}, \ref{lem:sharp} and \ref{lem:twoflows} show that the true form is smaller by at most
\[
 (1.6\cdot10^{-3}+2.9\cdot10^{-4}+4.2\cdot10^{-4})\|z\|_+^2\le0.003\,\|z\|_+^2 .
\]
We divide $J$ and the $\beta_i$ by $1-0.003$.
\end{proof}
\section{The quadratic forms for the abstract part}\label{sec:forms}

In this section we prove Proposition~\ref{prop:forms}. All its statements are inequalities between quadratic forms of the same type as in Section~\ref{sec:A}, and the same cells are used.

\subsection*{One form for several constants}
Let $q_j$ be nonnegative quadratic forms of $v=Jz$. We consider forms
\[
 \mathbf M(z)=\|z\|_+^2+\kappa_S\langle Jz,SJz\rangle-\sum_jq_j(Jz)/t_j\qquad(z\in\D)
\]
with $\kappa_S\ge0$ and $t_j>0$ and show that $\mathbf M\ge0$. If there are no $q_j$, then this says that $-\langle v,Sv\rangle\le\|z\|_+^2/\kappa_S$. If $\kappa_S=0$, then $q_j(v)\le t_j\|z\|_+^2$ for all $j$ at once. The form $\mathbf M$ is an integral of a quadratic form in the variables $\mathbf u$ of \eqref{eq:CC}. So Lemmas~\ref{lem:cell} and \ref{lem:inverse} and the error bounds of Section~\ref{sec:A} apply. This case is simpler, because there are no functionals and every pivot must be positive. On every cell the weights in the $q_j$ are replaced by polynomials that are larger.

\subsection*{The steady part alone}
Most of the $q_j$ concern the steady part $v_s$ of $v$. We treat it without the other harmonics.

\begin{lemma}\label{lem:steady}
Let $A_2^2$ and $B_2^2$ be the means over a period of $|\tilde U|^2$ and $|\nabla\tilde U|^2$ at a point, let $0<\sigma<1$, $\varkappa=\sigma/(\delta_0\eps(A_2^2/\eta\nu+B_2^2/C_0))$ and $p=\varkappa/(1+\varkappa)$. Then
\begin{align*}
 \|z\|_+^2\ge{}&\eta\nu\|\nabla z_0\|_2^2+\delta_0\int(p\eps+\eps_0)|\nabla(U_0\cdot\nabla\psi_0)|^2\\
 &+(1-\sigma)\big(\eta\nu\|\nabla\tilde z\|_2^2+C_0\|\tilde z\|_2^2\big).
\end{align*}
\end{lemma}

\begin{proof}
The steady part of $\varphi_T$ is $U_0\cdot\nabla\psi_0+g$ with $g=(\tilde U\cdot\nabla T\tilde\psi)_0$, and $\nabla^\perp g=(\tilde U\cdot\nabla T\tilde z-T\tilde z\cdot\nabla\tilde U)_0$. Hence, with norms in $L^2(\T)$ at a point,
\[
 |\nabla g|^2\le(A_2|\nabla\tilde z|+B_2|\tilde z|)^2\le\Big(\frac{A_2^2}{\eta\nu}+\frac{B_2^2}{C_0}\Big)\big(\eta\nu|\nabla\tilde z|^2+C_0|\tilde z|^2\big).
\]
Now we use $|\nabla(\varphi_T)_0|^2\ge p|\nabla(U_0\cdot\nabla\psi_0)|^2-\varkappa|\nabla g|^2$.
\end{proof}

The steady part of $v$ is $v^\sharp-\nabla^\perp(\eps g)$ with $v^\sharp=\nabla^\perp(\psi_0-(\eps+\eps_0)U_0\cdot\nabla\psi_0)$, and as in the proof above
\[
 |\nabla^\perp(\eps g)|^2\le G_g\,(\eta\nu|\nabla\tilde z|^2+C_0|\tilde z|^2),\qquad G_g=\frac{\eps^2A_2^2}{\eta\nu}+\frac{(\eps B_2+|\eps'|A_2)^2}{C_0}.
\]
Suppose that $\sum q_j(v^\sharp)/t_j$ is at most the part of the right side in Lemma~\ref{lem:steady} that contains $z_0$, and let $\gamma_*$ be the largest value of $G_g$ times the sum of the weights in $\sum q_j/t_j$. (For the forms that contain $\chi$ itself we use in addition $|\eps g|^2\le\eps^2A_2^2|\tilde z|^2$.) Then the triangle inequality for the norm $(\sum q_j/t_j)^{1/2}$ and the Cauchy--Schwarz inequality give
\[
 q_j(v_s)\le t_j\Big(1+\frac{\gamma_*}{1-\sigma}\Big)\|z\|_+^2 .
\]
We divide the forms $q_1,\dots,q_{19}$ into four groups, each with its own $\sigma$. They are $q_{15},\dots,q_{19}$ with $\sigma=0.7$; $q_1,q_3,q_8$ with $\sigma=0.9$; $q_2,q_4,q_5,q_6,q_7$ with $\sigma=0.9$; and $q_9,\dots,q_{14}$ with $\sigma=0.8$. The factors $1+\gamma_*/(1-\sigma)$ are at most $1.0912$, $1.0010$, $1.1171$ and $1.0008$. They are contained in the numbers $t_j$ of Section~\ref{sec:facts}.

\subsection*{The strain}
Part (a) of Proposition~\ref{prop:forms} is the form $\mathbf M$ with $\kappa_S=0.028$ and without the $q_j$. Here the harmonics $|k|\le5$ are coupled. We separate the high harmonics first.

\begin{lemma}\label{lem:high}
Let $S_*$ be the maximum of $|S|$ over $\tau$ at a point, and let $s_j$ be the sum of the norms of the harmonics $l\ge j$ of $S$ as multiplication operators. Let
\[
 \mathsf w=S_*+s_1+\tfrac13s_2+\tfrac15s_3+\tfrac1{10}s_4+\tfrac1{10}s_5+s_6,\qquad c_6=C_0+6C_1\gamma_6\bar\Omega .
\]
Suppose that there is a positive function $\mathsf h$ on $\overline{\E}$, whose gradient jumps only downwards, with
\[
 -\eta\nu\Delta\mathsf h+\big(c_6-\kappa_S(1+\gamma_6^2)\mathsf w\big)\mathsf h\ge0 .
\]
Then the harmonics $|k|\ge6$ of $z$ may be left out in the strain term of $\mathbf M$, if $\kappa_S\Lambda_ks_{6-k}$ with $\Lambda=(10,10,5,3,1)$ is added to the weight of $|v_k|^2$, $k=1,\dots,5$, and $\kappa_Ss_6$ to that of $|v_s|^2$.
\end{lemma}

\begin{proof}
\emph{Step 1.} Since $T$ vanishes on the harmonics $|k|\ge6$, we have $v_k=(1-i\gamma_{|k|}\sgn k)z_k$ there, and the harmonics $|k|\le5$ of $v$ depend only on those of $z$. Let $v_H$ be the part of $v$ with $|k|\ge6$. The strain of $v_H$ with itself is at most $\int S_*|v_H|^2$. Harmonic $k\le5$ of $v$ meets $v_H$ only through the harmonics $l\ge6-k$ of $S$. So
\[
 2\Big|\int v_k\cdot\tilde Sv_H\Big|\le\int s_{6-k}\big(\Lambda_k|v_k|^2+\Lambda_k^{-1}|v_H|^2\big),
\]
and for $k=0$ we use this with $\Lambda_0=1$. The coefficients of $|v_H|^2$ add up to $\mathsf w$.

\emph{Step 2.} It remains to show that for $k\ge6$ and scalar functions $g$ that vanish on the wall
\[
 \eta\nu\int|\nabla g|^2+(C_0+C_1\gamma_kk\bar\Omega)\int g^2\ge\kappa_S(1+\gamma_k^2)\int\mathsf wg^2 .
\]
For $k=6$ we put $g=\mathsf h\phi$. Then
\[
 \int|\nabla g|^2=\int\mathsf h^2|\nabla\phi|^2+\int\nabla\mathsf h\cdot\nabla(\mathsf h\phi^2)\ge-\int\frac{\Delta\mathsf h}{\mathsf h}\,g^2 ,
\]
where the downward jumps of $\nabla\mathsf h$ have the right sign; see \cite{Barta}. For $k>6$ the difference of the two sides is larger by $\int\{C_1(\gamma_kk-6\gamma_6)\bar\Omega-\kappa_S(\gamma_k^2-\gamma_6^2)\mathsf w\}g^2$, and this is nonnegative because $\mathsf w\le5$.
\end{proof}

We take $\mathsf h=\min(\mathsf h_1,\mathsf H)$. The function $\mathsf h_1$ is a tensor product cubic spline for $r<20$, for which the inequality was checked with Bernstein coefficients on $48{,}000$ cells. The number $\mathsf H$ is a constant, and it is enough where $\kappa_S(1+\gamma_6^2)\mathsf w\le c_6$.

\subsection*{Far out}
For $r>2{,}600$ the flow is replaced by $U_0$. This costs at most $1.6\cdot10^{-3}\|z\|_W^2$, as in Lemma~\ref{lem:osctail}. Then the harmonics $k\ne0$ are positive at every point. Indeed $|S|\le10^{-3}$ there, and $|v_k|\le1.23|z_k|+\eps|\nabla\varphi_k|$, so $\kappa_S|S||v_k|^2$ is smaller than $C_0|z_k|^2+\delta_0\eps|\nabla\varphi_k|^2$. For the steady harmonic the cells go up to $R_\infty$. Beyond $R_\infty$ the reserve is $\eta\mathsf a^2+\delta_0\mathsf b^2$ in the notation of Lemma~\ref{lem:tail}. The forms $q_j$ vanish for $r>R_\infty$, apart from $q_{18}$, whose weight is smaller than $10^{-38}$ there. The strain term must be estimated. We need one more inequality.

\begin{lemma}\label{lem:farhardy}
Let $R\ge5\cdot10^8$ and $y_0=0.99R^{3/4}$. For every $g\in H^1_{\mathrm{loc}}(\{r\ge R\})$ with bounded support
\[
 \int_{r>R}r^{-2}g^2\le y_0^{-2/3}\Big(11\int_{r>R}\varrho^{-1.2}g^2+63\int_{r>R}r^{0.8}(\partial_xg)^2\Big).
\]
\end{lemma}

\begin{proof}
\emph{Step 1.} Consider first the points with $|x|\ge|y|^{4/3}$. There $\varrho^2\le x^2+|x|^{5/2}$, and so
\[
 r^{-2}\varrho^{1.2}\le|x|^{-1/2}(1+|x|^{-1/2})^{0.6}.
\]
Moreover $|x|\ge0.999R$. So this part of the integral is at most $y_0^{-2/3}\int\varrho^{-1.2}g^2$.

\emph{Step 2.} Where $|x|<|y|^{4/3}$ we have $|y|\ge y_0$. We fix $y$. Let $I$ be the part of the horizontal line with $|x|<|y|^{5/3}$ that lies outside the disc and is connected with the given point. Its length is at least $0.99|y|^{5/3}$, because $R$ is much smaller than $|y|^{5/3}$. We compare $g(x,y)^2$ with the mean of $g^2$ over $I$:
\begin{align*}
 g(x,y)^2&\le\frac2{|I|}\int_Ig^2+2\Big(\int_I|\partial_xg|\Big)^2\\
 &\le3.1|y|^{1/3}\int_I\varrho^{-1.2}g^2+20|y|^{1/3}\int_Ir^{0.8}(\partial_xg)^2 .
\end{align*}
Here we used $\varrho^{1.2}\le2^{0.6}y^2$ on $I$ and $\int_Ir^{-0.8}dx\le10|y|^{1/3}$. We multiply by $r^{-2}$ and integrate. Since $\int r^{-2}dx\le\pi/|y|$ and $|y|^{-2/3}\le y_0^{-2/3}$, the factors are $3.1\pi\le10$ and $20\pi\le63$.
\end{proof}

\begin{lemma}\label{lem:strainfar}
For $r>R_\infty$ the term $-\kappa_S\int v\cdot Sv$, without the part that is named in Proposition~\ref{prop:forms}\textup{(a)}, is at most $0.026\mathsf a^2+0.025\mathsf b^2$ in absolute value.
\end{lemma}

\begin{proof}
Put $\Phi=(\eps+\eps_0)\varphi$. What is left of $|v\cdot Sv|$ is at most
\[
 |S_{11}|\psi_y^2+2|S_{12}\psi_y\psi_x|+2|S_{11}\psi_y\Phi_y|+|S|\big(|\nabla\Phi|+|\psi_x|\big)^2 .
\]
By Lemma~\ref{lem:tail} $\mathcal N\le12.29\mathsf b+15.01\mathsf a$ and $D\le2.458\mathsf b+0.0005\mathsf a$. For the first term we have $|S_{11}|\varrho^{1.2}\le2.07\cdot10^{-3}$ in the wake. Outside the wake $|S_{11}|\le0.224r^{-2}$, and we use Lemma~\ref{lem:farhardy} with $g=\psi_y$. The second term is at most $1.0001K_2\mathsf b\mathcal N+10^{-6}\mathcal N^2$ with $K_2\le0.00708$, as in the proof of Lemma~\ref{lem:tail}. In the last one $|S|(\eps+\eps_0)\le5.64\cdot10^{-3}$ and $\int(\eps+\eps_0)^{-1}|\nabla\Phi|^2\le3.25\,\mathsf b^2$, because $r|\eps'+\eps_0'|\le0.8002(\eps+\eps_0)$ and $\int\varphi^2d\theta\le\int\varphi_\theta^2d\theta$. The third term is treated like the first one and is smaller. We add up in ball arithmetic and multiply by $\kappa_S=0.028$. The result is at most $0.0122\mathsf b^2+0.0252\mathsf a\mathsf b+0.0136\mathsf a^2$.
\end{proof}

So at least $0.17\mathsf b^2+0.27\mathsf a^2$ of the reserve is left for the strain, and $0.199\mathsf b^2+0.299\mathsf a^2$ for the four groups. The proof of Lemma~\ref{lem:corner} uses only such a bound. It gives the constants $c=135$ and $c=2{,}895$ for the strain and $c=156$ and $c=3{,}358$ for the groups, for the two angles of that lemma. As before these bounds are added to the last matrix with the factors $0.7$ and $0.3$.

\subsection*{A one-dimensional inequality}
For the oscillating part of $v$ we need a version of Hardy's inequality with the weight $\eps$. Its constant enters $j_2$ and $C_e$.

\begin{lemma}\label{lem:riccati}
Let $f\in H^1_{\mathrm{loc}}([1,\infty))$ with $f(1)=0$. Then
\[
 \int_1^\infty\eps'^2f^2\,r\,dr\le69\int_1^\infty\eps f'^2\,r\,dr .
\]
\end{lemma}

\begin{proof}
Let $x=\ln r$ and $X=\ln r_0$. Then $\eps_x=0$ for $x>X$. Suppose that there is a positive function $q$ on $[0,X]$ with $q_x+q^2/\eps+\eps_x^2/69\le0$. Then
\begin{align*}
 0&\le\int_0^X\big(\eps^{1/2}f_x-\eps^{-1/2}qf\big)^2dx\\
 &=\int_0^X\eps f_x^2\,dx+\int_0^X\Big(q_x+\frac{q^2}\eps\Big)f^2dx-q(X)f(X)^2\\
 &\le\int_0^X\eps f_x^2\,dx-\frac1{69}\int_0^X\eps_x^2f^2dx ,
\end{align*}
and this is the claim. We construct $q$ step by step on $2\cdot10^7$ equal intervals. We start with $q(0)=60$, and on each interval $q$ decreases by the length of the interval times an upper bound of $q^2/\eps+\eps_x^2/69$. The computation shows that $q$ stays positive up to $X$.
\end{proof}

\subsection*{The result}
We collect what has been shown.

\begin{proof}[Proof of Proposition~\ref{prop:forms}]
\emph{Parts \textup{(a)} and \textup{(b)}.} The forms $\mathbf M$ for the strain and for the four groups are positive. For the strain the cells carry the harmonics $|k|\le5$ for $r<123$ and fewer beyond, as in Section~\ref{sec:A}. For the steady forms the elimination uses between $9{,}789$ and $14{,}063$ cells. In the form for the strain the part $2S_{12}\psi_y\partial_x(\mathcal E_0\phi)$ is multiplied by $\vartheta$, and this gives the statement in (a).

\emph{Part \textup{(c)}.} For $k\ne0$ we have $\tilde v_k=(1-i\gamma_{|k|}\sgn k)z_k-\tau_{|k|}\nabla^\perp(\eps\varphi_T)_k$. For the first part we use $(1+\gamma_k^2)/(C_0+C_1\gamma_kk\bar\Omega)\le C_0^{-1}=500$, which holds because $\gamma_k^2\le500\,C_1\gamma_kk\bar\Omega$. For the second part Lemma~\ref{lem:riccati} gives
\[
 \|\nabla(\eps\varphi)\|_2\le\big(4.25^{1/2}+69^{1/2}\big)\|\eps^{1/2}\nabla\varphi\|_2 .
\]
So the second part contributes at most $\delta_0^{-1}(4.25^{1/2}+69^{1/2})^2\le538$ times its part of $\|z\|_+^2$. The two parts of $\|z\|_+^2$ are different, so the squares add. We get $\|\tilde v\|_2^2\le1{,}038\,\|z\|_+^2$, and $1{,}038<32.3^2$.

\emph{Part \textup{(d)}.} The first inequality is Lemma~\ref{lem:steady} with $\sigma=0.05$. For $r>250$ we have $p\ge0.676$ there. In the second inequality the constant would be $1$ if the stream were uniform, since then $\partial_x\partial_y\psi_0=\partial_y\phi$. The difference of the two sides, divided by $1.6$, is again an integral of a quadratic form in the derivatives of $\psi_0$. It was shown to be positive with cells up to $R_\infty$. Beyond $R_\infty$ the bound of $\int r^{0.8}\psi_{xy}^2$ in the proof of Lemma~\ref{lem:tail} shows that the form is at least $0.0748\mathsf b^2+0.008\mathsf a^2$, and Lemma~\ref{lem:corner} holds with $c=32.6$ and $c=788$.

\emph{The losses.} The constants in the proposition contain a factor $1.012$. It pays for the division of $J$ by $1-0.003$, which multiplies the squares of $v$ by at most $1.0061$, and for the replacements of the flow in Section~\ref{sec:A}, which cost at most $0.003\,\|z\|_+^2$. For the same reason $j_2=32.5$ replaces $32.3$.
\end{proof}
\section{The explicit part and the bounds of the flow}\label{sec:explicit}

In this section we prove Propositions~\ref{prop:explicit} and \ref{prop:flowbounds}. All numbers that are proved here are norms of explicit functions. In the first two parts $\chi$ is again the cut-off function of Section~\ref{sec:setting}.

\subsection*{The norms of the explicit part}
Let $|c|\le1$ and $Xc=\sum\beta_i^{1/2}c_ix_i$. The $L^4$ norm of $Xc$ has to be bounded for all $c$ at the same time.

\begin{lemma}\label{lem:rotation}
Let $O$ be an orthogonal $35\times35$ matrix and $y_a=\sum_iO_{ai}\beta_i^{1/2}x_i$. Then
\[
 \|Xc\|_4^2\le\Big(\|y_1\|_4^2+\|y_2\|_4^2+\Big\|\Big(\sum_{a\ge3}|y_a|^2\Big)^{1/2}\Big\|_4^2\Big)|c|^2 .
\]
\end{lemma}

\begin{proof}
We have $Xc=\sum_a(Oc)_ay_a$. We use the Cauchy--Schwarz inequality for the sum over $a\ge3$ at each point, then the triangle inequality in $L^4$, and then the Cauchy--Schwarz inequality for the three parts.
\end{proof}

For the rows of $O$ we take eigenvectors of the Gram matrix of the $\beta_i^{1/2}x_i$ in $L^2(r<12{,}441)$. Then two directions dominate. The three norms are at most $213.2$, $81.4$ and $5.2$, and with the factor $(1-0.003)^{-1/2}$ from the $\beta_i$ we get $\zeta_4=228.7$. The largest direction $y_1$ is the slowly decaying change of the amplitude of the vortex street. Its change of the frequency is $6.68$, and that of all others together is $0.27$. This gives $D$. The number $D_2$ is the product of this bound and of the bound of $\|\partial_\tau Xc\|_2$ before they are rounded.

\begin{proof}[Proof of Proposition~\ref{prop:explicit}, first part]
\emph{Step 1. The region $r<12{,}441$.} On each cell of the common mesh the fields are products of polynomials with functions of the map $\Theta$. At each point let $f=|y_1|^2$, $f=|y_2|^2$ or $f=\sum_{a\ge3}|y_a|^2$, and let $\mathcal If$ be the interpolation at $8\times8$ Gauss nodes. The Gauss rule is exact for $|\mathcal If|^2$. So
\[
 \|f\|_{L^2}\le\Big(\sum\text{Gauss sums of }f^2\Big)^{1/2}+\Big(\sum_{\mathcal C}\|f-\mathcal If\|^2_{L^2(\mathcal C)}\Big)^{1/2},
\]
and the last term is bounded with Lemma~\ref{lem:interp} and majorants. It is below $10^{-6}$ of the first one. The function $f^2$ has the harmonics $|k|\le44$ in $\tau$, so the average over $48$ equidistant values of $\tau$ is exact. The norm $\sup_{|c|\le1}\|\partial_\tau Xc\|_2$ is the square root of the largest eigenvalue of a Gram matrix, which is computed in the same way. The number $\sup_{|c|\le1}|Xc|^2$ at a point is the largest eigenvalue of $\sum_i\beta_ix_ix_i^T$. On a cell it is bounded by the values at the Gauss nodes and at $48$ times. For the points between the nodes we use the sizes of the coefficients, and for the other times the second derivative in $\tau$.

\emph{Step 2. The region $r>12{,}441$.} The harmonics $1$ to $5$ of $Xc$ are potential tails there, and their sum is below $10^{-6}$. The harmonics $6$ to $11$ vanish. For $r<1.9\cdot10^8$ the numbers $r^{1/2}|X_s|$ and $r|B|$ are bounded on each cell as in Step 1. The integrals of $|X_s|^2$ over the vertical lines are bounded by sums of these maxima. For $r>1.8\cdot10^8$ the explicit part $a_i\chi_eT_0$ is added, where $\chi_e$ is its switch. For it we use majorants that hold for all $r\ge1.8\cdot10^8$ at once; see below. Together with the spline part we get $r^{1/2}|X_s|\le36.5$, $r|B|\le35.5$ and $\|X_s(x,\cdot)\|_2\le1.69$.

\emph{Step 3. The gradient.} We have $\|\nabla X_s\|_2=\|D^2\xi_s\|_2$ for the stream function $\xi_s$ of $X_s$. The second derivatives of a spline $\mathsf s(\rho,\alpha)$ at fixed $\theta$ are linear combinations of its derivatives in $(\rho,\alpha)$ with coefficients that depend on $\Theta$ only. For example
\[
 \partial_\theta^2\mathsf s=\Theta_\alpha^{-2}\Big(\partial_\alpha^2\mathsf s-\frac{\Theta_{\alpha\alpha}}{\Theta_\alpha}\partial_\alpha\mathsf s\Big).
\]
We cut every cell into $3\times2$ parts, replace the coefficients on each part by upper bounds, and integrate the squares of the polynomials exactly. The coefficients were bounded in ball arithmetic. With the explicit part this gives $\|\nabla X_s\|_{L^2(r>12{,}441)}\le4.75$.
\end{proof}

\subsection*{The functionals}
For $|c|\le1$ let $\mathsf L=\sum_i\beta_i^{1/2}c_i\nu\chi\omega(m_i)$, so that $\sum\beta_i^{1/2}c_ie_i(z)=\langle\mathsf L,\omega(z)\rangle$. The function $\mathsf L$ is a piecewise polynomial in $(\rho,\alpha)$ times powers of $r$. It has small jumps on the axis and on the circle $r=719.87$. Let $\mathsf j$ be the function that decreases linearly from the value of $\mathsf L$ on the axis to zero in strips of the width $0.2$ on both sides, and for the harmonics $3$ to $5$ from the value of $\mathsf L$ on the circle to zero in a ring of the width $1$. Then $\mathsf L-\mathsf j$ is Lipschitz continuous.

\begin{lemma}\label{lem:functionals}
Let $N_0,N_1,N_2$ be the suprema over $|c|\le1$ of the $L^2$ norms of $\mathsf L-\mathsf j$, $\eps^{1/2}\nabla(\mathsf L-\mathsf j)$ and $\partial_r(\mathsf L-\mathsf j)$, let $N_3$ be that of $(r/400)^{0.4}\nabla(\mathsf L-\mathsf j)$ for the steady part and $r>400$, and let $N_{\mathsf j}$ be that of $\mathsf j$. If $\nabla Jz\in L^2$, then
\[
 |\langle\mathsf L,\omega(Jz)\rangle|\le C\,\|z\|_++N_{\mathsf j}\|\nabla Jz\|_2
\]
with
\[
 C^2=1.49\,\frac{N_0^2}{\eta\nu}+\frac{(N_1+69^{1/2}N_2)^2}{\delta_0}+\frac{(20^{1/2}+25.6^{1/2})^2N_3^2}{\delta_0} .
\]
Here $J$ is the multiplier \eqref{eq:J} without the factor $1/(1-0.003)$.
\end{lemma}

\begin{proof}
Let $\mathsf g=T(\eps\varphi_T)+\eps_0\varphi_0$. Then $\omega(Jz)=\omega(z+\mathcal Hz)+\Delta\mathsf g$, and therefore
\[
 \langle\mathsf L,\omega(Jz)\rangle=\langle\mathsf j,\omega(Jz)\rangle+\langle\mathsf L-\mathsf j,\omega(z+\mathcal Hz)\rangle-\langle\nabla(\mathsf L-\mathsf j),\nabla\mathsf g\rangle .
\]
The integration by parts is allowed because $\mathsf L-\mathsf j$ is Lipschitz continuous, and because $\varphi_T$, $\varphi_0$ and their gradients vanish on the wall. For every solenoidal field that vanishes on the wall $\|\omega(z)\|_2=\|\nabla z\|_2$. This gives the term with $N_{\mathsf j}$, and it gives the first term of $C^2$, since $1+\gamma_k^2\le1.49$.

For the part of $\mathsf g$ with $\eps$ we use $\nabla(\eps\varphi)=\eps\nabla\varphi+\varphi\nabla\eps$ and Lemma~\ref{lem:riccati}. For the part with $\eps_0$ let $q=r/400$ and $w=q^{0.8}$. Then $\eps_0=20(w-1-\ln w)\le20w$ and $r\eps_0'=16(w-1)$. We claim that $(r\eps_0')^2\le25.6\,w\,\eps_0$. This means $(w-1)^2\le2w(w-1-\ln w)$, and the derivative of the difference of the two sides is $2(w-1-\ln w)\ge0$. Since $\varphi_0$ vanishes on the axis, $\|\eps_0^{1/2}\varphi_0/r\|_2\le\|\eps_0^{1/2}\nabla\varphi_0\|_2$. Hence
\[
 |\langle\nabla(\mathsf L-\mathsf j),\nabla(\eps_0\varphi_0)\rangle|\le N_3(20^{1/2}+25.6^{1/2})\|\eps_0^{1/2}\nabla\varphi_0\|_2 .
\]
The three parts of $\|z\|_+^2$ that we used are different, so the squares add.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:explicit}, second part]
The suprema are square roots of the largest eigenvalues of Gram matrices, which are computed cell by cell as before. Without $\mathsf j$ the four numbers $N_0,\dots,N_3$ are at most $1.319$, $0.856$, $0.782$ and $0.0015$. On the axis the $L^2$ norm of $\mathsf L$ from one side is at most $7.8\cdot10^{-4}$, and the norm of its derivative along the axis is at most $1.8\cdot10^{-3}$. On the circle the jump is at most $5\cdot10^{-8}$. So the norms of $\mathsf j$, $\eps^{1/2}\partial_y\mathsf j$ and $\partial_x\mathsf j$ are at most $2.9\cdot10^{-4}$, $0.0025$ and $0.0007$. Hence $E\le12.05$ and $C\le22.08$. The factor $1/(1-0.003)$ of $J$ and the factors $(1-0.003)^{-1/2}$ of the $\beta_i^{1/2}$ multiply $E$ by at most $1.0016$ and the bound of the lemma by at most $1.0046$. This gives $E\le12.1$, $C_e\le22.2$ and $N_{\mathsf j}\le3\cdot10^{-4}$.
\end{proof}

\subsection*{Majorants of the explicit wake}
The bounds \eqref{eq:wake}, those for the region $r>R_\infty$ and those of $T_0$ hold for all large $r$ at once. We explain how they are obtained. Let $x+iy=(s+it)^2$ and $h=1/(4r)$ with $r=s^2+t^2$. Then
\begin{gather*}
 s_x=2hs,\quad t_x=-2ht,\quad s_y=2ht,\quad t_y=2hs,\\
 h_x=-16h^3(s^2-t^2),\qquad h_y=-32h^3st .
\end{gather*}
The localized part of the wake is $\sum s^{-n}(\ln s)^j\ell_{nj}(t)$. So every derivative of it with respect to $x$ and $y$ is a finite sum of terms
\[
 v\,s^it^kh^m\,\partial_s^p\partial_t^q\big(s^{-n}(\ln s)^j\ell_{nj}(t)\big)
\]
with rational numbers $v$. We have $h=(4s^2)^{-1}(1+t^2/s^2)^{-1}$. If the last factor is replaced by $1$, then the sum has the form $\sum_{a,b}s^{-a}(\ln s)^bc_{ab}(t)$, and each term changes by at most the factor $mt^2/s^2$. If $a_0$ is the smallest power, then for $s\ge s_0$
\[
 s^{a_0}\Big|\sum_{a,b}s^{-a}(\ln s)^bc_{ab}(t)\Big|\le\sum_{a,b}|c_{ab}(t)|\sup_{s\ge s_0}s^{a_0-a}(\ln s)^b .
\]
The right side is a function of $t\in[0,8\sqrt\nu]$. We bound it with Taylor expansions of the $\ell_{nj}$ at about $1{,}000$ points in ball arithmetic, and between the points with bounds of the second derivative. The derivatives of the potential part $\mathcal P$ are bounded term by term.

\subsection*{The bounds of the flow}
It remains to prove the bounds of $U$ near the box, in the wake, and for the first harmonic.

\begin{proof}[Proof of Proposition~\ref{prop:flowbounds}]
(a) On each cell of Section~\ref{sec:A} the flow is replaced by polynomials, and the difference is bounded by Lemma~\ref{lem:dist}. Each of the quantities $A_2$, $|U|$, $|u_1|$, $|u_2|$ and $|\partial_yu_2|$ is a supremum of linear functionals of these polynomials. For a polynomial of degree $n$ and $N>n$ Chebyshev points the maximum is at most the maximum over the points divided by $\cos(\pi n/2N)$; see \cite{EhlichZeller}. The same holds for trigonometric polynomials of degree $n$ and $N$ equidistant points on a period, with $\cos(\pi n/N)$. We used $96$ points in each variable. The cut-off functions are replaced by their largest values on the cell. This gives $|U|\le1.309$ and the bounds outside the box, with $0.01224$, $0.00366$, $0.1347$, $0.0026$ and $3.43\cdot10^{-4}$. For the second one we add up the maxima over $y$ on small intervals of $x$. For $R_1<r<228{,}800$ the cells give $r^{3/2}|\partial_yu_2|\le1.65$. Beyond $R_2$ the statement follows from \eqref{eq:wake}, since $\partial_yu_2=-\partial_xu_1$.

(b) These are majorants of the explicit wake with $s_0^2=R_2-64\nu$. The numbers that are computed are slightly smaller than those in \eqref{eq:wake}. The wake part vanishes for $t>8.02\sqrt\nu$. So $|y|=2st\le3.21\sqrt x$ wherever it is not zero.

(c) Let $\Psi_1$ be the first harmonic of the stream function, and let
\[
 \mathsf D(\rho)=\Psi_1|_{\theta=\pi}-\Psi_1|_{\theta=0}=\int_0^\pi\partial_\theta\Psi_1\,d\theta .
\]
Then $|\mathsf D|^2\le\pi\int_0^\pi|\partial_\theta\Psi_1|^2d\theta$. The square of the $L^2$ norm of the first harmonic of $U$ is
\[
 2\int_{\E}|\nabla\Psi_1|^2\,dx\,dy\ge4\int_0^\infty\int_0^\pi|\partial_\theta\Psi_1|^2d\theta\,d\rho\ge\frac4\pi\int_0^\infty|\mathsf D|^2d\rho .
\]
The function $\mathsf D$ is a spline in $\rho$ whose coefficients are differences of coefficients of $\Psi_1$. The integral is computed exactly up to rounding. It is at least $0.128$, and so the norm is at least $0.4$.
\end{proof}

\subsection*{Some elementary numbers}
In Sections~\ref{sec:abstract} and \ref{sec:quadratic} we used the numbers $d_\zeta\le0.310$, $d_\zeta'\le0.967$, $C_H\le1.278$, $\varrho_1\le0.186$ and $I_0\le377$. They are maxima and one-dimensional integrals of explicit elementary functions. They were bounded by sums with explicit remainders. The constant $C_H$ is found as follows. For $g$ with support in $[s_1,s_2]$ let $G(y)=\int_y^\infty g$. Then $G=0$ for $y>s_2$ and $G$ is constant for $y<s_1$. So we look for the largest value of $\int_0^{s_2}G^2/\int_{s_1}^{s_2}y^2G'^2$. The Euler equation $(y^2G')'+C_H^{-2}G=0$ on $[s_1,s_2]$ has the solutions $y^{-1/2}\cos(\omega\ln y+c)$ with $C_H^{-2}=\frac14+\omega^2$, and the boundary conditions $G(s_2)=0$ and $s_1G'(s_1)=-C_H^{-2}G(s_1)$ give the equation for $\omega$ in Section~\ref{sec:abstract}.
\section{The programs}\label{sec:programs}

The programs, the data and the output are in the repository \cite{repo}. A guide in the folder of this paper says which program and which file of output belongs to which statement.

\subsection*{What is guaranteed}
The statements of Section~\ref{sec:facts} are proved by floating-point computations with explicit bounds for all errors. These are the errors of the interpolation, of the quadrature and of the rounding. The bounds assume that the arithmetic follows the IEEE standard and that the compiler does not reorder the operations inside a product. Ball arithmetic \cite{Johansson} is used for the geometry of the mesh, for everything that concerns the explicit wake far out, for the jumps of the vorticity and for the constants of polynomials at Gauss nodes. The last inequality, Proposition~\ref{prop:N}, is also evaluated in ball arithmetic. The remaining sums have nonnegative terms. They are made in double or extended precision, and the margin by which the printed constants are rounded up is many orders of magnitude larger than their rounding errors.

\subsection*{What has been computed twice}
Every large computation has been repeated with a second program. The second programs were written from the definitions and share no code with the first ones. They have no error bounds. They are checks, and they are not used in the proof.

The values of $U$ and of the $x_i$ and their residuals were compared at $2{,}360$ single points. For this we used a program that computes only values of the stream functions and differentiates polynomials that interpolate them. Between $4$ and $11$ digits agree. The identity of Lemma~\ref{lem:identity} was compared with the definition for random fields, and $15$ digits agree.

The dual norms of the residuals were bounded a second time from above, starting from the values of the $g_k$ at the nodes. In the variables $(\rho,\theta)$ on the half plane the norm $\|\cdot\|_W$ separates. If $\psi$ is expanded in $\sin n\theta$ or $\cos n\theta$, then the square of the dual norm of a residual is the sum of the squares of the dual norms of one-dimensional problems, one for each $n$. Let $\mathcal W$ and $h$ satisfy $\mathcal W''-n^2\mathcal W=g_n+h$, where $g_n$ is the coefficient of the residual, and let $-\phi''+n^2\phi=h/C_0$. Then
\[
 \frac1{\eta\nu}\int e^{2\rho}|\mathcal W|^2d\rho+\int h\,\phi\,d\rho
\]
bounds the square of the norm of $g_n$ for every choice of $h$, and the bound is nearly sharp if $h$ is chosen in proportion to $e^{2\rho}\mathcal W$. This gives $\|F\|_{W'}\le1.55\cdot10^{-7}$ and $R\le0.020$. So the first estimate of $R$ is far from sharp. The gain is in the long waves, where the first method uses only the part $\eta\nu\|\nabla z\|_2^2$ of the norm. Test fields give lower bounds of the dual norms, and these are smaller, as they must be.

Condition (A) was checked from both sides. Smooth test fields inserted in the definition give at least $34$ negative directions without the functionals and none with them. Another bound for the cells, with other cells and other moments, gives at most $34$ and none.

The quadratic forms of Section~\ref{sec:forms} were computed again from both sides as well. Write $\mathbf M=\mathbf M_1-\mathbf M_2$ with the reserve $\mathbf M_1$. The supremum of $\mathbf M_2/\mathbf M_1$ has to be less than $1$. It lies between $0.42$ and $0.50$ for the first of the four groups, between $0.48$ and $0.52$ for the second, between $0.55$ and $0.65$ for the third, between $0.46$ and $0.85$ for the fourth, and between $0.15$ and $0.70$ for the strain. The best constant in the second inequality of Proposition~\ref{prop:forms}(d) lies between $1.19$ and $1.45$.

The bounds of Propositions~\ref{prop:explicit} and \ref{prop:flowbounds} and of \eqref{eq:wake} were compared with values at many points. No larger value was found, and the numbers in \eqref{eq:wake} are attained up to one per cent. All numbers in Sections~\ref{sec:far} to \ref{sec:end} that follow from Section~\ref{sec:facts} by formulas were computed again in ball arithmetic from the constants as they are printed here.

Both programs of each pair were developed with the same AI system, and so were the lemmas. An independent verification by other people is therefore still desirable.

\subsection*{The size of the computations}
Everything runs on a computer with two processor cores and $8$ GB of memory. The residual of $U$ takes $25$ minutes, and those of the $35$ solutions take several hours. Condition (A) and the forms of Proposition~\ref{prop:forms} take a few hours each. The flow is stored in $95$ MB.

\section*{Statement on the use of AI}
The proofs in this paper were developed with Claude (Anthropic), a large language model; the key ideas came mainly from the model. The text was drafted by the model and then revised by the author.

\end{document}